\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,needspace,array}
\usepackage[expansion=false]{microtype}
\usepackage[margin=25mm,top=26mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{25,68,97}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true,
 pdftitle={Finiteness of Newtonian Dziobek central configurations with two mass values},
 pdfsubject={Newtonian central configurations of affine dimension n-2}]{hyperref}
\hypersetup{pdfauthor={Kefeng Liu and Yangshanshan Liu},citecolor=blue,urlcolor=blue}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{levellemma}{Lemma (Three intersections)}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\mathop{}\!d}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\LL}{\mathcal L}
\newcommand{\Oc}{\mathcal O}
\newcommand{\EE}{\mathcal E}
\newcommand{\Id}{\mathrm{Id}}

\title[Finiteness for two mass values]{Finiteness of Newtonian Dziobek central configurations with two mass values}
\author{Kefeng Liu}
\address[Kefeng Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{kefengliu@cqut.edu.cn}
\author{Yangshanshan Liu}
\address[Yangshanshan Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{lyss6133@126.com}
\date{\today}
\makeatletter
\@ifundefined{subjclassname@2020}{%
  \@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}%
}{}
\makeatother
\begin{document}
\begin{abstract}
For every $n\ge3$ and every fixed positive mass vector taking at most two distinct values, we prove finiteness of the labeled similarity classes of Newtonian central configurations of affine dimension $n-2$. The mass ratio and multiplicities are arbitrary, and similarities include reflections. An infinite family of normalized solutions would give a compact Riemann surface on which the Gale coordinates are meromorphic and the potential is constant. For fixed positive masses, every nonconstant real analytic arc of normalized cospherical solutions has at least six pairwise distinct nonconstant Gale coordinate functions. With at most two mass values, each normalized cospherical solution has at most six distinct nonzero Gale coordinates. On a putative six-value arc we show that the two light row sums are constant and the product of the light coordinates is a negative constant. Evaluating a light row at a pole of a heavy row sum then gives a contradiction. On the other branch a pole of the nonzero row multiplier forces reciprocal groups of limiting coordinates. A quadratic estimate for the potential and a comparison of leading terms exclude such a pole. We also give a sufficient mass condition for finiteness on this branch with arbitrarily many mass values, and count the cospherical configurations for equal masses.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Consider $n\ge3$ bodies of fixed masses $m_i>0$ at distinct positions $x_i\in\R^d$. Write $r_{ij}=|x_i-x_j|$, $m_0=\sum_i m_i$ and $c=m_0^{-1}\sum_i m_i x_i$. With the gravitational constant set to one, the Newtonian equations of motion and the positive potential are
\[
 m_i\ddot x_i=\nabla_{x_i}\mathcal U
   =\sum_{j\ne i}m_i m_j\frac{x_j-x_i}{r_{ij}^3},
 \qquad \mathcal U(x)=\sum_{i<j}\frac{m_i m_j}{r_{ij}}.
\]
A \emph{central configuration} is a configuration in which the accelerations are proportional to the displacements toward the center of mass. Thus for a common $\lambda>0$ we have
\begin{equation}\label{cc}
 \sum_{j\ne i} m_j\frac{x_i-x_j}{r_{ij}^3}
 =\lambda(x_i-c),\qquad 1\le i\le n.
\end{equation}
Such configurations generate homothetic motions and, in the plane, relative equilibria. We study \emph{Dziobek central configurations}, whose affine span has dimension exactly $n-2$. We work in that span. We keep the labels, even at equal masses, and identify configurations under translations, positive dilations and orthogonal transformations, including reflections. For which fixed masses are there only finitely many such shapes?

\begin{theorem}[Main theorem]\label{main-all}
For every $n\ge3$ and every fixed positive mass vector taking at most two distinct values, the Newtonian Dziobek central configurations form finitely many labeled similarity classes.
\end{theorem}

The ratio of the two masses and their multiplicities are arbitrary. The equal-mass case is included. We impose no nondegeneracy hypothesis. The conclusion concerns real configurations and gives no assertion of isolation in a complex zero set. For $n=3,4,5$ the required dimensions are one, two and three. Already for $n=6$ the dimension is four, so the general planar finiteness problem \cite[Problem~6]{Sma98} remains separate.

\subsection*{Specified masses and generic finiteness}
Dziobek studied the planar four-body case \cite[cols.~45--46]{Dzi00}. For arbitrary $n$, Moeckel proved finiteness outside a proper algebraic subset of projective mass space \cite[\S6, Thm.~3, pp.~4685--4686]{Moe01}. Fix a partition of the labels into nonempty sets $A,B$. Up to a common mass factor the vectors with these two blocks trace the positive part of the line
\[
 [m(q)]=[\one_A+q\one_B],\qquad q>0.
\]
A proper algebraic subset may contain this entire line. Even if the intersection is finite, each exceptional ratio still requires an argument. All the lines pass through the equal-mass point $q=1$.

For example, the row $[210]$ of Hampton and Jensen's five-body analysis \cite[Thm.~1, p.~322 and Table~1, p.~326]{HJ11} lists $m_1=m_4$ and $m_2=m_3$. Each multiplicity pattern $5$, $4+1$ or $3+2$ supplies two disjoint equal pairs. After relabeling to match the table, every vector in the corresponding family meets this possible exception. These equalities alone imply neither a continuous family of solutions nor membership in any minimal exceptional set. The relabeling only identifies the row of the table.

For arbitrary positive masses the collinear three-body case follows from Moulton's theorem \cite[\S2.9, Prop.~2.9.1, p.~138]{Moe15}, and Hampton and Moeckel treated the planar four-body case \cite[Thm.~1, p.~290]{HM06}. Our five-body preprint \cite[Thm.~1.1, p.~2]{LL26} states finiteness for all positive masses in affine dimension three. Here the number of labels is arbitrary. On the cospherical branch we bound the number of Gale values independently of $n$. On the other branch the large-ratio analysis bounds the number of light values and estimates the potential without any such restriction on the heavy values. The proof is independent of the five-body theorem.

\subsection*{The two branches}
A configuration is \emph{cospherical} if its points lie on a sphere whose center may differ from $c$. Normalize the scale by $\lambda=m_0$. The augmented position matrix with columns $(1,x_i^T)^T$ has a one-dimensional kernel. Dividing a generator componentwise by the masses and fixing its magnitude gives the \emph{normalized Gale coordinates} $\delta_i$, up to a common sign. In particular the kernel vector has entries $m_i\delta_i$. In the conventions of \cite[\S7, Def.~2 and Prop.~8]{Alb03} and \cite[\S4, (4.1)--(4.4)]{AFS08}, the normalized equations are
\begin{equation}\label{fullrows}
 \left\{\begin{aligned}
 r_{ij}^{-3}&=1-\delta_i\delta_j &&(i<j),\\
 \sum_i m_i\delta_i&=0,\\
 \sum_{j\ne i}m_j\delta_j r_{ij}^2&=\mu &&(1\le i\le n).
 \end{aligned}\right.
\end{equation}
The last $n$ equations are the \emph{row equations} and $\mu$ is their common \emph{row multiplier}. For fixed masses let $\mathcal S_n$ consist of the real triples $(\delta,\mathbf r,\mu)$ solving \eqref{fullrows} with $\delta\ne0$ and $\mathbf r=(r_{ij})_{i<j}>0$. Set
\[
 \mathcal S_n^0=\mathcal S_n\cap\{\mu=0\},\qquad
 \mathcal S_n^\ast=\mathcal S_n\cap\{\mu\ne0\}.
\]
We identify $(\delta,\mathbf r)$ on the first branch with $(\delta,\mathbf r,0)$. Proposition~\ref{realization} identifies the cospherical classes with $\mathcal S_n^0$ modulo sign. On the other branch we prove finiteness for the entire reduced real set.

\begin{theorem}[Cospherical branch]\label{main-cospherical}
For every $n\ge3$ and fixed positive masses taking at most two values, the labeled cospherical Dziobek similarity classes are finite in number. Equivalently, $\mathcal S_n^0$ is finite.
\end{theorem}

\begin{theorem}[Nonzero multiplier]\label{main-noncospherical}
For every $n\ge3$ and fixed positive masses taking at most two values, $\mathcal S_n^\ast$ is finite.
\end{theorem}

\subsection*{Results for more general masses}
A \emph{value} is a distinct signed nonzero entry of $\delta$. Thus $a$ and $-a$ count separately. Let $r$ be the number of values. The labels sharing a value form its \emph{value class}. A label $i$ is \emph{active} if $\delta_i\ne0$. For any fixed positive mass vector, Theorem~\ref{main-cospherical} also gives finiteness of the solutions in $\mathcal S_n^0$ whose active masses take at most two values. Indeed, only finitely many active sets are possible. Each has at least four labels. Deleting the inactive labels gives the normalized system on the active set, to which Theorem~\ref{main-cospherical} applies. All distances incident to a deleted label are one, so the extension is unique (Section~\ref{sec:realization}).

\Needspace{10\baselineskip}
\begin{theorem}[Variation on the cospherical locus]\label{five}
Fix any positive mass vector. On $\mathcal S_n^0$ the following hold.
\begin{enumerate}
\item Among $\delta_1,\ldots,\delta_n$ on any nonconstant real analytic arc there are at least six pairwise distinct nonconstant functions. Distinct functions may agree at isolated points.
\item There are finitely many labeled similarity classes with $r\le5$. For $r\le6$ the same holds if a fixed label $i$ has a prescribed normalized Gale coordinate $\delta_i=a\ne0$ in one of the two representatives related by sign reversal.
\item On any smooth submanifold of normalized solutions of dimension $h>0$ with fixed zero labels and value classes, we have $h\le r-5$.
\end{enumerate}
\end{theorem}

On $\mathcal S_n^\ast$ a sufficient condition involves only three order statistics. Write $\ell=m_{(1)}$, $s=m_{(2)}$ and $M=m_{(n)}$ for the two smallest masses and the largest, counting repetitions, and put $\rho=2^{1/3}-1$. Corollary~\ref{nc:ordered-finite} gives finiteness for any number of mass values whenever
\begin{equation*}\tag{M}\label{ordered}
 2\bigl(\ell s+M(\ell+s)\bigr)\ge \rho(\ell+s+M)^2.
\end{equation*}
For example, take $\ell=s=1$, $M=10$ and arbitrary intermediate masses in $[1,10]$, as in $(1,1,3,10)$. Then $42>(13/50)12^2>\rho\,12^2$. If also $n\le5$, Theorem~\ref{five} covers the cospherical branch since $r\le n$.

For equal masses the cospherical branch admits an exact count.
\begin{theorem}[Equal masses]\label{count}
For equal masses the numbers of cospherical Dziobek central configurations up to similarity, with and without labels respectively, are
\[
 \frac12\sum_{j=2}^{\lfloor n/2\rfloor}
   \frac{n!}{(j!)^2(n-2j)!}
 \qquad\text{and}\qquad \left\lfloor\frac n2\right\rfloor-1 .
\]
\end{theorem}

\subsection*{Strategy}
An infinite set in either branch yields an injective Nash arc of real solutions with positive distances. We put the Gale coordinates, the actual inverse distances and $\mu$ on one compact Riemann surface. The potential and the mass-weighted sum of squared distances have the same constant value $U_0$. The strict gap $U_0-W>0$, where $W=\sum_{i<j}m_i m_j$, thus persists from the real arc to the complex curve.

When $\mu=0$ the two expressions agree row by row. Analysis of the poles rules out arcs with at most five values for arbitrary positive masses. With at most two active mass values, the real inequalities in Appendices~\ref{app:end}--\ref{app:long} leave only the six-value case. Scale the lighter active mass to one. Each extreme occurs at a single light label. We show that the two light row sums $H_i=\sum_{j\ne i}m_j/r_{ij}$ over active labels are constant and the product of the light coordinates is a negative constant. At a pole of a heavy row sum one light sum must then have modulus less than one, contradicting its lower bound on the real arc.

When $\mu\ne0$ a pole of $\mu$ must occur where all Gale coordinates are finite. We group their limits in reciprocal pairs. An estimate of the real part of the potential on these groups excludes the pole under \eqref{ordered}. For masses $1,R$ with $R>1$, this covers a single light label for every ratio, and all multiplicities for $R\le117/10$. For larger ratios with at least two light labels, at most three light classes occur, which restricts the distant support of the associated measures. Only three group patterns survive the estimates. In each one the leading terms of the potential fail to cancel.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.302\linewidth}>{\raggedright\arraybackslash}p{.65\linewidth}@{}}
\toprule
Case & Steps in the proof\\
\midrule
$r\le5$, $\mu=0$ &
Section~\ref{sec:arc}, Proposition~\ref{one} and Corollary~\ref{fiveonly}.
Section~\ref{sec:fixed} gives the stronger Theorem~\ref{five}.\\[3pt]
$\mu=0$, at most two mass values on active labels &
Proposition~\ref{realbound} and Corollary~\ref{fiveonly} leave six values.
Lemma~\ref{arith} and Sections~\ref{sec:two}--\ref{sec:finish} exclude them.\\[3pt]
$\mu\ne0$, arbitrary positive masses satisfying \eqref{ordered} &
The common surface, Lemma~\ref{nc:infinite-gale},
Proposition~\ref{nc:sequence} and Appendix~\ref{app:kernel} give
Corollary~\ref{nc:ordered-finite}.\\[3pt]
$\mu\ne0$, masses $1,R$ with $R>117/10$ and at least two light labels &
Propositions~\ref{nc:light-values} and~\ref{nc:sequence},
the kernel bounds and Proposition~\ref{nc:three-supports} lead to
Proposition~\ref{nc:patterns} and Lemma~\ref{nc:leading}.\\[3pt]
Geometric finiteness &
Apply the injection of Proposition~\ref{realization} to
Theorems~\ref{main-cospherical} and~\ref{main-noncospherical}.\\
\bottomrule
\end{tabular}
\end{center}

\section{Distances, realization and the equal-mass case}\label{sec:realization}

Write $k=2/3$ and $g(z)=(1-z)^{-k}$ for real $z<1$. We use $u_{ij}=1/r_{ij}$ and $D_{ij}=r_{ij}^2$, with $D_{ii}=0$. For the classical reduction see Moeckel \cite[Prop.~3, p.~4678]{Moe01} and \cite[\S2.12, Def.~2.12.1, Prop.~2.12.2 and (2.53)--(2.60), pp.~151--153]{Moe15}. Taking $\lambda'=1$ in the latter and scaling the dependence vector to $\widetilde\Delta=(m_i\delta_i)_i$ gives $\mu=-\Delta_0$ in his (2.56). In Albouy's notation \cite[\S7, (7.2), Props.~8--9, pp.~138--139]{Alb03} we take $\delta_i=\sqrt{-\eta}\,d_i$, where $d_i=\Delta_i/m_i$. The negative sign of $\eta$ and the cosphericity criterion are given in \cite[Props.~9 and~14]{Alb03}. After the normalization in (4.4) of Albouy, Fu and Sun \cite[(4.1)--(4.4), pp.~1359--1360]{AFS08}, their notation gives $a=-3/2$, $s_{ij}=D_{ij}$ and $\Delta_i=m_i\delta_i$ up to the common sign of the dependence vector. The coefficient in their (4.3) is absorbed into that vector before we define our row multiplier $\mu$.

On $\mathcal S_n^0$ the last equations of \eqref{fullrows} become
\begin{equation}\label{rows}
 \sum_{j\ne i}m_j\delta_j D_{ij}=0\qquad (1\le i\le n).
\end{equation}
On both branches the distance equation reads
\begin{equation}\label{cubes}
 u_{ij}^3=1-\delta_i\delta_j,\qquad
 D_{ij}=u_{ij}^{-2}=g(\delta_i\delta_j)\quad(i\ne j).
\end{equation}

\begin{proposition}\label{realization}
With $\lambda=m_0$, the map from labeled Dziobek similarity classes to $\mathcal S_n$ modulo $(\delta,\mathbf r,\mu)\sim(-\delta,\mathbf r,-\mu)$ is injective. The image has $\mu=0$ exactly for cospherical configurations. The restriction to the labeled cospherical classes is a bijection onto $\mathcal S_n^0$ modulo the same involution.
\end{proposition}

The requirement $\delta\ne0$ is essential. The equations alone admit $\delta=0$, $\mu=0$ and $r_{ij}=1$. With $x_n$ as origin the Gram matrix of the other $n-1$ vectors would be $(\Id+\one\one^T)/2$, of rank $n-1$. These distances give a regular simplex of dimension $n-1$.

\begin{proof}
Taking scalar products of \eqref{cc} with $m_i(x_i-c)$ and summing gives $\lambda\sum_i m_i|x_i-c|^2=\sum_{i<j}m_im_j/r_{ij}>0$. A dilation of factor $d$ multiplies $\lambda$ by $d^{-3}$, so the normalization $\lambda=m_0$ fixes the scale. Form the augmented configuration matrix
\[
 \widehat X=\begin{pmatrix}1&\cdots&1\\x_1&\cdots&x_n\end{pmatrix}.
\]
Its rank is $n-1$ by the affine-dimension hypothesis. A vector $\Delta$ spanning $\ker\widehat X$ satisfies $\sum_i\Delta_i=0$ and $\sum_i\Delta_i x_i=0$. Form the symmetric matrix with off-diagonal entries $m_im_j(r_{ij}^{-3}-1)$ and zero row sums. Equation~\eqref{cc} shows that it annihilates every column of $\widehat X^T$. By symmetry its image is contained in the orthogonal complement of these columns, namely $\R\Delta$, so the matrix is $\kappa\Delta\Delta^T$ for a real scalar $\kappa$. If $\kappa\ge0$, then $r_{ij}\le1$ for $\Delta_i\Delta_j>0$ and $r_{ij}\ge1$ for $\Delta_i\Delta_j<0$. In either case, $\Delta_i\Delta_jr_{ij}^2\le\Delta_i\Delta_j$ for each pair, in contradiction with
\[
 \sum_{i<j}\Delta_i\Delta_jr_{ij}^2=0,\qquad
 \sum_{i<j}\Delta_i\Delta_j=-\frac12\sum_i\Delta_i^2<0.
\]
The first equality follows by expanding the squared distances. Set $\delta_i=\sqrt{-\kappa}\,\Delta_i/m_i$ and $\widetilde\Delta_i=m_i\delta_i$. The rank-one formula and the affine dependence give the first two equations of \eqref{fullrows}. Expanding the squared distances also gives
\begin{equation}\label{mu}
 \sum_{j\ne i}m_j\delta_jr_{ij}^2
 =\sum_jm_j\delta_j|x_j|^2=:\mu ,
\end{equation}
independently of $i$. This proves the last equations of \eqref{fullrows}. Replacing $\Delta$ by $a\Delta$, $a\ne0$, replaces $\kappa$ by $\kappa/a^2$ and multiplies $(\delta,\mu)$ by $\operatorname{sgn}(a)$.

The rows of $\widehat X$ span $\widetilde\Delta^\perp$. Hence $\mu=0$ if and only if $(|x_j|^2)_j$ belongs to that row space. In that case there are a scalar $c_*$ and a vector $p$ such that $|x_j|^2=c_*+2p\cdot x_j$ for every $j$. Completing the square shows that the points lie on a sphere centered at $p$. Conversely, the equation of any sphere containing the points has this form, so it forces $\mu=0$.

\smallskip\noindent\emph{Realization on the zero multiplier branch.}
Take any $(\delta,\mathbf r,0)\in\mathcal S_n^0$. Set $\widetilde\Delta_i=m_i\delta_i$ and $L=D-\one\one^T$. Then $L\widetilde\Delta=0$. On the active labels ($\delta_i\ne0$), conjugate the corresponding block of $L$ by the diagonal matrix of the signs of $\delta_i$. The resulting matrix $C$ has diagonal entries $-1$, strictly positive off-diagonal entries, and a kernel vector $v_i=m_i|\delta_i|>0$. Since $Cv=0$,
\[
 h^TCh=-\sum_{i<j}C_{ij}v_iv_j
       (h_i/v_i-h_j/v_j)^2\le0
\]
on the active block. The quadratic form vanishes exactly when the ratios $h_i/v_i$ are all equal. The inactive block is $-\Id$ and its cross block is zero. It follows that $-D/2$ on $\one^\perp$ is positive semidefinite with kernel exactly $\R\widetilde\Delta$.

On the quotient $\one^\perp/\R\widetilde\Delta$, use the inner product induced by $-D/2$ and let $x_i$ be the class of $e_i-e_n$. Then
\[
 |x_i-x_j|^2=-\frac12(e_i-e_j)^TD(e_i-e_j)=D_{ij}.
\]
The vectors $e_i-e_n$ span $\one^\perp$, so their classes span a space of dimension $n-2$, which is also the affine dimension of the $x_i$. The relation $\sum_i\widetilde\Delta_i x_i=0$ follows from $\sum_i\widetilde\Delta_i(e_i-e_n)=\widetilde\Delta$. The rank-one distance equations give
\[
 \sum_{j\ne i}m_j(x_i-x_j)r_{ij}^{-3}
 =m_0(x_i-c)-\delta_i\sum_j\widetilde\Delta_j(x_i-x_j)
 =m_0(x_i-c).
\]
Thus the reconstructed points form a Dziobek central configuration. Here $D\widetilde\Delta=0$, and \eqref{mu} then gives $\mu=0$, so this configuration is cospherical.

In both constructions at least three labels are active. Balance excludes a single active label, and a dependence supported on two labels would force their points to coincide. The nonzero pair products thus identify all active labels. For every active triple $i,j,l$,
\[
 \delta_i^2=\frac{(\delta_i\delta_j)(\delta_i\delta_l)}
                       {\delta_j\delta_l}.
\]
Fixing the sign of one active entry now determines every entry and hence $\mu$. The distances determine the Gram matrix of the vectors $x_i-x_n$ by polarization. Corresponding generators preserve the norms of all their linear combinations, so the resulting map between their spans is an isometry. This proves injectivity and the asserted bijection on the cospherical locus.
\end{proof}

For $\mathcal S_n^0$ we may delete the inactive labels ($\delta_i=0$). All incident distances are one and their rows repeat balance. They can be restored uniquely for any fixed choice of their labels. See also \cite[Props.~13--14, p.~139]{Alb03} for the geometric deletion and sphere criterion. In either branch equal nonzero entries have equal masses. Indeed, if $\delta_i=\delta_j\ne0$, all other terms cancel on subtracting the two rows, leaving $(m_j-m_i)\delta_i D_{ij}=0$. For later use put
\[
 q(z)=\frac{g(z)-1}{z}\quad(z\ne0),\qquad q(0)=k .
\]
Subtracting balance from each active row of \eqref{rows} and dividing by $\delta_i$ gives
\begin{equation}\label{E}
 m_i=\sum_{j\ne i}m_j\delta_j^2 q(\delta_i\delta_j).
\end{equation}
Balance and $\delta\ne0$ give both signs. In $\mathcal S_n^0$ each sign occurs at least twice, for arbitrary positive masses. A unique positive label would have only negative nonzero summands in its row in \eqref{rows}, and a unique negative label only positive ones. Thus there are at least four active labels and $\mathcal S_3^0$ is empty.

For two same-sign active labels, each of their rows in \eqref{E} has a positive term besides the mutual term. Since $q(z)=\int_0^1 g'(vz)\,\dd v>0$, retaining just the mutual terms of two same-sign rows and multiplying gives $zq(z)<1$ for $z=\delta_i\delta_j>0$. In particular
\begin{equation}\label{pair}
  \delta_i\delta_j<\chi_0=1-2^{-3/2}<0.648\qquad (i\ne j).
\end{equation}

Throughout the proofs all terminating decimals denote exact rationals.

\begin{proposition}[Real bound]\label{realbound}
Consider a solution in $\mathcal S_n^0$. A label is active if $\delta_i\ne0$. If all active masses are equal, there are precisely two values. If the active masses take two distinct values, normalize them to $1,R$ with $R>1$. Then $r\le6$. If $r=6$, the two extreme values have opposite signs and each occurs at just one label of mass $1$. The other four values all have mass $R$ at each of their labels.
\end{proposition}

To prove Proposition~\ref{realbound}, choose the common sign so that $a=\max_i\delta_i\ge b=-\min_i\delta_i>0$. For $a\le0.99$, Proposition~\ref{small} gives at most two values per active mass. For $a>0.99$, Lemma~\ref{ends} confines the light labels to the two extremes, and Propositions~\ref{short} and~\ref{long} bound the number of interior values by three if $b\le1$ and by four if $b>1$, respectively.

For the equal-mass count we can use a shorter argument. The next lemma will also be used in Section~\ref{nc:three-light}.

\begin{levellemma}\hypertarget{three-intersections}{}
Suppose $m_j>0$ and $0<\max_j\delta_j^2<9/10$. For $-1<t<1$ set
\[
 F(t)=\sum_jm_j\delta_j g(t\delta_j),\qquad
 T_0(t)=t g(t^2).
\]
For any $m>0$ and $c_*\in\R$ the equation $F(t)-mT_0(t)=c_*$ has at most three distinct roots in this interval.
\end{levellemma}
\begin{proof}
Set
\[
 B_{\rm L}=F'=k\sum_jm_j\delta_j^2(1-t\delta_j)^{-\beta},
 \quad
 T=T_0'=(1+t^2/3)(1-t^2)^{-\beta},
 \qquad\beta=\frac53.
\]
Both functions are positive. Give each summand of $B_{\rm L}$ its normalized weight and write $\mathbb E$ for the resulting weighted average. With $V_j=\delta_j/(1-t\delta_j)$, direct differentiation yields
\[
 \frac{B_{\rm L}'}{B_{\rm L}}=\beta\mathbb E V,\qquad
 \frac{B_{\rm L}''}{B_{\rm L}}=\beta(\beta+1)\mathbb E V^2.
\]
Let $c_0=9/10$. At a stationary point of $B_{\rm L}/T$ we have $\beta\mathbb E V=T'/T$. Averaging $V_j^2<c_0(1+tV_j)^2$ gives
\[
 (1-c_0t^2)\frac{B_{\rm L}''}{B_{\rm L}}
 <c_0\beta(\beta+1)
       \left(1+\frac{2tT'}{\beta T}\right).
\]
A direct differentiation gives
\[
 (1-c_0t^2)\frac{T''}{T}
 -c_0\beta(\beta+1)
       \left(1+\frac{2tT'}{\beta T}\right)
 =
 \frac{2t^2(171-2t^2-9t^4)}
 {45(1-t^2)^2(t^2+3)}\ge0.
\]
At every stationary point of $B_{\rm L}/T$, its second derivative is therefore strictly negative. There can be at most one such point, since two strict local maxima would force an intervening local minimum. Thus $B_{\rm L}/T=m$ has at most two roots. Four distinct roots of $F-mT_0=c_*$ would yield at least three roots of $B_{\rm L}-mT$ by Rolle's theorem.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{count}]
Let $m$ be the common mass. By the first assertion of Lemma~\ref{side}, a unique largest modulus on either side of zero would force a strict mass inequality. Thus both extreme values are repeated, and \eqref{pair} applied to each repeated pair gives $\max_i\delta_i^2<\chi_0<9/10$. Restoring the omitted self term in \eqref{rows} shows that every active value solves $F(t)-mT_0(t)=0$. Balance supplies the root $0$. The preceding lemma leaves at most two other roots, and both signs occur. Write the values as $a,-b$ with multiplicities $j,l\ge2$.

Balance gives $ja=lb$. In a positive row there are $j-1$ contributions from the same side and $l$ from the other. Dividing that row by $ja$ and the negative row by $lb$ after canceling the common mass gives
\[
 ja=lb,\qquad (1-1/j)g(a^2)=g(-ab)=(1-1/l)g(b^2).
\]
For $X_j=(1-1/j)^{3/2}$ we have $1-X_j=a(a+b)/(1+ab)$ and $1-X_l=b(a+b)/(1+ab)$. Thus $j(1-X_j)=l(1-X_l)$. The identity $j(1-X_j)=\tfrac32\int_0^1\sqrt{1-v/j}\,\dd v$ shows strict increase, so $j=l$. Conversely all permutations of
\begin{equation}\label{list}
 \big(\underbrace{a_j,\ldots,a_j}_{j},
       \underbrace{-a_j,\ldots,-a_j}_{j},
       \underbrace{0,\ldots,0}_{n-2j}\big),\qquad
 a_j=\sqrt{\frac{1-X_j}{1+X_j}},\quad 2\le j\le\lfloor n/2\rfloor
\end{equation}
give solutions in $\mathcal S_n^0$ via \eqref{cubes}. Proposition~\ref{realization} realizes each list and identifies just the pairs related by sign reversal. This halves the multinomial count. Without labels there is one shape per $j$, distinguished by the number of inactive labels.
\end{proof}

\smallskip\noindent\emph{Geometry of the count.}
In \eqref{list} each set of $j$ equal nonzero entries gives a regular $(j-1)$-simplex. The affine dependence makes their centroids coincide. The cross distances are constant, so polarization gives orthogonal direction spaces. Every inactive label is at distance one from every other point. An inactive label need not lie at the center of mass.

For $j=2$ the same-sign distances are $\sqrt2$ times the cross distances. The two segments are the diagonals of a square. For $n=4$ there are three labeled squares, and for $n=5$ the choice of apex gives $5\cdot3=15$ labeled square pyramids. Rescaling the base side to one gives the squared lateral edge
\[
 s_*=(1+a_2^2)^{2/3}=\left(\frac{2}{1+2^{-3/2}}\right)^{2/3},
 \qquad 49s_*^6-576s_*^3+1024=0 .
\]
The squared lateral edge agrees with the calculation of Kotsireas and Lazard \cite[\S5.1, pp.~1123--1124]{KL02}. Theorem~\ref{count} singles out the square pyramid as the unique cospherical type among the four nonplanar equal-mass five-body types listed by Moczurad and Zgliczy\'nski \cite[Thm.~1, \S6.1 and Fig.~2]{MZ20}. Their spatial six-body classification concerns dimension three, whereas here $n=6$ requires dimension four.

\section{A Nash arc and its distance sums}\label{sec:arc}

\subsection{A common compact surface}
Suppose that for fixed masses there are infinitely many solutions in one of the two sets $\mathcal S_n^0$ and $\mathcal S_n^\ast$. We may impose any further polynomial equalities or inequalities that leave an infinite set. In particular, since the number of labels is fixed, we may prescribe the zero labels, the signs of all coordinates and of $\mu$, and the partition into classes of equal coordinates. One choice of these data still leaves infinitely many solutions. Use $u_{ij}=1/r_{ij}$ as variables. They are positive, so clearing denominators in the rows does not change the solution set. Thus the resulting set is semialgebraic, meaning that it is described by a finite Boolean combination of polynomial equalities and inequalities.

By \cite[\S9.1, Definition 9.1.7 and Proposition 9.1.8, p.~212]{BCR98} this set admits a finite partition into semialgebraically connected Nash submanifolds. Each zero-dimensional piece is discrete and hence a singleton, since any one point could otherwise be separated from its complement by two relatively open semialgebraic sets. Take a piece of dimension $h\ge1$. By the local description in \cite[\S2.9, Definition 2.9.9, p.~57]{BCR98}, a Nash change of coordinates $\varphi$ maps a neighborhood of the origin in the first $h$ coordinate directions onto a neighborhood in this piece. Its components are analytic with semialgebraic graphs. Restricting to the first axis on a small open interval $J$ gives an injective Nash arc in the real solution set with positive distances
\[
 \Gamma(t)=\varphi(t,0,\ldots,0)=(\delta(t),u(t),\mu(t)),
 \qquad t\in J.
\]
Each component remains analytic with semialgebraic graph, since the restriction is obtained by setting the other input coordinates to zero. It is therefore algebraic over $\R(t)$ by \cite[\S8.1, Proposition 8.1.8, pp.~165--166]{BCR98}. Algebraicity here allows a finite extension of $\R(t)$. The Gale vector is nonconstant on the arc. Indeed, its entries determine the positive cube roots $u_{ij}$, and the rows then determine $\mu$.

Complexify the convergent power series at an interior point of $J$ and form the field of meromorphic germs
\[
 F=\C\bigl(t,(\delta_i)_i,(u_{ij})_{i<j},\mu\bigr).
\]
Each generator is algebraic over $\C(t)$, so $F$ is a finite extension of $\C(t)$ and has transcendence degree one over $\C$. It is the function field of a nonsingular projective irreducible curve \cite[Ch.~I, \S6, Corollary 6.12, pp.~45--46]{Har77}. The curve is smooth, and its irreducibility implies connectedness in the Zariski topology. Its analytic space is therefore a connected one-dimensional complex manifold \cite[Appendix B, \S1, pp.~438--439]{Har77}. It is compact because a projective embedding exhibits it as a closed subset of complex projective space, itself the continuous image of a unit sphere. Denote this compact Riemann surface by $X$.

Fix the isomorphism of $F$ with the rational function field of the curve. Each rational function is meromorphic on $X$, as is seen by writing it locally as a quotient of holomorphic functions. An identity among our generators on the interval is an identity of germs, hence of functions on $X$. Conversely, constancy on $X$ implies constancy of the germ and then on the entire connected interval by real analyticity. This correspondence requires no choice of a global parameter on $X$.

The identities $\mathcal U=\mathcal D=U_0>W$ below occur for five bodies in \cite[\S2.1, Lemma~2.1 and (2.2), p.~6]{LL26}. There the actual inverse-distance germs are shown to descend to a projected curve's function field. Here we adjoin them all at the outset. Consequently every $u_{ij}$ is single-valued on $X$ with its branch fixed by the positive real arc. The five-label pole analysis of \cite[\S\S2.2--2.3]{LL26} is replaced below by a calculation with weighted value classes and, for $\mu\ne0$, by estimates on groups of reciprocal limits.

Let
\[
 \mathcal U=\sum_{i<j}m_im_j u_{ij},\qquad
 \mathcal D=\sum_{i<j}m_im_j u_{ij}^{-2},\qquad
 W=\sum_{i<j}m_im_j.
\]
Differentiating the cube equations along the real arc and using the row equations gives
\[
 \frac{d\mathcal U}{dt}
 =-\frac13\sum_i m_i\delta_i'(t)
       \sum_{j\ne i}m_j\delta_j(t)u_{ij}(t)^{-2}
 =-\frac{\mu(t)}3\frac{d}{dt}\sum_i m_i\delta_i(t)=0.
\]
Thus $\mathcal U$ is constant on the arc and hence on $X$. Write its value as $U_0$. Multiplying each row by $m_i\delta_i$ and summing gives $\mathcal D=\mathcal U$, because $\delta_i\delta_j u_{ij}^{-2}=u_{ij}^{-2}-u_{ij}$. For a realized configuration, expansion of the squared distances gives $\mathcal D=m_0\mathcal I$, where $\mathcal I=\sum_i m_i|x_i-c|^2$ is the moment of inertia. Combining $\mathcal D=\mathcal U$ with $r^2+2/r-3=(r-1)^2(r+2)/r$ yields
\[
 3(U_0-W)=
 \sum_{i<j}m_im_j\frac{(r_{ij}-1)^2(r_{ij}+2)}{r_{ij}}>0
\]
on the real arc. Equality would force every $r_{ij}=1$, hence $\delta_i\delta_j=0$ for all pairs. The balance equation and $\delta\ne0$ rule this out. Therefore $U_0>W$. It is this real constant gap that persists on $X$. Individual complex edge terms have no corresponding order relation.

On a compact Riemann surface every holomorphic function is constant \cite[Ch.~I, \S3, Theorem 3.3 and Definition 3.4, p.~12]{Gri89}. In particular, each nonconstant meromorphic function has a pole. We will use local orders at such points, with $\operatorname{ord}_P f$ denoting the exponent of the first nonzero term in a Laurent expansion in a local parameter $s$, that is, a holomorphic coordinate with $s(P)=0$. If the order is $3h$, a local meromorphic cube root exists. Factor out $s^{3h}$, choose a cube root of the remaining nonzero constant term and expand the normalized unit by the binomial series. Orders add under multiplication, and a negative order is the negative of the pole order.

\subsection{Two expressions for each row}
For the remainder of the cospherical argument we work on the branch $\mu=0$. We continue to use the compact surface constructed above, now formed from an arc in $\mathcal S_n^0$.

For a set $C$ of active labels let $\mathcal U_C,\mathcal D_C,W_C$ be the sums over unordered pairs in $C$ of $m_im_j$ times $u_{ij},D_{ij},1$, respectively. Omit the subscript for the whole active set. All sums below use only active labels. Each deleted pair has $u_{ij}=D_{ij}=1$ on the arc, so deleting its contribution reduces $U_0$, $\mathcal D$ and $W$ by the same constant. In particular $U_{0,\mathrm{act}}-W_{\mathrm{act}}=U_{0,\mathrm{all}}-W_{\mathrm{all}}>0$. Since $D_{ij}-u_{ij}=\delta_i\delta_jD_{ij}$, \eqref{rows} gives
\begin{equation}\label{HH}
 H_i:=\sum_{j\ne i}m_ju_{ij}=\sum_{j\ne i}m_jD_{ij},
 \qquad 2\mathcal U=2\mathcal D=\sum_i m_i H_i .
\end{equation}
Also, summing the rows multiplied by $m_i\delta_i$ over $C$ and its complement and subtracting cancels all cross terms. Thus
\begin{equation}\label{split}
 \mathcal D_C-\mathcal U_C=\mathcal D_{C^c}-\mathcal U_{C^c}.
\end{equation}

\begin{lemma}\label{pole}
The potential $\mathcal U$ is constant, say $U_0$. On the real arc
\begin{equation}\label{strict}
 H_i>\sum_{j\ne i}m_j,\qquad U_0>W.
\end{equation}
At least one $H_i$ has a pole on $X$, at a point where some Gale coordinate has a pole.
\end{lemma}
\begin{proof}
Differentiating the cubes gives $3\,\dd \mathcal U=-\sum_i m_i(\sum_{j\ne i}m_j\delta_jD_{ij})\,\dd\delta_i=0$ on the arc. Use \eqref{HH} and $2u+u^{-2}-3=(u-1)^2(2u+1)/u^2>0$ on each real active edge, where $u>0$ and $u\ne1$. This proves \eqref{strict}.

At a point of nonzero velocity set $p_i=\dot\delta_i/\delta_i$ and $z_{ij}=\delta_i\delta_j$. Writing $H_i$ with summand $(2u_{ij}+D_{ij})/3$ and collecting both ends of an edge gives
\begin{equation}\label{variation}
 \sum_i m_i p_i\dot H_i
 =\frac29\sum_{i<j}m_im_j
  \frac{z_{ij}^2}{(1-z_{ij})^{5/3}}(p_i+p_j)^2>0 .
\end{equation}
Indeed for $\phi(z)=(2(1-z)^{1/3}+g(z))/3$ we have $z\phi'(z)=2z^2/(9(1-z)^{5/3})$. All weights are positive. If every pair sum vanished, any triple would give three zero entries and hence all entries would vanish. Thus some $H_i$ is nonconstant. Where all $\delta_i$ are finite, the cubes $u_{ij}^3$ and therefore all $u_{ij}$ are holomorphic. The assertion follows.
\end{proof}

\subsection{Classes of maximal pole order}\label{sub:max}
In the pole analysis we group labels with identical coordinates. From here through Section~\ref{sec:finish}, $\ell,\nu$ index labels and $i,j$ index classes. A hat indicates class indices. Equality of inverse distances for pairs of the same types holds first by positivity on the arc and then as an identity on $X$. For a label $\ell$ in class $i$, write $\widehat\delta_i$ for its coordinate $\delta_\ell$, $n_i$ for the number of labels, $\widehat m_i$ for the individual mass $m_\ell$ and $M_i=n_i\widehat m_i$ for the total mass. The row sum $H_i$ of a class is the common value of $H_\ell$ for its labels. For distinct labels $\ell,\nu$ in classes $i,j$ respectively, put $\widehat u_{ij}=u_{\ell\nu}$ and $\widehat D_{ij}=D_{\ell\nu}$. Thus $\widehat u_{ii}$ and $\widehat D_{ii}$ refer to a pair of distinct labels in class $i$, whereas $D_{\ell\ell}=0$. We omit the internal terms if $n_i=1$. For example, grouping \eqref{HH} by class gives
\begin{equation}\label{grouped}
 \begin{aligned}
 H_i&=\sum_{j\ne i}M_j \widehat u_{ij}+(M_i-\widehat m_i)\widehat u_{ii}\\
    &=\sum_{j\ne i}M_j \widehat D_{ij}+(M_i-\widehat m_i)\widehat D_{ii},\\
 \mathcal U&=\sum_{i<j}M_iM_j \widehat u_{ij}
       +\tfrac12\sum_i M_i(M_i-\widehat m_i)\widehat u_{ii}.
 \end{aligned}
\end{equation}
A row at one label has $n_i-1$ internal neighbors. The potential counts the $n_i(n_i-1)/2$ unordered internal pairs, which explains both coefficients. In sums over sets of classes we include all their labels.

Call a point of $X$ a \emph{Gale pole} if some $\widehat\delta_i$ has a pole there. Fix any such point $P$. Set $\alpha_i=-\ord_P(\widehat\delta_i)$ and $\alpha=\max_i\alpha_i$. We call the classes attaining $\alpha$ \emph{dominant}. Write $I$ for their set, $p=|I|$ for its size and $\Oc$ for the remaining classes. Put $d_i=\lim_{s\to0}s^\alpha \widehat\delta_i$ for $i\in I$. Balance gives $\sum_I M_i d_i=0$, so there are at least two distinct $d_i$. Since inverse distances within $I$ have pole order $2\alpha/3$, we have $\alpha=3q_*$ for a positive integer $q_*$. Also $\Oc\ne\varnothing$, since otherwise all squared distances tend to zero, contradicting $\mathcal D=U_0>0$.

Let $\omega=(-1+\sqrt{-3})/2$, $\Omega_3=\{1,\omega,\omega^2\}$. Choose $\beta_i^3=d_i$ and define symmetric phases $\theta_{ij}\in\Omega_3$ and the matrix $A$ by
\begin{equation}\label{A}
 \lim_{s\to0}s^{2q_*}\widehat u_{ij}=-\theta_{ij}\beta_i\beta_j,\quad
 A_{ij}=\theta_{ij}\ (i\ne j),\quad
 A_{ii}=(1-1/n_i)\theta_{ii},\quad v_i=M_i\beta_i
 \quad(i,j\in I).
\end{equation}
The matrix $A$ is complex symmetric. All quadratic expressions such as $v^TAv$ use ordinary transpose, without conjugation. The limit here is taken only on existing edges. If $n_i=1$, take any $\theta_{ii}$ since its multiplier vanishes. A class $i\in I$ is \emph{linked} to $j\in\Oc$ if $\widehat\delta_i \widehat\delta_j\to1$. Write $S$ for the linked classes in $I$ and $T=I\setminus S$. For each linked $j$ one has $\ord \widehat\delta_j=\alpha$, and all its neighbors in $I$ have the same leading coefficient. There must be at least two such neighbors. To see this, consider the row of $j$ in \eqref{rows} multiplied by $s^\alpha$. Every class outside $I$ gives a bounded term because its product with $\widehat\delta_j$ tends to zero. An unlinked class in $I$ also gives a bounded term. A single linked class would therefore give the sole unbounded term with a nonzero total coefficient.

The coefficient of $s^{-2q_*}$ in $H_i$ for $i\in I$ is $-\beta_i(Av)_i$ by the inverse-distance expression. All edges meeting $\Oc$ have lower inverse-distance pole order. For $i\in T$ the squared-distance expression is holomorphic. Taking also the leading coefficient of balance and the coefficient of $s^{-2q_*}$ in $\mathcal U=U_0$ yields
\begin{equation}\label{lead}
 \sum_{i\in I} M_i\beta_i^3=0,\qquad (Av)_T=0,\qquad v^TAv=0 .
\end{equation}
In fact the coefficient in $\mathcal U$ is $-v^TAv/2$ by \eqref{grouped}. The transpose here involves no complex conjugation. If the roots are multiplied by the entries of a diagonal matrix $P_1$ of phases, then $v$ becomes $P_1v$ and $A$ becomes $P_1^{-1}AP_1^{-1}$. Thus \eqref{lead} is unchanged, as is the condition $Av=0$. A common rescaling of the leading coefficients multiplies all roots by a common factor and also preserves these homogeneous relations.

\begin{lemma}\label{four}
Every principal block of $A$ of size two or three is invertible. At every Gale pole $4\le p\le r-1$.
\end{lemma}
\begin{proof}
Make all off-diagonal entries of the block one by solving $\lambda_i\lambda_j=\theta_{ij}$ in $\Omega_3$. In size three choose $\lambda_1^2=\theta_{12}\theta_{13}/\theta_{23}$ first. The new diagonal entries $c_i$ have $|c_i|<1$. A nonzero kernel vector $z$ would satisfy $(1-c_i)z_i=\sum_j z_j\ne0$, and hence
\[
 1=\sum_i(1-c_i)^{-1},\qquad
 2\operatorname{Re}(1-c_i)^{-1}-1=\frac{1-|c_i|^2}{|1-c_i|^2}>0,
\]
which is impossible since the sum has real part greater than one.

If $p\le3$, invertibility and \eqref{lead} imply $S\ne\varnothing$. Thus $p=3$, two classes share a leading coefficient, and the third class $e$ is unlinked. Normalize the roots to $1,1,-\tau$ with $\tau>0$. Write $B=M_1+M_2=M_e\tau^3$ and $c=1-1/n_e$. The row of $e$ gives $M_1\theta_{e1}+M_2\theta_{e2}=cM_e\tau\theta_{ee}$. Two positive multiples of cube roots of unity cannot cancel. After division by $\theta_{ee}$ a positive real sum requires both phases to be one, since two nonreal phases give a negative real part. Thus $\tau^2=c<1$. Since $A_{eS}v_S=-A_{ee}v_e$, the mixed term in $v^TAv$ equals $-2A_{ee}v_e^2$. Hence $v_S^TA_{SS}v_S=A_{ee}v_e^2$ and
\[
 |v_S^TA_{SS}v_S|=cM_e^2\tau^2=B^2/\tau^2>B^2 .
\]
Every entry of $A$ has modulus at most one, a contradiction.
\end{proof}

\subsection{The two groups outside the maximal order}\label{sub:groups}
There are two ways for a class outside $I$ to contribute to a row. To distinguish them, put
\[
 J=\{j\in\Oc:\ord \widehat\delta_j\ge\alpha\},\qquad
 L=\{l\in\Oc:-\alpha<\ord \widehat\delta_l<\alpha\}.
\]
For $j\in J$ every product $\widehat\delta_i\widehat\delta_j$ is bounded. Hence $H_j$ is holomorphic by its inverse-distance expression. Only classes in $J$ can be linked to $I$. For $l\in L$ and $i\in I$, the product $\widehat\delta_i\widehat\delta_l$ has a pole, so $\widehat D_{il}\to0$. Thus among the rows indexed by $I$, only those in $S$ can have poles, and a pole in such a row must come from a link to $J$ in the squared-distance expression.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Notation at a Gale pole & Meaning throughout the pole analysis\\
\midrule
$s,\ \alpha=3q_*$ & Local parameter and largest Gale pole order\\
$I=S\sqcup T,\ p=|I|$ & Dominant classes, linked and unlinked respectively\\
$\Oc=J\sqcup L$ & $J\colon\ord_P\widehat\delta_i\ge\alpha$,
 $L\colon-\alpha<\ord_P\widehat\delta_i<\alpha$\\
$\widehat\delta_i,\ \widehat m_i,\ n_i,\ M_i$ & Class coordinate, individual mass, size and total mass\\
$\beta_i,\ v_i=M_i\beta_i$ & Cube root of the scaled leading coefficient and its weight\\
$A$ & Complex symmetric leading matrix\\
$\theta_{ij}\in\Omega_3$ & Cube-root phases of leading inverse distances\\
\bottomrule
\end{tabular}
\end{center}

Whenever a link is present, fix a linked class $o\in J$ and use the following normalization throughout the calculation at that point.
\begin{equation}\label{scale}
 \begin{aligned}
 t^3&=\widehat\delta_o,\quad b_i^3=\widehat\delta_o\widehat\delta_i,\quad
 \beta_i=b_i(0),\quad V_i=M_i b_i &&(i\in I),\\
 z_j&=\widehat\delta_j/\widehat\delta_o,\quad y_{ij}=\widehat u_{ij}
 &&(j\in J,\ i\in I).
 \end{aligned}
\end{equation}
Here $\ord t=q_*$, each $b_i$ is a holomorphic unit, and each $z_j$ is holomorphic. Take $\beta_i=1$ on the neighbors of $o$. Indeed $\widehat\delta_o/s^\alpha$ tends to a nonzero constant $c_o$, so $b_i(0)^3=c_o d_i$. This is the common rescaling allowed after \eqref{lead}. Equivalently we now take the leading term of $\widehat u_{ij}$ relative to $t^{-2}$ for $i,j\in I$. The notation $O(t^a)$ means order at least $a q_*$ in $s$. No assumption that $t$ is a local parameter will be needed.

We will use the same rescaled row at every point with a link. For each internal edge,
\[
 \widehat u_{ij}=-\theta_{ij} b_i b_j t^{-2}
          \left(1-\frac{t^6}{b_i^3 b_j^3}\right)^{1/3}
 \qquad (i,j\in I),
\]
where the final factor tends to one. Since $\theta_{ij}^{-2}=\theta_{ij}$, multiplying the row for class $i$ in \eqref{rows} by $b_i^2/t$ gives
\begin{equation}\label{scaled}
 (AV)_i+t^2 b_i^2\sum_{j\in J}\frac{M_jz_j}{y_{ij}^2}
       +\frac{b_i^2}{t}\sum_{l\in L}M_l \widehat\delta_l \widehat D_{il}=O(t^6)
       \qquad(i\in I).
\end{equation}
Indeed $\widehat\delta_j=b_j^3/t^3$ inside $I$, so each internal summand after multiplication is its weight times $\theta_{ij} b_j(1+O(t^6))$. The weight on the diagonal is $M_i-\widehat m_i$, as in \eqref{A}. For future use, when $\Oc=J$, all internal products in $\Oc$ are $O(t^6)$. Thus $\mathcal D_{\Oc}-\mathcal U_{\Oc}=O(t^6)$, while $\mathcal D_I=O(t^4)$. The partition identity \eqref{split} then gives
\begin{equation}\label{decay}
 \mathcal U_I=O(t^4),\qquad \mathcal U_{\Oc}=\mathcal U_{\Oc}(0)+O(t^6)
 \qquad(\Oc=J).
\end{equation}
The same estimates hold with $s^{q_*}$ in place of $t$ if there is no link.

\section{One class outside the maximal order}\label{sec:one}

The variation identity \eqref{variation} requires a pole of a row sum. We first show why such a pole is impossible with at most five values. The additional information for $p=5$ will be needed in the six-value case.

\begin{proposition}\label{one}
Suppose $\Oc=\{o\}$ and $4\le p\le5$. Then $Av=0$. If $S\ne\varnothing$, necessarily $p=5$, $|S|=3$ and $|T|=2$. In particular, for $p=4$ every row sum is holomorphic at the point.
\end{proposition}
\begin{proof}
If $S$ is empty, all rows in $I$ are holomorphic. Equation \eqref{HH} after grouping, $\sum_i M_iH_i=2U_0$, gives the same conclusion for $H_o$, and \eqref{lead} gives $Av=0$. Henceforth assume $S\ne\varnothing$. Then $o\in J$, and we use \eqref{scale} with $y_i=y_{io}$, $h_i=y_i(0)$ and $M_I=\sum_{i\in I}M_i$.

\smallskip\noindent\emph{The unlinked classes.}
By separating the cross terms of $U_0$ and using \eqref{decay}, we obtain
\begin{equation}\label{mom}
 \sum_{i\in I} M_i y_i=\sum_{i\in T}M_i h_i+O(t^4),\qquad
 \left|\sum_{i\in T}M_i h_i\right|>M_I,\qquad
 \sum_{i\in T}M_i h_i^3=M_I .
\end{equation}
For the strict inequality, $U_0=\mathcal U_{\Oc}(0)+M_o\sum_T M_i h_i$, $|\mathcal U_{\Oc}(0)|\le W_{\Oc}$, and $U_0>W_I+W_{\Oc}+M_oM_I$. For the last equality use $h_i^3=1-\beta_i^3$ and \eqref{lead}. The strict inequality rules out $T=\varnothing$. If $T$ were a single class $i$, the cubic equality would give $M_i|h_i|=M_i^{2/3}M_I^{1/3}\le M_I$. Thus $|T|\ge2$. Since $|S|\ge2$ as well, $|T|\le3$ and $A_{TT}$ is invertible.

\smallskip\noindent\emph{Orders of vanishing on the links.}
For $i\in S$ let $w_i=\ord y_i$ and $w=\min_{i\in S}w_i$. In \eqref{scaled} the sole exterior term is $M_ot^2 b_i^2/y_i^2$, so $0<w_i\le q_*$. Now $b_i^3=1-y_i^3$ gives $V_S-v_S=O(s^{3w})$. In the $T$ rows the exterior terms are $O(t^2)$. Subtracting the limiting equations and using $A_{TT}^{-1}$ gives
\[
 V_T-v_T=O(s^{3w})+O(t^2)=o(s^w).
\]
The same estimate holds for $y_i-h_i$ on $T$, since $h_i\ne0$.

In the first equality of \eqref{mom} the coefficient of $s^w$ can therefore come only from the smallest $w_i$. This minimum must occur at least twice. Multiplying the row of $o$ by $\widehat\delta_o$ gives $\sum_{i\in S}M_i b_i^3/y_i^2=O(1)$, whose strongest pole comes from the largest $w_i$. The maximum also occurs at least twice. As $|S|\le3$, these two sets cannot be disjoint. All the $w_i$ are therefore equal. Writing $Y_i=\lim y_i/s^w$ for $i\in S$ we can now conclude that
\begin{equation}\label{Y}
 \sum_{i\in S}M_iY_i=0,\qquad
 \sum_{i\in S}\frac{M_i}{Y_i^2}=0.
\end{equation}
Two terms would force their ratio to be real and negative in the first equality and its square to be negative in the second. Hence $|S|=3$, $p=5$ and $|T|=2$. If $w<q_*$ the exterior terms of \eqref{scaled} vanish in the limit and $Av=0$.

\smallskip\noindent\emph{Excluding $w=q_*$.}
Suppose equality holds. Then $V_S-v_S=O(t^3)$ and $V_T-v_T=O(t^2)$. The $T$ rows of \eqref{scaled} give
\[
 V_T=v_T+t^2 Z+O(t^3),\qquad A_{TT}Z=-M_o e,\qquad
 a_i=\beta_i^2,\quad e_i=\beta_i^2/h_i^2\quad(i\in T).
\]
In particular $Z\ne0$. In each $S$ row, $(AV)_i-(Av)_i=O(t^2)$ and $b_i=1+O(t^3)$. Therefore $(y_i/t)^{-2}$ differs from its nonzero limit by $O(t^2)$. Factoring the difference of squares gives $y_i=c_i t+O(t^3)$, where $c_i=\lim y_i/t\ne0$. The first relation in \eqref{Y} implies $\sum_S M_i c_i=0$.

Subtract the limits in $\sum_I M_i b_i^3=-M_ot^6$ and in the first relation of \eqref{mom}. Divide by $t^2$ and pass to the limit. The $S$ contributions disappear by the estimates just proved. On $T$ the derivative of $y_i$ with respect to $b_i$ is $-b_i^2/y_i^2$. We thus get $a^TZ=e^TZ=0$. In two dimensions both vectors belong to the same one-dimensional annihilator of $Z$. Their proportionality forces both $h_i^2$ to coincide. Write $h_i=\pm h$ and let $M_{\pm}$ be the corresponding signed sum of the two masses $M_i$. Then $M_{\pm}h^3=M_I$ gives $|M_{\pm}h|=|M_{\pm}|^{2/3} M_I^{1/3}\le M_I$, contrary to \eqref{mom}.
\end{proof}

\begin{corollary}\label{fiveonly}
For fixed positive masses the set of solutions in $\mathcal S_n^0$ with $r\le5$ is finite.
\end{corollary}
\begin{proof}
Otherwise Section~\ref{sec:arc} gives an arc. At a pole of a row sum Lemma~\ref{four} forces $p=4$ and $|\Oc|=1$. Proposition~\ref{one} makes every row holomorphic there, contradicting Lemma~\ref{pole}.
\end{proof}

\section{How many coordinates must vary?}\label{sec:fixed}

The preceding argument counts all nonzero values. To count only the varying ones, we must control a row whose own coordinate is constant. The following observation also supplies the arithmetic input for the two-mass problem.

\subsection{Reduction of the leading matrix}
Let $K=\Q(\omega)$, $\pi=1-\omega$ and reduce $\Z[\omega]$ to $\mathbb F_3$ by sending $\omega$ to $1$. The kernel is $(\pi)$. Indeed $a+b\omega=(a+b)-b\pi$ and $\pi^2=-3\omega$. For a nonzero element of $\Z[\omega]$ let $\val$ be the largest power of $\pi$ dividing it, measured by its exponent. This is finite because $|a+b\omega|^2=a^2-ab+b^2$ is a positive integer for a nonzero element and $|\pi|^2=3$. The absence of zero divisors in $\mathbb F_3$ gives additivity on products after the powers of $\pi$ have been removed. Extend $\val$ to $K$ by subtraction on quotients and set $\val(0)=+\infty$. For sums the order is at least the smaller order, with equality for unequal orders, as is seen by factoring out the lower power. Congruence modulo $\pi^d$ means that the difference has order at least $d$. Every nonzero rational number has even order since $\pi^2=-3\omega$ and an integer prime to three has order zero. We abbreviate analytic order at the current point by $\ord=\ord_P$ and arithmetic order in $K$ by $\val=\val_\pi$. Reduction modulo $\pi$ below applies first to the matrix and its cofactors, without any rationality hypothesis on the real masses.

\begin{lemma}\label{arith}
Suppose $Av=0$ at a Gale pole. Then $\sum_{i\in I}n_i\equiv1\pmod3$, and $(\widehat m_i\beta_i)_{i\in I}$ is proportional over $\C$ to a vector $Z\in\Z[\omega]^p$ all of whose entries have the same nonzero residue modulo $\pi$. In particular,
\begin{equation}\label{unit}
 \sum_{i\in I}\frac{n_iZ_i^3}{\widehat m_i^2}=0,\qquad
 \sum_{i\in I} n_i\eta_i Z_i\not\equiv0\pmod\pi
        \quad(\eta_i\in\Omega_3).
\end{equation}
Every $H_l$ with $l\in L$ has a pole at this point.
\end{lemma}
\begin{proof}
The matrix $B=A\diag(n_i)$ has entries in $\Z[\omega]$ and annihilates $(\widehat m_i\beta_i)_I$. Its determinant vanishes, so its reduction $\one(n_i)_{i\in I}^T-\Id$ is singular. A vector in the reduced kernel must be constant. A nonzero such vector requires $\sum_I n_i=1$ in $\mathbb F_3$, and the reduced rank is $p-1$. A minor of size $p-1$ is therefore nonzero modulo $\pi$. The corresponding column of the adjugate of $B$ gives a vector $Z$ with nonzero reduction. Since $B$ also has rank $p-1$ over $\C$, this proves proportionality. Substitution in \eqref{lead} gives the first identity of \eqref{unit}. The second follows from the common residue. This argument reduces only matrix entries and minors, so it applies to arbitrary positive real masses.

For $l\in L$ write $\nu_l=\ord \widehat\delta_l$ and let $d_l$ be its leading coefficient. The terms from $I$ in $H_l$ have pole order $(\alpha-\nu_l)/3$. Their leading sum is a common nonzero factor times $\sum_I M_i\eta_i\beta_i$, with the factor containing a cube root of $d_l$. By \eqref{unit} this sum is nonzero. For any other class $j\notin I$ we have $\ord \widehat\delta_j>-\alpha$, so the corresponding inverse distance has strictly lower pole order if it has a pole at all. This includes the internal edge of $l$ when present.
\end{proof}

\subsection{Constant coordinates}
This subsection proves the additional assertions about varying coordinates and dimension. The two-mass proof resumes in Section~\ref{sec:two} and uses only Lemma~\ref{arith} from this section.
\begin{proof}[Proof of Theorem~\ref{five}]
First consider an arc constructed as in Section~\ref{sec:arc}. Suppose at most five classes vary. By Corollary~\ref{fiveonly} we may assume that at least one nonzero class is constant. At any Gale pole all classes in $I$ vary. If these were all the varying classes, every squared distance involving them would tend to zero and all other distances would be constant. This contradicts the constancy of $\mathcal D$ since the vanishing terms are strictly positive on the real arc. Lemma~\ref{four} now forces $p=4$ and exactly one varying class $o$ outside $I$.

We claim that $Av\ne0$ at every Gale pole in this situation. Otherwise each constant class $c$ lies in $L$, so $H_c$ has a pole by Lemma~\ref{arith}. In the squared-distance expression the only possible source is the edge to $o$. Thus $\widehat\delta_o\to1/\widehat\delta_c$ for every $c$, leaving just one constant class. If $\widehat\delta_c^2\ne1$, only $\widehat D_{co}$ can diverge in $\mathcal D$, which is impossible. If $\widehat\delta_c^2=1$, class $c$ is a singleton by \eqref{pair}. The only possible compensating term is an internal edge of $o$. With $z=\widehat\delta_c\widehat\delta_o\to1$ its ratio satisfies
\[
 (\widehat D_{oo}/\widehat D_{co})^3=(1+z)^{-2}\longrightarrow 1/4.
\]
Cancellation in $\mathcal D$ would require the ratio to tend to a negative real number, since both edge weights are positive. This proves the claim.

By \eqref{lead} we now have $S\ne\varnothing$ at every Gale pole. Only $o$ can be linked, so $\widehat\delta_o\to0$. Each $H_c$ for a constant class is therefore holomorphic there by its squared-distance expression, and elsewhere by its inverse-distance expression. Hence it is constant. Remove the constant edges from the squared-distance expression alone. For the total mass $M_{\rm mov}$ of the varying classes, put
\[
 G_c=\sum_{i\ {\rm varying}} M_i g(\widehat\delta_c \widehat\delta_i)
\]
on the real arc. At the pole the meromorphic sum $\sum M_i\widehat D_{ci}$ has only one surviving term $M_o\widehat D_{co}(0)$, of modulus $M_o$. Since the sum is constant and positive at a real point, $G_c=M_o$ for every constant class $c$.

We show that some $G_c>M_{\rm mov}/2$. With one constant label this follows from \eqref{strict}. If both signs occur among constant entries, choose $c$ with $\widehat\delta_c\sum_{i\ {\rm varying}}M_i\widehat\delta_i\ge0$. The tangent inequality $g(z)\ge1+2z/3$, obtained from $g''>0$, gives $G_c\ge M_{\rm mov}$. Otherwise there are at least two constant labels of the same sign. Reverse all signs if needed and choose the smallest constant entry, so $0<\widehat\delta_c<0.81$ by \eqref{pair}. If every varying label contributes a factor greater than $1/2$, we are done. If not, write $-a$ for the most negative entry, at a label of mass $m_*$. Then $a \widehat\delta_c\ge2^{3/2}-1>1.8$. Another negative label exists, and its mass exceeds $3m_*$ by \eqref{E}, since $(2/3)a^2>3$. Both labels vary. All other negative entries have modulus below $0.65/a$ by \eqref{pair}, so all remaining factors exceed $g(-0.65)>0.7$. Therefore
\[
 G_c>0.7(M_{\rm mov}-m_*)>0.7\cdot\tfrac34 M_{\rm mov}>M_{\rm mov}/2 .
\]
There can be only one varying class of mass greater than half the varying mass. Consequently the same class $o$ lies outside $I$ and tends to zero at every Gale pole. Its coordinate has no pole anywhere on $X$, contradicting its variation.

For any given nonconstant analytic arc, restrict to a subinterval with fixed signs and classes. This is possible because a nonzero analytic difference has isolated zeros, as follows from its first nonzero Taylor coefficient. Impose the equalities defining these classes, the signs and all constant coordinates of the arc as additional constraints. This semialgebraic set is infinite. Section~\ref{sec:arc} gives a Nash arc on which no original class can split and no fixed entry can start varying. Thus the new arc has at most the original number of varying classes. This proves the first assertion. The same construction after fixing one nonzero entry proves the second assertion for $r\le6$, since at most five classes could vary.

Finally, on a smooth submanifold of dimension $h\ge1$, the $r$ class coordinates have differential of rank $h$ in local parameters, since the positive inverse distances are smooth functions of those coordinates. Project to $h$ coordinates giving an invertible minor. By the inverse function theorem the image contains an open ball. Fixing $h-1$ of these coordinates at its center leaves infinitely many solutions. At most $r-h+1$ classes can vary on the extracted arc, so $r-h+1\ge6$.
\end{proof}

\section{Two exterior classes with rapidly vanishing coordinates}\label{sec:two}

We return to Theorem~\ref{main-cospherical}. If infinitely many solutions existed, Proposition~\ref{realbound} and Corollary~\ref{fiveonly} would give an arc with precisely six values. After division by the smaller active mass, there would be two singleton classes of mass $1$, called \emph{light}, and four classes of individual mass $R>1$, called \emph{heavy}. We denote the light classes by $+$ and $-$ according to their signs on the real arc. These symbols refer to fixed labels everywhere on $X$.

Our goal is to show that $H_+$ and $H_-$ are holomorphic at every Gale pole. By Lemma~\ref{four}, $p$ is either four or five. When $p=5$, Proposition~\ref{one} gives $Av=0$ and determines the number of linked dominant classes whenever a link is present. When $p=4$, we must control the interaction between the two classes in $\Oc$. We start with $\Oc=J$. The next result uses only positivity of the masses.

\begin{proposition}\label{two}
If $p=4$ and $\Oc=J$ consists of two classes, all row sums are holomorphic at the point and $Av=0$.
\end{proposition}
\begin{proof}
If $S=\varnothing$, the assertion follows from Section~\ref{sub:groups} and \eqref{lead}. We may therefore assume $S\ne\varnothing$.

\smallskip\noindent\emph{Identifying the linked classes.}
We first rule out the possibility that there are only two distinct leading coefficients $d,e$ in $I$. Let $B,C$ be the total masses associated to them. Then $Bd+Ce=0$. For one exterior class $j$ put $z=\lim s^{-\alpha}\widehat\delta_j$ and choose $a^3=1-dz$, $b^3=1-ez$. If $a,b$ are nonzero, the limiting $\widehat u_{ij}$ are $a$ or $b$ times phases. Let $P_a,P_b$ be the sums of these phases with weights $M_i$ in the respective groups. Multiplying the row of $j$ by $s^\alpha$ and taking the limit gives
\[
 dP_a/a^2+eP_b/b^2=0,\qquad
 P_a/(Ba^2)=P_b/(Cb^2)=:\gamma .
\]
Here the inverse squares of the phases are the phases themselves. If $|\gamma|>1$, the bounds $|P_a|\le B$ and $|P_b|\le C$ give $|a|,|b|<1$, contrary to $Ba^3+Cb^3=B+C$. Thus the limiting sum of inverse distances from $j$ to $I$ satisfies $|P_a a+P_b b|=|\gamma|(B+C)\le B+C$. If $a=0$, the bound is $C(1+B/C)^{1/3}<B+C$, and the case $b=0$ follows by interchange. Multiplying these bounds by $M_j$ and summing over $J$, we obtain $U_0\le W$ by \eqref{decay} and $|\mathcal U_{\Oc}(0)|\le W_{\Oc}$. This contradicts \eqref{strict}.

There are consequently at least three distinct leading coefficients. Because $S\ne\varnothing$ and each linked exterior class needs two neighbors with the same leading coefficient, exactly one pair in $I$ can be linked. Write $S=\{1,2\}$, and denote by $J_*$ the nonempty set of exterior classes linked to this pair.

\smallskip\noindent\emph{A common order for the vanishing inverse distances.}
Use \eqref{scale} with $o\in J_*$. For each $j\in J_*$, $z_j(0)=1$ and $y_{ij}^3=1-z_j b_i^3$. Multiplying its row by $\widehat\delta_o$ and moving the bounded terms to the other side gives
\begin{equation}\label{twoy}
 M_1b_1^3/y_{1j}^2+M_2b_2^3/y_{2j}^2=O(1).
\end{equation}
The two vanishing inverse distances must have equal orders. Their ratio $r_j=y_{2j}/y_{1j}$ satisfies $r_j(0)^2=-M_2/M_1$, so $r_j(0)^3\ne1$. Since
\[
 y_{1j}^3(1-r_j^3)=z_j(b_2^3-b_1^3),
\]
the order of $y_{1j}$ is the same positive integer $h$ for every $j\in J_*$. With $Y_{ij}=\lim y_{ij}/s^h$ and $D_*=\lim(b_2^3-b_1^3)/s^{3h}\ne0$ this gives
\begin{equation}\label{Dstar}
 Y_{1j}^3-Y_{2j}^3=D_*,\qquad
 M_1/Y_{1j}^2+M_2/Y_{2j}^2=0.
\end{equation}

\smallskip\noindent\emph{Cancellation of the leading terms.}
Our first goal is to show that
\begin{equation}\label{cancel}
 \sum_{j\in J_*}M_j/Y_{ij}^2=0\qquad(i=1,2).
\end{equation}
When $h>q_*$, take the coefficient at order $2q_*-2h<0$ in \eqref{scaled}. Only linked terms contribute, giving \eqref{cancel} since $z_j(0)=1$. For $h\le q_*$ we instead use constancy of $\mathcal U$.

Indeed $b_i^3=1-y_{io}^3=1+O(s^{3h})$ on $S$. The $T$ rows in \eqref{scaled} and invertibility of $A_{TT}$ yield
\[
 \epsilon_s:=\max_{i\in I}|b_i-\beta_i|
   =O(|s|^{3h}+|t|^2)=o(|s|^h).
\]
For $j\in J_*$, $z_j=(1-y_{1j}^3)/b_1^3=1+O(s^{3h})$. Thus $y_{ij}-y_{ij}(0)=o(s^h)$ for $i\in T$, where the limiting inverse distances are nonzero.

An unlinked $j\in J$ requires more care since the rate at which $z_j$ approaches $z_j(0)$ is unknown. Near $Z_0=z_j(0)$ define
\[
 F(Z)=\sum_{i\in I} M_i(1-Z\beta_i^3)^{1/3},
\]
choosing the actual limiting roots. All radicands are nonzero there. The column sum $\sum_I M_i y_{ij}$ differs from $F(z_j)$ by $O(\epsilon_s)$. The row of $j$ multiplied by $\widehat\delta_o$ gives $\sum_I M_i b_i^3/y_{ij}^2=O(t^6)$, since the exterior products are $O(t^6)$. Differentiating $F$ therefore gives $F'(z_j)=O(\epsilon_s+|t|^6)$. If the first nonconstant Taylor term of $F$ has degree $d$, the ratio of $F(Z)-F(Z_0)$ to $(Z-Z_0)F'(Z)$ tends to $1/d$. Thus the change in this column sum is $o(|s|^h)$, also when $F$ is constant.

By \eqref{decay} neither internal potential contributes at order $h$. The coefficient of $s^h$ in $U_0$ is now
\[
 0=\sum_{j\in J_*}M_j(M_1Y_{1j}+M_2Y_{2j})
   =M_1D_*\sum_{j\in J_*}M_j/Y_{1j}^2 .
\]
The last equality follows by eliminating $M_2$ with \eqref{Dstar}. This proves \eqref{cancel} for $i=1$, and the second identity of \eqref{Dstar} gives it for $i=2$.

\smallskip\noindent\emph{Cancellation of all negative powers.}
Equation~\eqref{cancel} cancels only the coefficient of the highest possible pole. The complete principal part requires a common divisor for all linked columns. It remains to control the lower pole orders in $\sum_{J_*}M_j/y_{ij}^2$. Take a single local root $d^3=b_2^3-b_1^3$, of order $h$. Multiplying \eqref{twoy} by $y_{1j}^2$ and using $b_i^3=1+O(s^{3h})$ on $S$ gives $r_j-r_j(0)=O(s^{2h})$. Consequently
\[
 (y_{1j}/d)^3=\frac{z_j}{1-r_j^3}
              =\frac{1}{1-r_j(0)^3}+O(s^{2h}).
\]
The limiting value is nonzero, so for both $i=1,2$ we have $y_{ij}/d=c_{ij}+O(s^{2h})$ with $c_{ij}=Y_{ij}/\lim(d/s^h)$. The same divisor $d$ works for all linked columns. Hence \eqref{cancel} implies
\[
 \sum_{j\in J_*}\frac{M_j}{y_{ij}^2}
   =d^{-2}\left(\sum_{j\in J_*}\frac{M_j}{c_{ij}^2}
                 +O(s^{2h})\right)=O(1).
\]
These were the only possibly singular terms in the squared-distance expressions of $H_1,H_2$. All row sums are now holomorphic, so the coefficients $-\beta_i(Av)_i$ vanish for all $i\in I$.
\end{proof}

\section{Intermediate orders and the light classes}\label{sec:mixed}

It remains to understand $L\ne\varnothing$. When $Av=0$, Lemma~\ref{arith} forces a pole in every row in $L$. When $Av\ne0$, one of those same rows gives a linear relation among the leading coefficients. We first isolate the estimate common to both arguments.

\begin{lemma}\label{middle}
If $\Oc=\{o,l\}$ with $o\in J$ and $l\in L$, then $H_l$ is holomorphic.
\end{lemma}
\begin{proof}
Let $C=I\cup\{l\}$. All inverse distances involving $o$ are bounded, so $\mathcal U_C$ is bounded by constancy of the total potential and subtraction of the terms involving $o$. The internal squared distances in the class $o$ are bounded since $\widehat\delta_o\to0$. Equation \eqref{split} now bounds $\mathcal D_C$. Every term of $\mathcal D_C$ tends to zero except possibly the internal term of $l$. When present, this term has a positive coefficient, so $\widehat D_{ll}$ is bounded as well. Finally $\widehat\delta_o\widehat\delta_l\to0$, and the squared-distance expression of $H_l$ is bounded.
\end{proof}

\subsection{Consequences when the leading vector is in the kernel}
\begin{lemma}\label{kernel}
If $Av=0$, both masses occur in $I$, and classes in $I$ with the same leading coefficient have the same individual mass. If in addition $L\ne\varnothing$, then $\Oc=L$ has two classes and both light classes lie in $T$.
\end{lemma}
\begin{proof}
If $I$ had only one mass, clearing its square in \eqref{unit} would give $\sum_I n_i Z_i^3=0$. Its reduction is nonzero by the common residue of $Z_i$ and $\sum_I n_i\equiv1$. The same contradiction holds if $R$ is rational with $\val R=0$, since $R^2\equiv1\pmod\pi$. If two equal leading coefficients belonged to different masses, choose the same root $\beta_i$ for both. Proportionality in Lemma~\ref{arith} then expresses $R$ as a ratio of two $Z_i$. This ratio has order zero and belongs to $K\cap\R=\Q$, as is seen by taking imaginary parts. This proves the first two claims.

Suppose $L\ne\varnothing$. If it has only one class and $S$ is empty, only that row can have a pole, which contradicts $\sum M_iH_i=2U_0$ and Lemma~\ref{arith}. If $S$ is nonempty, there must be a linked $o\in J$, so Lemma~\ref{middle} contradicts Lemma~\ref{arith}. Consequently $\Oc=L$ has two classes and $S$ is empty.

If a light class $l$ were in $L$, the other light class would lie in $I$ and the other member $j$ of $L$ would be heavy. Since $l$ is a singleton and $\widehat D_{li}\to0$ for $i\in I$, the pole of $H_l$ forces a pole of $\widehat D_{lj}$. The constant total $\mathcal D$ then requires the internal edge of $j$ to exist and $\widehat D_{jj}$ to have a pole. Thus $\widehat\delta_l\widehat\delta_j\to1$ and $\widehat\delta_j^2\to1$. Both coordinates have the same limit, either $1$ or $-1$. In the two inverse-distance rows we may therefore use the same cube root of this limit. The leading sums have the same nonzero prefactor times $\sum_I n_i\eta_i Z_i$ and $\sum_I n_i\eta_i' Z_i$ respectively. Since each $H_i$ in $I$ is holomorphic, cancellation in $H_l+n_jRH_j$ requires
\[
 n_j R=-\frac{\sum_I n_i\eta_i Z_i}{\sum_I n_i\eta_i' Z_i}.
\]
By \eqref{unit} this is real, belongs to $K$ and has order zero. Hence $R$ is rational and $\val R=-\val n_j\le0$. Order zero has already been excluded. If $\val R<0$, all heavy summands of the first identity in \eqref{unit} reduce to zero, whereas its sole light summand is a unit. This contradiction places both light classes in $I=T$.
\end{proof}

\subsection{The remaining pole pattern}
Suppose now that $Av\ne0$. Proposition~\ref{one} excludes $p=5$. As \eqref{lead} requires $S\ne\varnothing$, at least one exterior class is linked. Proposition~\ref{two} excludes $\Oc=J$. Thus $p=4$ and $\Oc=\{o,l\}$ with $o\in J$ linked and $l\in L$. We use \eqref{scale} again. In particular $\beta_i=1$ on $S$, and $2\le |S|\le3$ by the link condition and balance. By Lemma~\ref{middle} the possible leading pole in $H_l$ cancels. Taking its coefficient, as in the last paragraph of Lemma~\ref{arith}, gives
\begin{equation}\label{eta}
 \sum_{i\in I}\eta_i v_i=0,\qquad \eta_i\in\Omega_3 .
\end{equation}
We will prove that $S$ can contain only heavy classes. The distinction between two and three linked classes arises because the unlinked block $A_{TT}$ has size two in the first case and size one in the second.

\begin{lemma}\label{threeS}
If $Av\ne0$ and $|S|=3$, all three linked classes are heavy.
\end{lemma}
\begin{proof}
Write $T=\{a\}$, $B_0=\sum_S M_i$, and take $\beta_a=-\tau$, where $\tau>0$ and $B_0=M_a\tau^3$ by balance. Equations \eqref{eta} and $(Av)_a=0$ give respectively
\begin{equation}\label{threesums}
 \sum_S M_i\eta_i/\eta_a=M_a\tau,\qquad
 \sum_S M_i\theta_{ai}/\theta_{aa}=(M_a-\widehat m_a)\tau .
\end{equation}
Assume that one linked class is light. The three weights then include $1$ and at least one number greater than $1$. A nonnegative real sum of three weighted cube roots of unity is at most $B_0$. If smaller, the two nonreal directions must have equal positive weights to cancel their imaginary parts, and the real direction must have at least that weight to keep the real part nonnegative. Thus each direction occurs once. The common weight must be $1$, since otherwise the weight $1$ would have to be on the real direction, which is too small. Hence the only smaller possibility is $B_0-3$, with two light weights and a heavy weight $n_iR$. The two sums in \eqref{threesums} differ by $\widehat m_a\tau>0$, so they must be $B_0$ and $B_0-3$, in this order. The first equality implies $\tau=1$ and the difference implies $\widehat m_a=3$. Both light classes are already in $S$, so $R=3$. Now $B_0=M_a$ would give $2+3n_i=3n_a$, which is impossible.
\end{proof}

\subsection{The first variation when two classes are linked}
Assume $Av\ne0$, $S=\{1,2\}$ and $T=\{a,b\}$. The next equation retains the contribution of the class $l$ at its actual order, which may depend on the point of $X$.

\begin{lemma}\label{sigma}
For the same phases as in \eqref{eta} one has
\begin{equation}\label{first}
  (\beta_a^2,\beta_b^2)A_{TT}^{-1}\eta_T=0 .
\end{equation}
\end{lemma}
\begin{proof}
Both components of $(Av)_S$ are nonzero. Indeed, by \eqref{lead} their scalar product with $v_S$ is zero and neither entry of $v_S$ vanishes. Thus both $H_i$, $i\in S$, have pole order $2q_*$. Only $M_o/y_{io}^2$ can produce a pole in their squared-distance expressions. Hence $\ord y_{io}=q_*$ and $b_i=1+O(s^{3q_*})$ on $S$.

Write $\nu_l=\ord \widehat\delta_l$. The pole order $(\alpha-\nu_l)/3$ of $\widehat u_{il}$ is integral, so $3$ divides $\nu_l$. Choose a local cube root $a_l^3=\widehat\delta_l$ and set $\sigma=t a_l$. Then
\[
 0<\ord\sigma=q_*+\nu_l/3<2q_*,
 \qquad \widehat u_{il}=-\eta_i b_i a_l t^{-1}
       \left(1-\frac{t^3}{b_i^3a_l^3}\right)^{1/3}.
\]
The final factor tends to one. Taking the leading coefficient of $H_l$ in this expression yields precisely \eqref{eta}. Substitution into \eqref{scaled} now gives the contribution of $l$ as $M_l\sigma\eta_i(1+o(1))$, using $\eta_i^{-2}=\eta_i$. For $i\in T$ the contribution of $o$ is $O(t^2)=o(\sigma)$, and $V_S-v_S=O(s^{3q_*})=o(\sigma)$. Subtract $(Av)_T=0$ in those rows, divide by $\sigma$, and pass to the limit. Lemma~\ref{four} gives
\[
 \frac{V_T-v_T}{\sigma}\longrightarrow -M_l A_{TT}^{-1}\eta_T .
\]
The balance equation multiplied by $\widehat\delta_o$ reads $\sum_I M_i b_i^3=-M_l\sigma^3-M_o t^6$. Subtract its limiting identity, divide by $\sigma$ and take the limit. The $S$ terms and the right side tend to zero. On $T$, factoring the difference of cubes leaves $3\beta_i^2$ times the corresponding limit just computed. This proves \eqref{first} without requiring $\sigma$ to be a local parameter. The phase normalization in the next lemma is applied only after this limit has been obtained, so it does not affect the first-order relation.
\end{proof}

\subsection{The divisibility obstruction}
\begin{lemma}\label{twoS}
If $Av\ne0$ and $|S|=2$, both linked classes are heavy.
\end{lemma}
\begin{proof}
We first simplify the phases in the homogeneous equations \eqref{lead}, \eqref{eta} and \eqref{first}. Multiply $\beta_i$ by $\eta_i$ for $i=a,b$, dividing the corresponding row and column of $A$ by the same factor. Then $\eta_a=\eta_b=1$. To check \eqref{first}, write $P=\diag(\eta_a,\eta_b)$ before the change. The block becomes $P^{-1}A_{TT}P^{-1}$ and the columns $(\beta_i^2)_T,\eta_T$ are both multiplied by $P^{-1}$, since $\eta_i^2=\eta_i^{-1}$. The scalar in \eqref{first} is unchanged. Multiplying the entire matrix by a common phase now makes $\theta_{ab}=1$ and preserves all three homogeneous relations.

For $i=a,b$ put
\[
 w_i=\widehat m_i\beta_i,\qquad
 \Lambda_i=n_i-(n_i-1)\theta_{ii},\qquad
 f_i=\sum_{j=1,2}M_j(\theta_{ij}-\eta_j).
\]
Since $\Lambda_i\equiv1\pmod\pi$, the denominators below do not vanish. Subtracting the $i$th equation of $(Av)_T=0$ from \eqref{eta} gives the first relation below, and \eqref{eta} itself gives the second. The third follows from \eqref{first}.
\begin{equation}\label{threeeq}
 \Lambda_iw_i=f_i,\qquad
 \sum_{i\in T}n_iw_i=-M_1\eta_1-M_2\eta_2,\qquad
 \sum_{i\in T}\frac{n_i\beta_i^2}{\Lambda_i}=0 .
\end{equation}
Indeed multiplication by $A_{TT}$ sends $(n_i/\Lambda_i)_T$ to the constant column with entry $\sum_T n_i/\Lambda_i-1$. This entry is nonzero by invertibility, proving its proportionality to $A_{TT}^{-1}\one$.

We use two arithmetic steps. First the linear relation forces the relevant mass ratio to be rational, and a quadratic identity shows it is a $\pi$-unit. Only then do we compare the orders of a difference and a quotient modulo successive powers of $\pi$.

\smallskip\noindent\emph{Determining the field of the masses.}
Suppose $M_1=1$ is light and put $Y=M_2$. Substitution of the first relation into the second in \eqref{threeeq} gives $C_1+C_2Y=0$, where
\[
 C_j=\eta_j+\sum_{i\in T}\frac{n_i(\theta_{ij}-\eta_j)}{\Lambda_i}
        \equiv1\pmod\pi .
\]
Thus $Y=-C_1/C_2\in K\cap\R=\Q$ and $Y\equiv-1\pmod\pi$. In particular $Y\ne1$, so $Y=n_2R$. Both $w_i$ now belong to $K$ and have order at least one for $\val$.

Eliminating the cross term in $v^TAv=0$ using $(Av)_T=0$ yields $v_S^TA_{SS}v_S=v_T^TA_{TT}v_T$. Written out, this reads
\[
 2Y\theta_{12}+(1-1/n_2)Y^2\theta_{22}
 =\sum_{i\in T}n_i(n_i-1)\theta_{ii}w_i^2+2n_an_bw_aw_b .
\]
The right side has order at least two. If $3\mid n_2$, the two left terms have orders zero and strictly negative respectively, which is impossible. Therefore $R=Y/n_2$ is rational of order zero. All individual masses have order zero, and $\beta_i=w_i/\widehat m_i$ for $i\in T$ can now be treated in $K$.

\smallskip\noindent\emph{Comparing two successive powers of $\pi$.}
Set $B_0=1+Y>0$, $d=\val B_0$, and $X_i=n_if_i^2/(\widehat m_i^2\Lambda_i^3)$ for $i\in T$. The last relation in \eqref{threeeq} and the cubic balance in \eqref{lead} become
\begin{equation}\label{Xi}
 X_a+X_b=0,\qquad
 -B_0=X_af_a+X_bf_b=X_a(f_a-f_b).
\end{equation}
Each $X_i$ has even order at least two because $n_i$ is rational, $\val f_i\ge1$, and $\widehat m_i,\Lambda_i$ have order zero. Hence $d\ge3$, and $d\ge4$ by rationality of $B_0$. In particular $f_a-f_b\ne0$ has even order at most $d-2$.

Put $P_i=\theta_{i1}-\theta_{i2}$ and $E=\eta_1-\eta_2$. Then
\[
 f_i=P_i-E+B_0(\theta_{i2}-\eta_2).
\]
The last term has order at least $d+1$. Consequently $P_a-P_b$ is nonzero and has the same order as $f_a-f_b$. Differences of distinct cube roots of unity have squared modulus three and order one. Thus $|P_a-P_b|^2\le12<27$, so this element of $\Z[\omega]$ cannot be divisible by $\pi^3$. Its order is positive and even, hence two.

If both $f_i$ had order at least two, the second relation in \eqref{threeeq} would give $E+B_0\eta_2\equiv0\pmod{\pi^2}$, forcing $E=0$. The formula for $f_i$ would then force both $P_i=0$, contrary to $P_a-P_b\ne0$. Since their difference has order two, both $f_i$ must have order one. The quotient $F=f_a/f_b$ therefore satisfies $\val(F-1)=1$. On the other hand \eqref{Xi} gives
\[
 F^2=-\frac{n_b\widehat m_a^2}{n_a\widehat m_b^2}
       \left(\frac{\Lambda_a}{\Lambda_b}\right)^3 .
\]
The cubed factor is one modulo $\pi^2$, by expanding $(1+\pi u)^3$ with $\val u\ge0$ and using $\val 3=2$. Since $F\equiv1\pmod\pi$, the rational prefactor is one modulo $\pi$ and therefore one modulo $\pi^2$ by the even order of a nonzero rational difference. This gives $F^2\equiv1\pmod{\pi^2}$. But $F=1+\pi v$ with $\val v=0$ gives $F^2\equiv1+2\pi v\not\equiv1\pmod{\pi^2}$. The contradiction excludes a light class in $S$.
\end{proof}

\Needspace{19\baselineskip}
\section{Constancy of the light rows and cospherical finiteness}\label{sec:finish}

We summarize the possibilities at an \emph{arbitrary} Gale pole of a six-value arc. Here regularity of a row means holomorphy of $H_i$. By Lemma~\ref{four}, $p$ is four or five.
\begin{center}
\small
\begin{tabular}{@{}p{.26\linewidth}p{.68\linewidth}@{}}
\toprule
Case & Location of the light classes and regularity of the rows\\
\midrule
$p=5$ &
Proposition~\ref{one} gives $Av=0$. A link forces three classes
with the same leading coefficient, all heavy by Lemma~\ref{kernel}.
Without links, the weighted row sum bounds the sole exterior row.\\[3pt]
$p=4$, $\Oc=J$ &
Proposition~\ref{two} removes the full principal part of each row,
including the case of two linked columns.\\[3pt]
$p=4$, $L\ne\varnothing$, $Av=0$ &
Lemma~\ref{arith} forces a pole in each $L$ row.
Lemma~\ref{kernel} yields $\Oc=L$ and places both light classes
in $I=T$.\\[3pt]
$p=4$, $Av\ne0$ &
There is a link. The only exterior classes are $o\in J$ and $l\in L$.
Both rows are regular by the order bound and Lemma~\ref{middle}.
Lemmas~\ref{threeS}--\ref{twoS} exclude light classes from $S$.\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{main-cospherical}]
Assume the six-value arc of Section~\ref{sec:two} exists. In the second case of the table every row is regular, including the linked rows. In each other case a light class is either in $T$ or has a regular exterior row. In particular, when $p=5$ the three linked classes, if present, must all be heavy since there are only two light labels. Thus both light rows are holomorphic at every Gale pole. Elsewhere all inverse distances are holomorphic. Compactness now makes $H_+$ and $H_-$ constant, with their real values satisfying
\begin{equation}\label{light}
 H_+,H_->M_{\rm act}-1>1,\qquad M_{\rm act}=\sum_i M_i,
\end{equation}
by \eqref{strict} and the six active classes.

Next we show that at every Gale pole at least one light class lies in $I$. For $Av=0$ this follows from Lemma~\ref{kernel}. For $Av\ne0$, if both were outside $I$, they would be $o,l$. The class $l$ would be a singleton with $\widehat D_{li}\to0$ for $i\in I$ and $|\widehat D_{lo}|\to1$. This would give $|H_l|=1$, contradicting \eqref{light}.

Consider the product $\widehat\delta_+\widehat\delta_-$. At a point where all coordinates are finite, a zero of a light coordinate would make every inverse distance incident to it have modulus one. Its row sum would have modulus at most $M_{\rm act}-1$. The same contradiction occurs at a Gale pole if a light coordinate vanishes to order greater than $\alpha$, since all its products would then tend to zero. At least one light coordinate has order $-\alpha$ there. Thus $\ord(\widehat\delta_+\widehat\delta_-)\le0$ everywhere, and $1/(\widehat\delta_+\widehat\delta_-)$ is holomorphic on $X$. It is nonzero on the real arc, so it is a nonzero constant. Its sign on the real arc gives
\[
 \widehat\delta_+\widehat\delta_-=\gamma<0 .
\]
It follows that exactly one light class lies in $I$ at each Gale pole and the other lies in $J$ with order $\alpha$. Their roles may depend on the pole.

Only now choose a pole of a row sum, as guaranteed by Lemma~\ref{pole}. This is a Gale pole, and the row must be heavy since both light sums are constant. Proposition~\ref{two} excludes $p=4$ with $\Oc=J$. In all remaining possibilities $J$ consists of just the one exterior light class. In the squared-distance row of the light class in $I$, all edges to $I$ and $L$ tend to zero. The remaining edge has weight one and squared-distance modulus $(1-\gamma)^{-2/3}<1$. This contradicts \eqref{light}. There is no such arc, so the normalized solutions and hence the similarity classes are finite.
\end{proof}

\section{Real row differences on the noncospherical branch}\label{sec:noncospherical}

\subsection{Mass normalization and real row differences}\label{nc:real-setup}

Recall the ordered masses $\ell=m_{(1)}$, $s=m_{(2)}$, $M=m_{(n)}$ and $\rho=2^{1/3}-1$ in \eqref{ordered}. Corollary~\ref{nc:ordered-finite} will prove finiteness on $\mathcal S_n^\ast$ under that condition for any number of distinct mass values. Multiplying all masses by the same positive constant preserves \eqref{ordered} and multiplies $\mu$ by that constant in \eqref{fullrows}, leaving the coordinates and distances unchanged.

Suppose the masses take the values $1$ and $R>1$. If there is only one label of mass $1$, then $\ell=1$ and $s=M=R$. Since $\rho<13/50$, the difference between the two sides of \eqref{ordered} is greater than
\[
 \frac{24}{25}R^2+\frac{74}{25}R-\frac{13}{50}>0.
\]
Thus this multiplicity is covered for every $R>1$. If there are at least two labels of mass $1$, then $\ell=s=1$ and $M=R$. For $1<R\le117/10$, condition \eqref{ordered} follows from
\[
 2+4R-\frac{13}{50}(R+2)^2>0.
\]
This quadratic lower bound, obtained by replacing $\rho$ by $13/50$, is concave in $R$ and positive at both endpoints of $[1,117/10]$. At $R=117/10$ the lower bound equals $3/5000$. A single mass value also satisfies \eqref{ordered}. For the rest of the proof it suffices to treat $R>117/10$ with at least two light labels. This range overlaps \eqref{ordered} near its lower endpoint. In Section~\ref{nc:large} we will need a bound on the number of light classes to control the support of a measure, and a separate multiplicity restriction to classify the groups in Section~\ref{sec:noncospherical-finish}.

We first record the real-variable restrictions used in this range. Normalize the smaller mass to $1$ and the larger to $R$. Reversing all Gale signs changes the sign of $\mu$ and leaves the distances unchanged, so we may take $\mu>0$. If some $\delta_i=0$, then $r_{ij}=1$ for every $j\ne i$, and the $i$th row is the mass-balance sum, which is zero. This contradicts $\mu>0$. Hence every $\delta_i$ is nonzero.

We use $g,q,k$ from Section~\ref{sec:realization}. For $h=g$ or $h=q$ define
\[
 h[u,v]=\frac{h(u)-h(v)}{u-v},\qquad
 h[u,v,w]=\frac{h[u,v]-h[v,w]}{u-w}.
\]
All arguments are less than one. At coincident arguments the formulas are interpreted by continuity. Indeed, the first difference is the average of $h'$ along the segment, and subtracting two such averages and integrating $h''$ gives the continuous extension of the second. Put
\[
 S_i=\sum_{j\ne i}m_j\delta_j^2q(\delta_i\delta_j).
\]
Subtracting the mass-balance equation from the $i$th row in \eqref{fullrows} and dividing by $\delta_i$ gives
\begin{equation}\label{nc:2}
 m_i+\frac{\mu}{\delta_i}=S_i.
\end{equation}
We use the row difference of \cite[(4.1)--(4.2), Lemma~4.1]{AFS08} and the ordering in \cite[Prop.~11, p.~139]{Alb03} in the following form. If two labels of mass $m$ have distinct coordinates $a,b$, subtracting their rows and dividing by $a-b$ gives
\begin{equation}\label{nc:3}
 m g(ab)=\sum_j' m_j\delta_j^2
                    g[a\delta_j,b\delta_j],
\end{equation}
where the prime omits the two selected labels. If $a>b>0$ have masses $m_a,m_b$, the same subtraction gives
\begin{equation}\label{nc:4}
 (m_a a-m_b b)g(ab)
 =(a-b)\sum_j' m_j\delta_j^2
                    g[a\delta_j,b\delta_j]>0.
\end{equation}
In particular, \eqref{nc:4} gives $m_a a>m_b b$. Reversing all coordinates gives the corresponding ordering for negative values by modulus. If two coordinates are equal, subtracting their original rows gives $(m_i-m_j)a g(a^2)=0$ for the two labels $i,j$ at $a$. Thus equal coordinates have equal masses. By \eqref{nc:2} their $S_i$ also agree, so we write $S_a$ for this sum at coordinate $a$. The global bounds on light values below allow arbitrary multiplicities. They require no sign pattern such as the one in \cite[Lemma~5.2]{AFS08}.

The following divided-difference estimates will be used repeatedly. Since $g'>0$ and $g''>0$, the first divided difference is positive and increasing in each argument. Also $q(z)=g[z,0]$ is positive and increasing. The function $(1-z)g(z)=(1-z)^{1/3}$ is strictly concave. Comparing it with its tangent $1-z/3$ at zero yields
\begin{equation}\label{nc:5}
 q(-v)\ge\frac{k}{1+v}\quad(v\ge0),\qquad
 q(z)\le\frac{k}{1-z}\quad(0\le z<1).
\end{equation}
The second divided difference of $(1-z)g(z)$ is $(1-w)g[u,v,w]-g[u,v]$. Concavity therefore gives
\begin{equation}\label{nc:6}
 0<g[u,v,w]\le\frac{g[u,v]}{1-w}.
\end{equation}
For $u\ge v$ we also have
\begin{equation}\label{nc:7}
 g[u,v]\ge\frac{k g(u)}{1-v},\qquad
 g[u,v]\ge k\bigl(1-(u+v)/2\bigr)^{-5/3}.
\end{equation}
For the first inequality use $1-(1-h)^k\ge k h$, with $h=(u-v)/(1-v)$. For the second, average the tangent-line lower bound for the convex function $g'$ at the midpoint of $[v,u]$.

\begin{proposition}\label{nc:light-values}
Let $(\delta,\mathbf r,\mu)\in\mathcal S_n^\ast$ have masses $1,R$, where $R>117/10$ and at least two labels have mass $1$. Call the labels of mass $1$ light and the others heavy.
\begin{enumerate}
\item The light labels form at most three value classes.
\item If the heavy coordinates are not all equal, the light labels form one class and at most two additional singleton classes.
\end{enumerate}
These are classes on the real solution, before any limiting operation. Setting aside the singleton labels describes the partition only. We retain every mass and every row in the equations.
\end{proposition}

\subsection{When the heavier coordinates coincide}\label{nc:heavy-equal}

\begin{proof}[Proof of Proposition~\ref{nc:light-values}, first step]
We show that if a light coordinate $-d$ with $0<d\le1$ occurs, or if there are three light labels whose coordinates satisfy $a\ge b>c>0$, then all coordinates of mass $R$ are equal. The first two positive coordinates in this triple may coincide.

First suppose a light label has coordinate $-d$, where $0<d\le1$. Equation~\eqref{nc:2} gives $S_{-d}=1-\mu/d<1$. By \eqref{nc:5} and monotonicity of $q$,
\begin{equation}\label{nc:9}
 \sum_{j\ne i_0}\frac{m_j\delta_j^2}{1+|\delta_j|}<\frac32,
\end{equation}
where $i_0$ is the selected label. Since $v^2/(1+v)$ is increasing, every coordinate has absolute value below $2.2$, every coordinate of mass $R$ has absolute value below $0.43$, and $\sum_jm_j\delta_j^2<5.8$.

Let $h$ be a coordinate of mass $R$ and $z$ any other coordinate. If $z=-d$, then $|hz|<0.43$. Otherwise, retain the two corresponding terms in \eqref{nc:9} and use the arithmetic-geometric mean inequality. This gives
\[
 |hz|<\frac34\sqrt{\frac{1.43\cdot3.2}{11.7}}<0.47.
\]
It follows from \eqref{nc:5} that $S_h<5.8k/0.53<R-1$. Hence $h<0$ and $\mu=|h|(R-S_h)>|h|$. For each negative light coordinate $-v$ with $v\le1$, equation~\eqref{nc:2} gives $\mu<v$. Thus every heavier coordinate has smaller absolute value than every negative light coordinate. If two heavier labels had distinct coordinates $h_1,h_2$, the left side of \eqref{nc:3} would be $R g(h_1h_2)>R$. On the other hand, both arguments in each divided difference are below $0.47$, so the derivative bound $g'(z)\le k/(0.53)^{5/3}$ bounds the right side by $5.8k/(0.53)^{5/3}<11.7<R$. This is impossible.

Now suppose three distinct light labels have positive coordinates $a\ge b>c>0$ and the preceding case does not apply. There is then at most one negative light coordinate. If it exists, write it as $-y$ with $y>1$. Apply \eqref{nc:3} to $b,c$, retaining the contribution from $a$. Put
\[
 D=1-bc,\qquad B_*=\frac{b+c}{2},\qquad z_-=\max(0,-z).
\]
Since $ab\ge ac\ge bc$, both estimates in \eqref{nc:7} give
\begin{equation}\label{nc:10}
 \sum_j''\frac{m_j\delta_j^2}
 {(1+B_*(\delta_j)_-)^{5/3}}
 \le P:=D^{-2/3}\left(\frac32-\frac{a^2}{D}\right),
\end{equation}
where the double prime omits the three selected labels. Indeed, $g[ab,ac]\ge k g(bc)/D$, and \eqref{nc:7} bounds the remaining terms. There is at least one negative coordinate, so $a^2<3D/2$.

Set $v=(b-c)/2$. Then $D=1-B_*^2+v^2$. Replacing $a$ by its lower bound $b=B_*+v$ can only increase the upper bound in \eqref{nc:10}. For fixed $B_*$, the ratio $(B_*+v)^2/D$ increases as $v$ increases, since its derivative has the sign of $1-B_*(B_*+v)$. Here $B_*b=(b^2+bc)/2<3/4$, so $1-B_*^2$ stays positive. At $v=0$ the ratio is below $3/2$, while $D^{-2/3}$ decreases with $v$. Consequently
\begin{equation}\label{nc:11}
 B_*^2<\frac35,\qquad
 P\le\frac{1.5-2.5B_*^2}{(1-B_*^2)^{5/3}}\le1.5.
\end{equation}
The last quotient decreases as a function of $B_*^2$.

It follows that every positive coordinate is below $1.225$, each positive coordinate of mass $R$ is below $0.36$, and the weighted sum of the squares of \emph{all} positive coordinates is at most $4.5$. Indeed $b^2\le a^2<1.5D$ and $c^2\le bc$, so the three selected light labels contribute at most $3(1-bc)+bc\le3$. The other positive terms contribute at most $P\le1.5$ by \eqref{nc:10}.

If there is no negative light coordinate, \eqref{nc:10} shows that each negative coordinate of mass $R$ has absolute value below $0.5$. Indeed $B_*<0.78$, the function $v^2/(1+0.78v)^{5/3}$ is increasing, and
\[
 11.7\cdot0.5^2>
 1.5(1+0.78\cdot0.5)^{5/3}.
\]
The weighted sum of the squares of all negative coordinates is then less than $2.6$.

If the negative light coordinate $-y$ is present, we first prove
\begin{equation}\label{nc:12}
 y<Y:=\frac{12}{5}.
\end{equation}
Otherwise, \eqref{nc:10}--\eqref{nc:11} and monotonicity of $v^2/(1+B_*v)^{5/3}$ imply
\[
 Y^2\le(1.5-2.5B_*^2)
       \left(\frac{1+YB_*}{1-B_*^2}\right)^{5/3}.
\]
The derivative of the right side with respect to $B_*$ has the sign of $3B_*^4-5B_*^3-24B_*^2+9$. This polynomial is strictly decreasing on $[0,\sqrt{3/5}]$ and its zero lies between $0.589$ and $0.590$. The right side is therefore at most
\[
 (1.5-2.5\cdot0.589^2)
 \left(\frac{1+Y\cdot0.590}{1-0.590^2}\right)^{5/3}<Y^2,
\]
a contradiction. This proves \eqref{nc:12}. Equation \eqref{nc:2} at $-y$ then shows that the weighted sum of the squares of the negative heavier coordinates is below $1.5$, and each such coordinate has absolute value below $0.36$.

In either case, if a positive coordinate $h$ of mass $R$ existed, then
\[
 S_h\le
 \frac{4.5k}{1-0.36\cdot1.225}
 +k(Y^2+1.5)<11.7,
\]
contradicting \eqref{nc:2}. Thus all heavier coordinates are negative. If there is no negative light coordinate, two distinct heavier coordinates would make the right side of \eqref{nc:3} less than
\[
 4.5k+\frac{2.6k}{(1-0.5^2)^{5/3}}<11.7,
\]
while its left side is greater than $R>11.7$. Hence the heavier coordinates are equal in this case as well.

It remains to treat two distinct negative heavier coordinates $-h_1,-h_2$ when the negative light coordinate $-y$ is present. We have $0<h_i<0.36$. Put
\[
 u=yh_1,\qquad v=yh_2,\qquad
 \zeta=1-\sqrt{(1-u)(1-v)},\qquad H(z)=z(g(z)-1).
\]
The distance equations imply $0<u,v<1$. We claim
\begin{equation}\label{nc:13}
 g[u,v]\le\frac{k}{(1-\zeta)^{5/3}},\qquad
 H(u)+H(v)\ge2H(\zeta).
\end{equation}
For the first inequality, set $p=(1-u)^{1/3}$ and $q_1=(1-v)^{1/3}$. The divided difference is
\[
 \frac{p+q_1}{p^2q_1^2(p^2+pq_1+q_1^2)}.
\]
The required inequality reduces to $3s_0\le2(s_0^2-1)$, where $s_0=(p+q_1)/\sqrt{pq_1}\ge2$. The second inequality follows from convexity of $H(1-e^{-w})$ for $w\ge0$, whose second derivative is $(4e^{2w/3}-e^{-w/3})/9+e^{-w}>0$.

The two heavier-label terms in $S_{-y}$ sum to $R(H(u)+H(v))/y^2$. Since $S_{-y}<1$, monotonicity of $H$ and \eqref{nc:13} imply, with $R_0=11.7$,
\[
 2R_0H(\zeta)/Y^2<1,\qquad \zeta<0.47.
\]
In the right side of \eqref{nc:3}, every term other than those associated with the labels at $-h_1,-h_2,-y$ is at most four times its corresponding term in $S_{-y}$. For a positive coordinate $z$, use $g[-h_1z,-h_2z]\le k$ and $q(-yz)\ge k/(1+yz)$ with $1+yz<4$. For a negative coordinate $-z$, use $z<0.36$, $g[h_1z,h_2z]\le k/(1-0.36^2)^{5/3}<4k$, and $q(yz)\ge k$. Retaining the contribution of $-y$ in \eqref{nc:3} and applying \eqref{nc:13} gives
\[
 R<R g(h_1h_2)\le
 \Phi(\zeta):=\frac{k Y^2}{(1-\zeta)^{5/3}}
       +4\left(1-\frac{2R_0}{Y^2}H(\zeta)\right).
\]
Since $g(\zeta)-1\le \zeta  g'(\zeta)$, we have $H'(\zeta)\le2k \zeta/(1-\zeta)^{5/3}$, and therefore
\[
 \Phi'(\zeta)\ge
 \frac{k Y^2}{(1-\zeta)^{8/3}}
 \left(\frac53-\frac{16R_0}{Y^4}\zeta (1-\zeta)\right)>0,
\]
using $\zeta (1-\zeta)\le1/4$. Thus $\Phi(\zeta)<\Phi(0.47)<k Y^2/(0.53)^{5/3}<11.7$, a contradiction. In either situation described at the start of this subsection, all heavy coordinates therefore coincide at a value in $(-0.5,0)$.
\end{proof}

\subsection{At most three light coordinate values}\label{nc:three-light}

\begin{proof}[Completion of the proof of Proposition~\ref{nc:light-values}]
Assume one of the two hypotheses of Section~\ref{nc:heavy-equal} holds. The heavier coordinates then have a common negative value of absolute value below $0.5$, as proved above. All positive coordinates therefore belong to labels of mass $1$.

Suppose first that $\max_i\delta_i^2<9/10$. Restoring the self term in each light row gives $F(\delta_i)-T_0(\delta_i)=\mu$. By the \hyperlink{three-intersections}{Lemma (Three intersections)} in Section~\ref{sec:realization}, applied with $m=1$ and $c_*=\mu$, there are at most three light values.

Next suppose that two distinct negative light coordinates occur. At least one negative light coordinate has absolute value at most one. By the argument in Section~\ref{nc:heavy-equal}, every heavier coordinate has smaller absolute value than every negative light coordinate. Reverse all coordinates in this comparison, and write the resulting row multiplier as $\nu=-\mu<0$ and the coordinates as $z_j$. Let $a>d>0$ be the two largest distinct positive values. Subtracting their equations \eqref{nc:2} and dividing by $a-d$ gives
\begin{equation}\label{nc:14}
 (a+d)q(ad)=\frac{\nu}{ad}
       +\sum_j' m_jz_j^3q[az_j,dz_j].
\end{equation}
If $a$ occurred only once, every other positive value would be at most $d$. By \eqref{nc:6}, $q[az,dz]\le q(dz)/(1-az)$. Dropping the negative-coordinate terms and using the row at $d$ on the remaining positive terms gives
\[
 (a+d)q(ad)<\frac{d}{1-ad}\bigl(1-a^2q(ad)\bigr).
\]
This would imply $(1+a/d-ad)q(ad)<1$. However, $(2-u)q(u)>1$ for $0<u<1$, since $(1-u)^{2/3}\le1-2u/3<1-u/2$. Thus $a$ occurs at least twice. Retaining the other occurrence in the row at $a$ gives $a^2q(a^2)<1$, hence $a^2<1-2^{-3/2}<0.65$.

In the positive terms of \eqref{nc:14}, use $q[az,dz]\le q(az)/(1-dz)$, $z\le a$, and then the row at $a$, retaining all negative coordinates $-v$. The positive terms are at most
\[
 \frac{a}{1-ad}
 \left(1+\frac{\nu}{a}-d^2q(ad)
       -\sum_{z_j=-v<0}m_jv^2q(-av)\right).
\]
Substitution in \eqref{nc:14}, multiplication by $(1-ad)/a$, and collection of the $\nu$ terms give
\[
 (1+d/a-ad)q(ad)+
 \sum_{z_j=-v<0}m_jv^2
 \left(q(-av)+\frac{(1-ad)v}{a}q[-av,-dv]\right)<1.
\]
Since $(1-ad)/a>a-d$, the bracket is greater than $q(-dv)$. The first term is greater than $k$. Thus each negative coordinate $-v$ satisfies $v^2k/(1+dv)<1/3$. Using $d<a<0.81$ and $2\cdot0.94^2>1+0.81\cdot0.94$ yields $v<0.94$. The small-coordinate case already proved now applies.

Finally, suppose there are three distinct positive light coordinates, and let the three largest be $a>b>c>0$. Subtract the identities \eqref{nc:3} for $(a,b)$ and $(a,c)$ and divide by $b-c$. This yields
\begin{equation}\label{nc:15}
 a g[ab,ac]
 +\frac{b^2g[ab,bc]-c^2g[ac,bc]}{b-c}
 =\sum_j''m_j\delta_j^3g[a\delta_j,b\delta_j,c\delta_j].
\end{equation}
Monotonicity of $g[u,v]$ gives
\[
 b^2g[ab,bc]-c^2g[ac,bc]\ge (b^2-c^2)g[ab,bc].
\]
Consequently the left side is at least
\[
 k g(ab)\left(\frac{a}{1-ac}+\frac{b+c}{1-bc}\right)
\]
by \eqref{nc:7}. Drop the negative terms on the right and apply \eqref{nc:6} to its positive terms. If $a$ occurred only once, every remaining positive value would be at most $b$. Equation~\eqref{nc:3} would then bound the right side of \eqref{nc:15} by $b g(ab)/(1-bc)$. This contradicts the lower bound, since $a/(1-ac)>b/(1-bc)$ and $2k>1$. Hence $a$ occurs at least twice. Retaining its other occurrence in \eqref{nc:3} gives
\[
 1>\frac{a^2g[a^2,ab]}{g(ab)}\ge g(a^2)-1.
\]
Indeed, for $x=a^2$ and $y=ab$ the middle expression is $x((1+(x-y)/(1-x))^k-1)/(x-y)$. By concavity of $h\mapsto(1+h/(1-x))^k$ the slope from zero only decreases when $h=x-y$ is increased to $x$. Consequently $a^2<0.65$.

For each remaining positive coordinate $z\le a$, inequality \eqref{nc:6} gives
\[
 z^3g[az,bz,cz]\le\frac{z}{1-cz}\,z^2g[az,bz]
 \le\frac{a}{1-ac}\,z^2g[az,bz].
\]
Sum this estimate on the right of \eqref{nc:15}, omitting negative summands. Divide by $a g(ab)/(1-ac)$ and use $(b+c)(1-ac)>b(1-bc)$ together with \eqref{nc:3}. We obtain
\begin{equation}\label{nc:16}
 k(1+t)<1-\sum_{\delta_j<0}
 \frac{m_j\delta_j^2g[a\delta_j,b\delta_j]}{g(ab)},
 \qquad t=b/a<\frac12.
\end{equation}
Indeed the difference $(b+c)(1-ac)-b(1-bc)$ equals $c(1-ab-ac+b^2)$, and $1-ab-ac+b^2>1-a^2+(a-b)^2>0$.

If a negative coordinate $-v$ had $v\ge0.94$, its summand in \eqref{nc:16} would be at least
\[
 \frac{k\cdot0.94^2(1-0.66t)^{2/3}}
 {(1+\gamma(1+t))^{5/3}},
 \qquad \gamma=0.81\cdot0.94/2.
\]
This uses $a<0.81$ and monotonicity of $v^2/(1+cv)^{5/3}$ for fixed $c>0$. The displayed lower bound exceeds $1/3$ at $t=0$. Its ratio to its value at zero is at least $(1-0.66t)(1-0.5t)>1-2t$. The second factor follows from the tangent at zero to $(1+w)^{-5/3}$ and $5\gamma/(3(1+\gamma))<0.5$. This contradicts \eqref{nc:16}. Hence every negative coordinate has absolute value below $0.94$, and the small-coordinate case again applies.

Four distinct light values would include either two negative or three positive values. In either case the preceding estimates place all coordinates in the small range, where we proved that at most three light values can occur. This proves the proposition under either hypothesis of Section~\ref{nc:heavy-equal}. Suppose neither holds. Then every negative light coordinate has absolute value greater than $1$. Since the product of any two coordinates must be less than $1$, there is at most one negative light label. There are at most two distinct positive light values, since three distinct positive values would satisfy the second hypothesis of Section~\ref{nc:heavy-equal}. If there are two, the larger value occurs once. Otherwise two labels at that value and one at the smaller value would satisfy that hypothesis. Delete the singleton at the larger positive value and, if present, the unique negative light label. The remaining light labels all have the same coordinate. If there is only one positive value, delete only the negative label when it occurs. The assumption of at least two light labels ensures that this leaves at least one coordinate class. Thus at most two singleton labels have been removed, and every claim in Proposition~\ref{nc:light-values} follows.
\end{proof}

\section{Reciprocal limits at a pole of the multiplier}\label{sec:reciprocal-limits}

In this section the masses are arbitrary and positive. The argument through Corollary~\ref{nc:ordered-finite} is independent of Proposition~\ref{nc:light-values}. We use the sums over all labels from the common surface construction in Section~\ref{sec:arc}.

For any complex solution of \eqref{fullrows}, multiplying row $i$ by $\eta_i m_i\delta_i$ and summing over $i$ gives the cancellation identity
\begin{equation}\label{nc:cancellation}
 \mu\sum_i\eta_i m_i\delta_i
 =\sum_{i<j}(\eta_i+\eta_j)m_im_j
       \bigl(r_{ij}^2-r_{ij}^{-1}\bigr)
\end{equation}
for arbitrary constants $\eta_i$. Indeed, $\delta_i\delta_jr_{ij}^2=r_{ij}^2-r_{ij}^{-1}$ follows from $r_{ij}^{-3}=1-\delta_i\delta_j$.

We need the behavior of $\mu$ when the Gale coordinates become unbounded.

\begin{lemma}\label{nc:infinite-gale}
Along any sequence of complex solutions of \eqref{fullrows} with fixed positive masses, if $\max_i|\delta_i|\longrightarrow\infty$, then $\mu\longrightarrow0$.
\end{lemma}

\begin{proof}
Pass to a subsequence on which every $\delta_i/\Lambda$ and $\Lambda\delta_i$ converges in the Riemann sphere, where $\Lambda=\max_i|\delta_i|$. Choose a nonzero limit $c$ among the limits of $\delta_i/\Lambda$, and put
\[
 I=\{i:\delta_i/\Lambda\to c\},\qquad
 J=\{j:\Lambda\delta_j\to1/c\}.
\]
The sets are disjoint. In \eqref{nc:cancellation}, choose $\eta_i=1$ on $I$, $\eta_j=-1$ on $J$, and zero elsewhere. A pair meeting $I$ or $J$ can have $\delta_i\delta_j\to1$ only when it joins $I$ to $J$. For such a pair $\eta_i+\eta_j=0$. Every other term with nonzero coefficient has bounded $r_{ij}^2$, while $r_{ij}^{-1}=O(\Lambda^{2/3})$ by the cube equations. Thus the right side of \eqref{nc:cancellation} is $O(\Lambda^{2/3})$. The factor multiplying $\mu$, divided by $\Lambda$, tends to $c\sum_{i\in I}m_i\ne0$. Hence $\mu=O(\Lambda^{-1/3})$ on this subsequence. Every subsequence admits a further subsequence along which $\mu$ tends to zero. Hence the original sequence has the same limit.
\end{proof}

\begin{proposition}\label{nc:sequence}
For any fixed positive masses, infinitely many real solutions in $\mathcal S_n^\ast$ would give a point $P$ of the surface in Section~\ref{sec:arc} at which all $\delta_i$ are finite and $\mu$ has a pole. At this same $P$ there are sequences of complex solutions with real $\mu\to+\infty$ and with real $\mu\to-\infty$. On both sequences the potential equals a fixed real number $U_0>W$, and the coordinate and distance equalities on the real arc persist.
\end{proposition}
\begin{proof}
Assume that the nonzero-multiplier real solution set is infinite. By the Nash-stratification construction in Section~\ref{sec:arc}, it contains a nonconstant real analytic arc whose $\mu$ has a fixed nonzero sign. Some Gale coordinate is nonconstant, and hence has a pole on the compact surface $X$. Lemma~\ref{nc:infinite-gale} shows that $\mu$ tends to zero at that pole. Consequently $\mu$ is not constant on $X$. It is not identically zero because it is nonzero on the real arc. Since a nonconstant meromorphic function on a compact Riemann surface has a pole, $\mu$ has a pole at some point $P$. Lemma~\ref{nc:infinite-gale} shows that no Gale coordinate has a pole at $P$. Thus $P$ is a finite Gale point. The cube equations imply that each $u_{ij}$ is holomorphic there.

For clarity, write $1/\mu=s^e h(s)$ in a local coordinate $s$ centered at $P$, with $e\ge1$ and $h(0)\ne0$. Choose a local root $h^{1/e}$ by the binomial series and put $\psi(s)=s h(s)^{1/e}$. Since $\psi'(0)\ne0$, the holomorphic inverse function theorem gives a local coordinate $w=\psi(s)$ in which $\mu=w^{-e}$. Approach zero on the rays $\arg w=0$ and $\arg w=\pi/e$ to obtain the two signs. Only the multiplier is required to be real along these sequences.

On a sufficiently small punctured disk all $u_{ij}$ are nonzero, since none vanishes identically and its first nonzero Taylor term isolates any zero. Thus $r_{ij}=1/u_{ij}$ gives genuine complex solutions there. The equalities are identities in the common function field, and the constant potential and its strict lower bound were proved in Section~\ref{sec:arc}.
\end{proof}

\subsection{The limiting groups}
At the point supplied by Proposition~\ref{nc:sequence}, we have
\[
 \delta_i\longrightarrow a_i,\qquad
 u_{ij}\longrightarrow u_{ij}^0,\qquad
 (u_{ij}^0)^3=1-a_i a_j,\qquad
 \sum_i m_i a_i=0.
\]
The potential identity in Section~\ref{sec:arc} gives
\begin{equation}\label{nc:potential-excess}
 \mathcal U=\sum_{i<j}m_im_j u_{ij}=U_0>W=\sum_{i<j}m_im_j.
\end{equation}

Each $a_i$ has a reciprocal partner. Otherwise every term in its row would remain bounded along the sequence, contrary to $|\mu|\to\infty$. In particular $a_i\ne0$ and each partner is a different label. For an occurring value $a\ne\pm1$, let $M_a$ denote the total mass of the labels with limit $a$. Apply \eqref{nc:cancellation} with weights $1$ on the $a$ labels and $-1$ on the $1/a$ labels. The only potentially unbounded squared-distance terms join these two sets, and their coefficients vanish. Division by $\mu$ therefore gives
\begin{equation}\label{nc:reciprocal-mass}
 aM_a=a^{-1}M_{1/a}.
\end{equation}
Since $a^2=M_{1/a}/M_a>0$, each such limit is real. A unit value $a_i=1$ or $a_i=-1$ has at least two labels. If it has exactly two labels, the same cancellation identity with weights $1,-1$ on those labels shows that their masses are equal.

We group the labels by the unordered pair $\{a_i,1/a_i\}$. A \emph{unit group} consists of the labels at one of $1,-1$. A \emph{nonunit group} $C$ contains two values of the same sign $\sigma_C$ and magnitudes $t_C>1$ and $1/t_C$. Denote the corresponding total masses by $M_C$ and $N_C$, respectively. Give each label weight $w_i=m_i|a_i|$ and put $b_C=\sum_{i\in C}w_i$. Equation~\eqref{nc:reciprocal-mass} gives
\begin{equation}\label{nc:18}
 N_C=t_C^2M_C,\qquad
 b_C=t_CM_C+t_C^{-1}N_C=2t_CM_C=2\sqrt{M_CN_C}.
\end{equation}
For a unit group take $t_C=1$ and let $\sigma_C$ be its common sign. Balance gives $\sum_{\sigma_C=+1}b_C=\sum_{\sigma_C=-1}b_C$. We refer to these as the two sides. Both are nonempty. In a nonunit group each magnitude part has weight $b_C/2$. An \emph{original value class} on the arc remains in a single \emph{reciprocal group} at $P$ and at a single magnitude. Distinct original classes may merge. Equality at the limit alone gives neither equality of the original masses nor a common choice of the cube-root phases on different edges.

\subsection{The potential kernel and group weights}\label{nc:kernel-package}

The next estimates hold for any fixed positive masses. Their purpose is to convert the strict inequality $U_0>W$ into a restriction on the groups on one side. For two labels, the real part of the limiting inverse distance is bounded above by the largest real part among the cube roots of $1-a_i a_j$. Subtracting one and dividing by $|a_i a_j|$ gives two functions according to whether the signs agree or differ. For $z>0$, define
\[
 F_+(z)=
 \begin{cases}
 ((1-z)^{1/3}-1)/z,&0<z\le1,\\
 ((z-1)^{1/3}/2-1)/z,&z>1,
 \end{cases}
 \qquad
 F_-(z)=\frac{(1+z)^{1/3}-1}{z},
\]
and the even functions
\[
 J(x)=\frac{F_+(e^x)+F_+(e^{-x})}{2},\qquad
 G(x)=\frac{F_-(e^x)+F_-(e^{-x})}{2},\qquad K=-J-G.
\]
For an even function $H$, put
\[
 H_{xy}=\frac{H(x-y)+H(x+y)}2.
\]
For each limiting group $C$, let $b_C$ be its total weight and $x_C=|\log t_C|$, with $x_C=0$ for a unit group. Define
\[
 p_C=-\frac1{b_C^2}
       \sum_{\substack{i<j\\i,j\in C}}
       m_im_j\bigl(\operatorname{Re}u_{ij}^0-1\bigr),
 \qquad d_C=2p_C-G_{x_Cx_C},
\]
and, on each sign separately, let
\[
 \mathcal P_\sigma=
 \sum_{\sigma_C=\sigma}d_Cb_C^2+
 \sum_{\substack{C\ne D\\\sigma_C=\sigma_D=\sigma}}
       b_Cb_DK_{x_Cx_D}.
\]
The second sum is over ordered pairs.

\smallskip\noindent\emph{From the labels to the groups.}
Write $\mathbf d_x$ for unit point mass at $x$ and put $\rho_x=(\mathbf d_x+\mathbf d_{-x})/2$. Place $w_i$ at $\log|a_i|$. The weight identity \eqref{nc:18} makes the measure of each group even. Define
\[
 \nu_\sigma=\sum_{\sigma_C=\sigma} b_C\rho_{x_C},\qquad
 \EE_H(\nu,\eta)=\iint H(x-y)\,\dd\nu(x)\,\dd\eta(y),
 \quad \EE_H(\nu)=\EE_H(\nu,\nu).
\]
Thus $m_i m_j(\operatorname{Re}u_{ij}^0-1)\le w_iw_j F_\pm(|a_i a_j|)$, with $+$ for equal signs and $-$ otherwise. For equal signs and $z>1$ the largest real part among the cube roots of $1-z$ is $(z-1)^{1/3}/2$. In a complete double sum between two groups the argument of $F_\pm$ is $e^{x+y}$. Reflect $y$, then average under $(x,y)\mapsto(-x,-y)$. This gives $J(x-y)$ for equal signs and $G(x-y)$ for opposite signs.

Keep the exact internal contribution $2E_C=-2p_C b_C^2$ of each group. Summing over the remaining ordered pairs gives
\[
 2(U_0-W)\le 2\sum_C E_C+
 \sum_{\substack{C\ne D\\\sigma_C=\sigma_D}} b_Cb_D J_{x_Cx_D}
 +2\EE_G(\nu_+,\nu_-).
\]
Substitute $J=-K-G$ and complete the two $G$ sums on their diagonals. The correction gives $2E_C+b_C^2G_{x_Cx_C}=-d_C b_C^2$. Hence
\[
 2(U_0-W)\le-\mathcal P_+-\mathcal P_--\EE_G(\nu_+-\nu_-).
\]
The signed-measure estimate of Lemma~\ref{app:kernel-quadratic} allows us to drop the last term. Thus
\begin{equation}\label{nc:19}
 0<2(U_0-W)\le-\mathcal P_+-\mathcal P_- .
\end{equation}

\smallskip\noindent\emph{Three kernel estimates.}
For the pointwise bounds put
\[
 L(x)=\frac{13}{12}e^{-|x|}-\frac34e^{-2|x|/3},
 \qquad
 B(x,y)=L_{xy}-\frac18e^{-7(x+y)/3},
\]
where $x,y\ge0$ in the two-variable expressions. We use
\begin{equation}\label{nc:20}
\begin{gathered}
 G(x)\le\rho,\qquad K(x)\ge L(x)\ge-\frac9{169},\qquad
 B(x,y)\le K_{xy},\qquad B(x,x)\le\frac5{24},\\
 x_C>0\quad\Longrightarrow\quad
 2p_C\ge\frac{107}{216},\qquad
 d_C>0.235,\qquad d_C-B(x_C,x_C)>0.027 .
\end{gathered}
\end{equation}
For later use, if $m_C'$ is the largest individual mass in the smaller-magnitude part of a nonunit group, the same estimates yield
\begin{equation}\label{nc:21}
 2p_C\ge\frac{107}{216}
       +\frac1{12}\left(1-\frac{m_C'}{N_C}\right).
\end{equation}
For a unit group $p_C=W_C/b_C^2$, where $W_C$ sums $m_im_j$ over unordered internal pairs. The comparisons in \eqref{nc:20} are pointwise. In particular the replacement of $K_{xy}$ by $B(x,y)$ uses nonnegative products of group weights.

For a finitely supported real signed measure $\nu$ put
\[
 \xi=\sqrt{2/3},\quad
 F_\nu(x)=\int\frac{e^{-\xi|x-y|}}{2\xi}\,\dd\nu(y),\qquad
 Z_x=2\xi F_\nu(x).
\]
Lemma~\ref{app:kernel-quadratic} gives the quadratic bounds
\[
 \EE_G(\nu)\ge0,\qquad
 \EE_K(\nu)\ge\frac{24}{25}\int_{\R}(F_\nu')^2\,\dd x.
\]
The first applies to the difference of the two measures above. The second controls the distant atoms of each side separately. In fact $K$ itself can be negative. At $x=\log4$ the definitions give
\[
 -2K(x)>
 \frac{1.44/2+1.70-2}{4}+4(0.908+1.077-2)=0.045,
\]
by cubing the indicated lower bounds for the cube roots of $3,5,3/4,5/4$, respectively.

Finally, let $\nu=\sum_C v_C\rho_{x_C}$ with $x_C\ge0$, $v_C\ge0$. If it has at most $j$ support points in $(H,\infty)$ for one of
\[
 (H,j)=(5,0),\quad(4,1),\quad(3,3),
\]
then Lemma~\ref{app:kernel-window} gives $\EE_B(\nu):=\sum_{C,D} v_Cv_D B(x_C,x_D)\ge0$. This bound allows arbitrary \emph{nonnegative} weights on that support, including zero. No assertion for signed weights is needed.

\smallskip\noindent\emph{Order of application.}
With $\nu=\nu_\sigma$ and the actual weights, the two one-sided estimates \eqref{app:one-sign-diagonal} and \eqref{app:one-sign-B} are
\[
 \begin{aligned}
 \mathcal P_\sigma&\ge\EE_K(\nu)-m_{(n)} Z_0,\\
 \mathcal P_\sigma&\ge\EE_B(\nu)+
   \sum_{\sigma_C=\sigma}(d_C-B(x_C,x_C))b_C^2 .
 \end{aligned}
\]
First we use the diagonal correction $m_{(n)} Z_0$ to restrict the support. We then apply Lemma~\ref{app:kernel-window} on that support and vary the weights in the auxiliary $B$ form. Appendix~\ref{app:kernel} proves these bounds and carries out this argument under \eqref{ordered}.

\begin{corollary}\label{nc:ordered-finite}
For any fixed positive mass vector satisfying \eqref{ordered}, including equality, $\mathcal S_n^\ast$ is finite.
\end{corollary}
\begin{proof}
By Proposition~\ref{nc:sequence}, an infinite set would give a pole of $\mu$ at a finite Gale point satisfying the hypotheses of Lemma~\ref{app:mass-condition-pole}, which rules out such a pole.
\end{proof}

\section{The two-mass problem for large mass ratios}\label{nc:large}

We return to the remaining range of Section~\ref{nc:real-setup}. Assume $R>117/10$, with at least two light labels, and suppose that infinitely many solutions with $\mu\ne0$ exist. Apply Proposition~\ref{nc:sequence} with the original equality classes fixed. By Proposition~\ref{nc:light-values}, at most three groups contain light labels, since each such group needs at least one original light class. The same restriction applies to the number of magnitude parts containing light labels.

We now divide all masses and $\mu$ by $R$. The masses become $1$ (heavy) and $\varepsilon=1/R<10/117$ (light). Throughout the rest of the pole argument all weights refer to this scale. In particular, $b_C,M_C,N_C$ are divided by $R$, and $U_0,W,\mathcal P_\sigma$ by $R^2$. The quantities $p_C,d_C$ and $x_C$ are unchanged.

\subsection{An estimate for three distant support points}\label{nc:tail}

\begin{proposition}\label{nc:three-supports}
At the mass scale $1,\varepsilon$, suppose that at most three original light classes occur. If $\mathcal P_\sigma<1$, then at most three groups on that side have $x_C>3$, and for every choice of weights $v_C\ge0$ on the same side,
\begin{equation}\label{nc:22}
 \sum_{C,D}v_Cv_DB(x_C,x_D)\ge0.
\end{equation}
\end{proposition}

We use the notation $\nu,F_\nu,Z_x$ of Section~\ref{nc:kernel-package}. First take the actual weights $b_C$ to locate the support, then apply Lemma~\ref{app:kernel-window} with the weights $v_C$.

\begin{proof}[Proof of Proposition~\ref{nc:three-supports}]
We show that no group with $x_C>3$ on this side can have a heavy label at the larger magnitude. Take the original weights $\nu=\sum_Cb_C\rho_{x_C}$. Since $m_{(n)}=1$, \eqref{app:one-sign-diagonal} in Appendix~\ref{app:kernel} gives
\begin{equation}\label{nc:26}
 \mathcal P_\sigma\ge\mathcal E_K(\nu)-Z_0.
\end{equation}
Suppose otherwise. Among groups with a heavy label at the larger magnitude, choose $C$ for which $H_0=x_C>3$ is maximal. Every support point to its right must use a new light coordinate class. Proposition~\ref{nc:light-values} allows at most three. Since the heavier mass is one, $Z_{H_0}\ge b_C/2=e^{H_0}M_C\ge e^{H_0}$.

By \eqref{app:kernel-sobolev} and \eqref{app:kernel-tail-coercivity} with $j=3$, evenness, and Cauchy's inequality on $[0,H_0]$,
\[
 \mathcal E_K(\nu)\ge\frac{24}{25}
 \left(\frac{(Z_0-Z_{H_0})^2}{2\xi^2H_0}
       +\frac{0.21Z_{H_0}^2}{2\xi}\right).
\]
Split the last term into equal parts and put $\eta=0.105$. The first term together with one half of the last term is at least $\eta Z_0Z_{H_0}/(\xi (1+\sqrt{1+\eta \xi H_0}))$, as follows by minimizing the quotient by $Z_0Z_{H_0}$ with respect to $Z_0/Z_{H_0}$. Therefore
\[
 \mathcal P_\sigma\ge
 \left(\frac{24\eta e^{H_0}}
 {25\xi (1+\sqrt{1+\eta \xi H_0})}-1\right)Z_0
 +\frac{24\eta e^{2H_0}}{50\xi}>1.
\]
The coefficient increases with $H_0$, since the logarithmic derivative of its denominator is less than $\eta \xi/4<1$. The last inequality follows from $\xi<0.817$ and $e^3>20$. This contradicts $\mathcal P_\sigma<1$. Consequently every group beyond $3$ uses a light label at its larger magnitude. There are at most three such groups.

For arbitrary $v_C\ge0$ on this side, the measure $\nu=\sum_Cv_C\rho_{x_C}$ therefore satisfies Lemma~\ref{app:kernel-window} with $(H,j)=(3,3)$. Evenness and the definition of $B$ now give
\[
 \sum_{C,D}v_Cv_DB(x_C,x_D)=\EE_L(\nu)
 -\frac18\left(\int e^{-7|x|/3}\,\dd\nu(x)\right)^2\ge0.
\]
\end{proof}

\subsection{Reciprocal groups at a pole of the multiplier}
\label{sec:noncospherical-finish}

A unit group of weight $b$ and internal pair sum $W_0$ is called \emph{concentrated} if $2W_0/b^2<15/32$. In this subsection all groups are reciprocal groups at $P$. An original class always refers to equality on the real arc.

\begin{proposition}[Classification of the limiting groups]\label{nc:patterns}
Suppose $\mu$ has a pole at a finite Gale point as in Proposition~\ref{nc:sequence}, with heavy mass $1$, light mass $0<\varepsilon<10/117$ and at least two light labels. Up to simultaneous sign reversal, $\mathcal P_+<0$ and the positive side consists of one concentrated unit group with one heavy label and $n_L\ge2$ light labels, $2\varepsilon\le n_L\varepsilon<2/5$. The only possibilities for the negative side are the following.
\begin{enumerate}
\item \emph{Two nonunit groups.} The positive light labels form one original class. In each negative group the part of magnitude $t_C$ is one light label from a singleton class and the part of magnitude $1/t_C$ consists of heavy labels.
\item \emph{One nonunit group.} The positive group contains the two singleton light classes. All other light labels form one original class at magnitude $t_C$ on the negative side. Its mass is $(1+2\varepsilon)^2/4$. The part of magnitude $1/t_C$ is a single heavy label.
\item \emph{One concentrated unit group.} Each side has one heavy and two light labels. The light labels on one side form one original class, and the two on the other side are singleton classes.
\end{enumerate}
In particular each surviving nonunit group has a singleton part.
\end{proposition}
\begin{proof}
\emph{Choice of sign and the positive unit group.} The strict inequality \eqref{nc:19} implies that at least one side has $\mathcal P_\sigma<0$. We may take it to be the positive side. Indeed, the involution $(\delta,\mu)\mapsto(-\delta,-\mu)$ preserves the distances and the partition into original equality classes and interchanges the two sides. If we use it, we choose the sequence of Proposition~\ref{nc:sequence} for the new multiplier, so that $\mu\to+\infty$ in the current normalization. In particular $\mathcal P_+<1$, so Proposition~\ref{nc:three-supports} applies on the positive side. We have no such bound yet for the negative side.

Suppose first that the positive side has no unit group, or that its unit group has internal pair sum $W_0$ and total weight $b$ satisfying $2W_0/b^2\ge15/32$. For a unit group this gives $d_C=2W_0/b^2-\rho\ge15/32-13/50>5/24$. For a nonunit group, \eqref{nc:20} gives $d_C>0.235>5/24$. Since $B(x,y)\le K_{xy}$ off the diagonal and $B(x,x)\le5/24$, Proposition~\ref{nc:three-supports} then gives $\mathcal P_+\ge0$, a contradiction. Hence the positive side has a concentrated unit group, with
\begin{equation}\label{nc:28}
 2W_0/b^2<15/32.
\end{equation}

The identity $b^2-2W_0=\sum_i m_i^2$ shows that the largest individual mass in this group exceeds $17b/32$. A group with only two labels would have equal masses, so it cannot satisfy \eqref{nc:28}. Since the two fixed masses are $1$ and $\varepsilon$, the group therefore contains exactly one heavy label and $n_L\ge2$ light labels. Write
\[
 b_L=n_L\varepsilon,\qquad b=1+b_L.
\]
The group uses at least one light coordinate class. Its internal pair sum is $W_0=b_L+(b_L^2-\varepsilon b_L)/2$, and hence
\begin{equation}\label{nc:29}
 2\varepsilon\le b_L<\frac25,\qquad
 A_0:=2W_0-\rho b^2
 =-\rho+(2-2\rho-\varepsilon)b_L+(1-\rho)b_L^2
 >-0.26+1.39b_L.
\end{equation}
Indeed, \eqref{nc:28} is equivalent to $(1+\varepsilon b_L)/(1+b_L)^2>17/32$. The left side decreases with $b_L$, and it is already below $17/32$ at $b_L=2/5$.

For every nonunit group $C$ on the positive side put
\[
 \Xi_C=(d_C-B(x_C,x_C))b_C^2+2b b_CK(x_C).
\]
Applying Proposition~\ref{nc:three-supports} with zero weight on the concentrated unit group and original weights on all other groups gives
\begin{equation}\label{nc:30}
 \mathcal P_+\ge A_0+\sum_{x_C>0}\Xi_C.
\end{equation}
If $K(x_C)\ge0$, then $\Xi_C>0$. If $K(x_C)<0$, use \eqref{app:negative-K} and $2b|K(x_C)|\le2(1.4)(9/169)<0.15$ by \eqref{nc:29}. Completing the square gives
\begin{equation}\label{nc:31}
 \Xi_C>0.11b_C^2-0.15b_C>-0.052.
\end{equation}
If both magnitude parts of a nonunit group consist entirely of heavy labels, then its integer masses $M_C,N_C$ satisfy $N_C>M_C$. It follows that $b_C^2=4M_CN_C\ge8$. In this case
\begin{equation}\label{nc:32}
 \Xi_C>0.55.
\end{equation}
By \eqref{app:B-special}, for $t_C\le2$ we may use $K(x_C)\ge L(x_C)>0.06$ and $d_C-B(x_C,x_C)>0.027$. For $t_C\ge2$ and $K(x_C)\ge0$, use $B(x_C,x_C)<1/6$ and $b_C\ge4$. If $K(x_C)<0$, then $b_C>6$ and \eqref{nc:31} gives the claim.

The concentrated unit group uses at least one original light class. Each further group containing a light label requires a different such class, so there are at most two of them. The remaining possible contributions are positive by \eqref{nc:32}. Combining the bounds $-0.26-2(0.052)=-0.364$ in \eqref{nc:29}--\eqref{nc:32} gives
\begin{equation}\label{nc:33}
 \mathcal P_+>-0.364.
\end{equation}

\smallskip\noindent\emph{Passing to the other sign.}
Now \eqref{nc:19} and \eqref{nc:33} give $\mathcal P_-<-\mathcal P_+<0.364<1$. This is where we first apply Proposition~\ref{nc:three-supports} on the negative side. The sign of $\mathcal P_-$ itself is immaterial. There cannot be a heavy-only nonunit group on the positive side. Indeed, at most two further light classes remain, and each such group has contribution greater than $-0.052$ by \eqref{nc:31}. An all-heavy nonunit group contributes more than $0.55$ by \eqref{nc:32}. Together with $A_0>-0.26$, these bounds would make $\mathcal P_+>0$.

\smallskip\noindent\emph{Heavy labels in one original class.}
First suppose all heavy labels have the same coordinate on the real arc. This equality persists at $P$, so the positive unit group contains every heavy label. There is therefore just one heavy label. The remaining groups contain only light labels. At most two original light classes remain. A nonunit group needs a distinct class for each magnitude part. Each side admits at most one unit group, and the negative side is nonempty by balance. Hence the positive side has no further group and the negative side consists of one group of total weight $b$. If this group is a unit group, then $d_C=1-\varepsilon/b-\rho>0.26$. If it is nonunit, \eqref{nc:21} and $N_C>b/2>1/2$ give $d_C>0.26$. Thus $\mathcal P_- >0.26b^2$, whereas $\mathcal P_+=A_0=2W_0-\rho b^2$. Since $\rho<0.26$, their sum is positive, contradicting \eqref{nc:19}.

\smallskip\noindent\emph{Concentrated groups on both sides.}
The preceding contradiction allows us to use part~(2) of Proposition~\ref{nc:light-values}. If both signs have a concentrated unit group, each such group uses at least two light labels. One group must contain the repeated light class and the other uses the two exceptional singleton labels. No light label remains for a nonunit group. The two concentrated groups together contribute more than $-0.52$ by \eqref{nc:29}. An additional heavy-only nonunit group contributes more than $0.55$ by \eqref{nc:32}, applied on its own side with the weight of that side's unit group. Both sides already have their unique unit group. An extra group would therefore make $\mathcal P_++\mathcal P_->0$, contradicting \eqref{nc:19}. Consequently both signs consist of one concentrated unit group and there are no other groups. Equality of the total weights on the two signs then forces each group to contain one heavy label and exactly two light labels. This is case~(3).

\smallskip\noindent\emph{No concentrated group on the negative side.}
It remains to consider the case where the negative side has no concentrated unit group. We first exclude a nonunit group consisting entirely of heavy labels on the negative side. Suppose such a group $C$ exists. Since $\mathcal P_-<0.364<1$, Proposition~\ref{nc:three-supports} applies. Together with $K_{xy}\ge B(x,y)$ off the diagonal it gives
\[
 \mathcal P_-\ge
 \sum_{C,D}b_Cb_DB(x_C,x_D)
 +\sum_C(d_C-B(x_C,x_C))b_C^2
 \ge\sum_C(d_C-B(x_C,x_C))b_C^2.
\]
Each diagonal difference is nonnegative. If $t_C\ge\sqrt2$, then by \eqref{app:B-special} $B(x_C,x_C)<0.18$ and $d_C>0.235$. The integer masses in an all-heavy nonunit group give $b_C^2\ge8$, so its contribution exceeds $(0.235-0.18)8>0.364$. If $t_C<\sqrt2$, then the positive integers $M_C<N_C<2M_C$ satisfy $M_C\ge2$ and $N_C\ge3$. Hence $b_C^2\ge24$, and its contribution exceeds $0.027\cdot24>0.364$. Either bound contradicts $\mathcal P_-<0.364$. A heavy-only unit group may still occur here, but there is at most one such group on a given sign.

There are at most two groups containing light labels on the negative side, and there is at most one additional heavy-only unit group. Thus there are at most three groups. A unit group there is not concentrated, so its diagonal coefficient exceeds $5/24>0.208$. A nonunit group has diagonal coefficient greater than $0.235$. Using $K(x)\ge-9/169$ and $2b_Cb_D\le b_C^2+b_D^2$ in the ordered off-diagonal sum gives
\[
 \mathcal P_->(0.208-18/169)\sum_{\sigma_C=-1}b_C^2.
\]
If any $b_C\ge2$, this is greater than $0.364$. We conclude that
\begin{equation}\label{nc:34}
 b_C<2\quad\text{for every negative-side group}.
\end{equation}
This also rules out the remaining heavy-only unit group. Every group on either side outside the concentrated positive unit group therefore contains a light label.

\smallskip\noindent\emph{Two negative groups.}
If the negative side has more than one group, there must be exactly two. Each uses a light class and the positive unit group uses at least one. There can be no other positive group. The positive light labels form the repeated original class and each negative group contains one singleton light label. A negative unit group would have at most one heavy label by \eqref{nc:34}. It would need another label, but a two-label unit group has equal masses. Therefore both negative groups are nonunit. In each, $M_C=b_C/(2t_C)<1$ forces the larger-magnitude part to be the single light label. This proves case~(1).

\smallskip\noindent\emph{One negative group.}
Finally suppose the negative side has just one group, of weight $w$. Let $v$ be the total weight of any positive-side groups outside the concentrated unit group. Equality of the sign weights and \eqref{nc:34} give
\begin{equation}\label{nc:35}
 1+b_L+v=w<2.
\end{equation}
If $v>0$, there is exactly one additional positive group, since each of the groups needs a different light class. The three available classes must all occur. The positive unit group uses just one of them and contains $n_L\ge2$ light labels. It therefore contains the repeated class, leaving one singleton light label for each of the other groups.

The negative-side group cannot be a nonconcentrated unit group. When $v>0$ it contains one light label and, by \eqref{nc:35}, at most one heavy label. Such a pair cannot be a unit group because a two-label unit group has equal masses. When $v=0$, a unit group containing a heavy label would have the same mass list as the positive concentrated group, since $w=b<2$ fixes the number of light labels once the single heavy label is accounted for. It too would satisfy \eqref{nc:28}. If it contains only light labels, then $d_C=1-\varepsilon/w-\rho>0.26$, which contradicts \eqref{nc:19} together with \eqref{nc:29}.

Denote the two magnitude parts of this negative nonunit group by their masses $M_C,N_C$, with $M_C$ at magnitude $t_C>1$. From \eqref{nc:18} and \eqref{nc:35}, $M_C=w/(2t_C)<1$. Thus the larger-magnitude part contains only light labels. We still have to show that it uses the repeated original class. For this we claim $M_C>2\varepsilon$. When $v>0$, the additional positive group is nonunit and contributes at least $0.235v^2$ to the diagonal. Its interaction with the unit group is at least $-2b(9/169)v>-0.15v$. Thus, also for $v=0$,
\[
 \mathcal P_++\mathcal P_-
 \ge A_0+0.235v^2-0.15v+d_Cw^2.
\]
If $\varepsilon\ge0.01$, then $b_L\ge2\varepsilon\ge0.02$, $d_C>0.235$, and $w\ge1+v$. The right side is greater than
\[
 -0.26+1.39(0.02)+0.235+(0.47-0.15)v+0.235v^2>0,
\]
since the constant term is $0.0028$. This contradicts \eqref{nc:19}. Thus $\varepsilon<0.01$. If $M_C\le2\varepsilon$, then \eqref{nc:35} implies $t_C=w/(2M_C)>25$. Therefore $G(2\log t_C)<\tfrac12(1/3+t_C^{-4/3})<0.18$, and \eqref{nc:20} gives $d_C>107/216-(\rho+0.18)/2>0.26$. The same lower bound for $\mathcal P_++\mathcal P_-$ again contradicts \eqref{nc:19}. This proves the claim.

Since $2\varepsilon<M_C<1$, the larger-magnitude part uses at least three light labels, hence the repeated original class. The $n_L\ge2$ light labels in the positive unit group are therefore the two exceptional labels, so $n_L=2$ and $v=0$. All light labels have now been assigned. The smaller-magnitude part of the negative group contains only heavy labels. If $N_C\ge2$, then \eqref{nc:21} gives $d_C\ge107/216+1/24-\rho>0.26$, again contradicting \eqref{nc:19}. Thus $N_C=1$. The negative group consists of one heavy label and a light class of total mass
\begin{equation}\label{nc:36}
 M_C=w^2/4.
\end{equation}

This is case~(2), which completes the classification.
\end{proof}

\section{The leading terms of the potential and the proof of finiteness}\label{sec:leading}

Choose the signs as in Proposition~\ref{nc:patterns} and the sequence of Proposition~\ref{nc:sequence} with $\mu\to+\infty$ in this sign convention. Put $\tau=\mu^{-1/2}>0$. This is a scale along the sequence and need not be a local coordinate on $X$. Call an edge \emph{singular} when $a_i a_j=1$, equivalently $u_{ij}^0=0$.

\begin{lemma}[Leading terms of the potential]\label{nc:leading}
In each case of Proposition~\ref{nc:patterns}, a common subsequence gives $u_{ij}=\tau c_{ij}+o(\tau)$ with $c_{ij}\ne0$ on every singular edge. The squares of these coefficients are given by \eqref{nc:40a}--\eqref{nc:40c}. On every other edge $u_{ij}=u_{ij}^0+O(\tau^2)$. In particular the singular coefficients satisfy the cancellation identity \eqref{nc:41}.
\end{lemma}

\begin{proof}
Define
\begin{equation}\label{nc:37}
 Q_{ij}=\tau^2m_im_j\delta_i\delta_j u_{ij}^{-2}.
\end{equation}
Multiplying row $i$ in \eqref{fullrows} by $m_i\delta_i/\mu$ yields
\begin{equation}\label{nc:38}
 \sum_{j\ne i}Q_{ij}=m_i\delta_i.
\end{equation}
Each nonsingular pair has $u_{ij}^0\ne0$ and therefore $Q_{ij}=O(\tau^2)$.

Consider a concentrated unit group with one heavy label $H$ and a set $I$ of $n_L$ light labels of total mass $b_L=n_L\varepsilon$. Summing \eqref{nc:38} over the heavy label and over the light labels gives
\begin{equation}\label{nc:39}
 \sum_{i\in I}Q_{Hi}\longrightarrow\sigma,\qquad
 \sum_{\substack{i<j\\i,j\in I}}Q_{ij}
       \longrightarrow\frac{\sigma(b_L-1)}2,
\end{equation}
where $\sigma$ is the sign of the group. Equation~\eqref{nc:39} determines only the two sums. To recover individual edges, first suppose the light labels form one original class. The heavy--light inverse distances then agree on the real arc by the positive cube-root choice, as do the light--light inverse distances. These identities persist in the common field, so the $Q_{ij}$ within each edge type agree. The only other possibility by Proposition~\ref{nc:patterns} is $n_L=2$ with two original light classes. Subtract their rows in \eqref{nc:38}. The mutual edge cancels exactly, all other external terms are $O(\tau^2)$, and $\varepsilon(\delta_{L_1}-\delta_{L_2})\to0$. Hence $Q_{HL_1}-Q_{HL_2}\to0$. In both situations
\begin{equation}\label{nc:40}
 Q_{Hi}\longrightarrow\frac{\sigma}{n_L},\qquad
 Q_{ij}\longrightarrow\frac{\sigma(b_L-1)}{n_L(n_L-1)}
 \quad(i,j\in I,\ i\ne j).
\end{equation}
For each retained nonunit group, one magnitude part is a singleton. The row of any label in the other part then has exactly one singular edge, and \eqref{nc:38} shows that its $Q_{ij}$ limit is nonzero. For every singular edge we now have $(u_{ij}/\tau)^2=m_im_j\delta_i\delta_j/Q_{ij}$ tending to a finite nonzero number. The finitely many ratios are therefore bounded and bounded away from zero. Passing to a common subsequence, write $c_{ij}=\lim u_{ij}/\tau$. From \eqref{nc:18} and \eqref{nc:40},
\begin{align}
 c_{Hi}^2&=\frac{b_L}{\sigma},\label{nc:40a}\\
 c_{ij}^2&=\frac{\varepsilon^2n_L(n_L-1)}{\sigma(b_L-1)},
       &&i,j\in I,\ i\ne j,\label{nc:40b}\\
 c_{ij}^2&=\frac{m_j}{a_i}=\frac{\sigma_Cb_C}{2}
       &&\text{for a nonunit group with singleton label }j.
       \label{nc:40c}
\end{align}
For the last equality use $a_i=1/a_j$ and the fact that the other part has mass $m_j a_j^2$. The squares fix the moduli and the real or imaginary axes. Whenever we use a common sign for different edges below, we obtain it from equality of the inverse-distance germs on the original arc.

These singular edges determine the full first-order term of the potential. Their cube equations give $\delta_i\delta_j=1+O(\tau^3)$. A unit group has at least three labels. For three distinct labels in it, the identity
\[
 \delta_i^2=\frac{(\delta_i\delta_j)(\delta_i\delta_l)}
                 {\delta_j\delta_l}
\]
implies $\delta_i=a_i+O(\tau^3)$. In a retained nonunit group let $j$ be the singleton label and let $I'$ be the other magnitude part, of total mass $M'$. Subtract the sum of their rows in \eqref{nc:38} from that of $j$. All singular $Q_{ij}$ cancel exactly. Since $\delta_i=1/\delta_j+O(\tau^3)$ for $i\in I'$, the remaining terms give
\[
 m_j\delta_j-M'/\delta_j=O(\tau^2).
\]
The reciprocal mass relation yields $m_ja_j^2=M'$. The function $z\mapsto m_jz-M'/z$ has derivative $2m_j\ne0$ at $a_j$. Hence $\delta_j=a_j+O(\tau^2)$ and then $\delta_i=a_i+O(\tau^2)$ for every $i\in I'$. On each nonsingular edge the local cube root through $u_{ij}^0\ne0$ is holomorphic, so $u_{ij}-u_{ij}^0=O(\tau^2)$. Using the constant-potential identity $\mathcal U=U_0$, subtracting its value at $P$, dividing by $\tau$ and passing to the limit therefore gives
\begin{equation}\label{nc:41}
 \sum_{\substack{i<j\\a_i a_j=1}}m_im_jc_{ij}=0.
\end{equation}
\end{proof}

\subsection*{Exclusion of the three patterns}

The positive unit group contributes real terms to \eqref{nc:41} through its heavy-light edges, while its light-light edges contribute purely imaginary terms, by \eqref{nc:40a}--\eqref{nc:40b} and $0<b_L<2/5$. A negative nonunit group contributes purely imaginary terms by \eqref{nc:40c}.

\smallskip\noindent\emph{Case (1). The real part.}
If the negative side has two groups, the $n_L\ge2$ light labels in the positive unit group belong to one original class. Their heavy-light terms in \eqref{nc:41} have equal leading coefficients and sum to a nonzero real number. All other singular terms are purely imaginary. This contradicts \eqref{nc:41}.

\smallskip\noindent\emph{Case (2). The imaginary part.}
If the negative side has one nonunit group, then $n_L=2$ and $b_L=2\varepsilon$. Its total weight is $w=1+2\varepsilon$. The light labels in that group belong to one original class, so their edges to the single heavy label have identical coefficients. By \eqref{nc:36} and \eqref{nc:40c} the modulus of their sum, which is purely imaginary, is
\[
 \frac{w^2}{4}\sqrt{\frac w2}>\frac1{4\sqrt2}.
\]
The only other imaginary contribution comes from the light-light edge in the positive unit group. Its modulus is $\varepsilon^3/\sqrt{1/2-\varepsilon}<1/(4\sqrt2)$, so cancellation is impossible.

\Needspace{8\baselineskip}
\smallskip\noindent\emph{Case (3). The real part.}
If both signs consist of concentrated unit groups, each group contains exactly two light labels. The real contribution from the positive group has modulus either $0$ or $2\varepsilon\sqrt{2\varepsilon}$. The negative group's light-light edge has real modulus $\varepsilon^3/\sqrt{1/2-\varepsilon}$. For $0<\varepsilon<10/117<1/10$, we have $\varepsilon^3<8(1/2-\varepsilon)$. Squaring the two positive moduli shows that the latter lies strictly between the two possible moduli from the positive group. The real terms cannot cancel, contradicting \eqref{nc:41}.

\begin{proof}[Proof of Theorem~\ref{main-noncospherical}]
Section~\ref{nc:real-setup} verifies \eqref{ordered} for equal masses, for one light label at any ratio, and for $1<R\le117/10$. Corollary~\ref{nc:ordered-finite} proves the result in these cases. For $R>117/10$ with at least two light labels, an infinite $\mathcal S_n^\ast$ would give a pole by Proposition~\ref{nc:sequence}. Proposition~\ref{nc:patterns} and Lemma~\ref{nc:leading} reduce it to the three contradictions above.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main-all}]
By Theorems~\ref{main-cospherical} and~\ref{main-noncospherical}, the disjoint union $\mathcal S_n^0\sqcup\mathcal S_n^\ast$ is finite. The injection of Proposition~\ref{realization} into its quotient by sign proves the theorem. Only this forward implication is needed on the nonzero multiplier branch.
\end{proof}

\subsection*{Dependence of the count on the mass ratio}
Fix $n$ and a partition $A\sqcup B$ as in Section~\ref{sec:intro}. For masses $\one_A+q\one_B$ there is a finite set of ratios $E\subset(0,\infty)$ such that the number of labeled classes is constant on each component of $(0,\infty)\setminus E$. To see this, consider the set of pairs $(q,\mathbf r)$ with $q>0$ and $\mathbf r$ a realized positive distance array at scale $\lambda=m_0$. Introduce auxiliary positions in $\R^{n-2}$, impose $r_{ij}^2=|x_i-x_j|^2$ and \eqref{cc} after clearing denominators, and require rank $n-1$ of the augmented matrix by its minors. Projecting out the position coordinates one at a time preserves semialgebraicity by the Tarski--Seidenberg theorem \cite[Thm.~2.2.1, pp.~26--27]{BCR98}.

The fiber at $q$ is in bijection with the labeled similarity classes. Indeed the distances fix the shape up to isometry at this scale. It is finite by Theorem~\ref{main-all}. Semialgebraic triviality \cite[\S9.3, Thm.~9.3.2, p.~221]{BCR98} partitions the ratio axis into finitely many semialgebraic sets with homeomorphic fibers over each. Split these sets into intervals and singletons. Take $E$ to consist of the singleton pieces and all finite positive endpoints of the interval pieces. Each component of $(0,\infty)\setminus E$ then lies in one interval piece, so the count is constant there. Taking the maximum over all pieces and the finitely many label partitions gives a bound depending only on $n$. For the general mass-independent bound when the count is finite, see \cite[Prop.~2.14.1, p.~157]{Moe15}.

\appendix
\section{Comparing the extreme coordinates}\label{app:end}

We now prove Proposition~\ref{realbound}. Throughout Appendices~\ref{app:end}--\ref{app:long}, unless stated otherwise, we fix a solution $(\delta,\mathbf r,0)\in\mathcal S_n^0$ whose active labels carry at most two distinct masses. There is no restriction on the positive masses at inactive labels. We scale the least active mass to $1$ and denote the other active mass, if present, by $R>1$. The terms \emph{light} and \emph{heavy} refer only to active labels. Lemma~\ref{side} itself holds for arbitrary positive masses.

We sum over the active labels $\ell$ with weights $w_\ell=m_\ell\delta_\ell^2$, counting each label separately. When a coordinate denotes a chosen label, removing it from a sum removes only that label. Choose the common sign so that
\[
 a=\max_\ell \delta_\ell\ge b=-\min_\ell \delta_\ell>0 .
\]
The constants used throughout the real estimates are
\[
 A_0=0.99,\qquad h_0=0.66,\qquad d_0=0.81,\qquad c_0=0.59.
\]
Our first aim is to show that if $a>A_0$, the light labels occupy precisely the two extreme values. We will then bound the number of values between them by counting zeros of a single real function.

\subsection{Kernel estimates}
Recall $k=2/3$ and $q(z)=(g(z)-1)/z$. The integral following \eqref{E} shows that $q$ is strictly increasing and strictly convex, since the first three derivatives of $g$ are positive. Differentiation under this integral is valid on compact subintervals of $z<1$, where the next derivative is uniformly bounded. With $v=(1-z)^{1/3}$,
\[
 q(z)=\frac{1+v}{v^2(1+v+v^2)},\qquad
 (1-z)q(z)=1-\frac1{1+v+v^2}.
\]
In particular $(1-z)q(z)$ decreases strictly. We will use
\begin{equation}\label{boundsq}
 q_-(z):=\frac4{6-5z}\le q(z)\le q_+(z):=\frac{6-z}{9(1-z)}
       \quad(z<1).
\end{equation}
On substitution, $q-q_-$ and $q_+-q$ become, respectively,
\[
 \frac{(v-1)^2(v^2+3v+1)}{v^2(5v^3+1)(v^2+v+1)},\qquad
 \frac{(v-1)^2(v^3+3v^2+6v+5)}{9v^3(v^2+v+1)}.
\]
A sharper lower bound needed for several comparisons is
\begin{equation}\label{rational}
 q(z)\ge q_2(z):=\frac{9(2-z)}{10z^2-36z+27}\qquad(z\le0.65).
\end{equation}
Here the denominator and $1+zq_2(z)$ are positive. Cubing gives the bound for both signs of $z$ because
\[
 \frac{(1-z)^2(1+zq_2(z))^3-1}{z}
  =\frac{z^4(z-2)(z^2-54z+54)}{(10z^2-36z+27)^3}\le0 .
\]
At zero use continuity. More generally, all numerical bounds for $q$ below can be checked by comparing $(1-z)^2(1+zC)^3$ with one when $1+zC>0$, reversing the comparison on division by a negative $z$.

For the logarithmic derivative $\eta(z)=zq'(z)/q(z)$ the formula in $v$ gives
\begin{equation}\label{logq}
 1+\eta(z)=k\frac{1+v+v^2}{v^3(1+v)},\qquad
 \frac{\dd}{\dd v}(1+\eta(z))
 =-k\frac{2v^3+4v^2+6v+3}{v^4(1+v)^2}.
\end{equation}
Hence $\eta$ increases with $z$ and is greater than $-1$. In particular, for fixed $y$, $x^2q(xy)$ increases with $x>0$ on $xy<1$, since its logarithmic derivative with respect to $x$, multiplied by $x$, is $2+\eta(xy)>0$.

\subsection{How the polynomial inequalities are verified}\label{sub:bern}
We give the coefficient formula and rational lower bounds so that the interval estimates below can be reproduced by elementary arithmetic. For a polynomial $F(t)$ on $[u,v]$, first write $F(u+(v-u)x)=\sum_i a_i x^i$. Its Bernstein coefficients of degree $N\ge\deg F$ are the numbers
\begin{equation}\label{bern}
 B_j=\sum_{i=0}^j a_i\frac{\binom ji}{\binom Ni},\qquad
 F(u+(v-u)x)=\sum_{j=0}^N B_j\binom Nj x^j(1-x)^{N-j}.
\end{equation}
The identity follows by exchanging the sums and using $\binom Nj\binom ji=\binom Ni\binom{N-i}{j-i}$. The weights on the right are nonnegative and sum to one on $[0,1]$. For two variables apply the formula to each variable in turn. Unless specified, use the degree of the polynomial after cancellation.

For ease of reproduction, if $F(t)=\sum_i f_i t^i$, the inputs to \eqref{bern} are $a_i=(v-u)^i\sum_{j\ge i}\binom ji f_j u^{j-i}$. In particular every lower bound $B_j>L$ in the tables can be checked by the integer comparison
\[
 \sum_{i=0}^j a_i\binom ji i!(N-i)!>N!L
\]
after clearing positive denominators. We also use the polynomial
\begin{equation}\label{residual}
 \mathcal R(F,e,m)(t)=
   \frac{F(t)-F(e)-(t-e)F'(e)}{(t-e)^2}-m .
\end{equation}
The division is exact. If $F(e)>0$, $4mF(e)\ge F'(e)^2$ and $\mathcal R(F,e,m)>0$ on the interval, then $F>0$ there. Indeed the quadratic $F(e)+(t-e)F'(e)+m(t-e)^2$ is nonnegative, and the residual gives strict inequality away from $e$.

\subsection{Two labels of the same sign}
\begin{lemma}\label{side}
Fix arbitrary positive masses and a solution in $\mathcal S_n^0$. On either side of zero, if the greatest modulus $p$ occurs only once, its mass is strictly smaller than the mass at the second largest modulus $u$. The ratio of the latter mass to the former exceeds $1.3$ if $p^2\ge0.9$ and exceeds $1.5$ if $p^2\ge0.98$.
\end{lemma}
\begin{proof}
Reverse signs so that $p>u>0$. Let the corresponding masses be $m_p,m_u$. For any other positive coordinate $y\le u$, decrease of $(1-z)q(z)$ gives
\[
 q(py)-q(uy)<\frac{(p-u)y}{1-uy}q(py)
      \le\frac{(p-u)u}{1-u^2}q(py).
\]
For $y<0$ the difference is negative. Put $X=p^2$ and $z=pu$. Subtracting the two equations \eqref{E}, keeping the mutual terms separate, bounds their remaining difference by $(p-u)u(m_p-m_u u^2q(z))/(1-u^2)$. Rearrangement gives
\begin{equation}\label{diff}
 m_p[1-z+(X-z^2)q(z)]<
 m_u[1-u^2+u^2(1-z)q(z)] .
\end{equation}
The left bracket minus the right one is $(p-u)((p(1-u^2)+u)q(z)-u)>0$. Indeed $u^2<z<\chi_0$ and $(2-u^2)q(u^2)>1$ by \eqref{boundsq}. Both brackets are positive, which proves the first assertion.

For the quantitative bounds define
\[
 F(X,z,\gamma)=1-z+(X-z^2)q(z)
             -\gamma[1-z^2/X+(z^2/X)(1-z)q(z)] .
\]
At fixed $z$, its derivative in $X$ exceeds $k-\gamma(0.65)^2/(2X^2)$, since $v=(1-z)^{1/3}>0.7$ and $1-(1-z)q(z)<1/2$. This lower bound is positive for $X\ge X_0$ in both rows of the following table. For $v^2(1+v+v^2)F(X_0,1-v^3,\gamma)$ on $[0.7,1]$, substitution in \eqref{bern} gives
\[
\begin{array}{ccccc}
 X_0&\gamma&N&\text{minimizing index}&\min_j B_j\\ \hline
 0.98&1.5&8&1&75731/5600000\\
 0.9&1.3&8&0&7475157/100000000
\end{array}
\]
Thus $F>0$ for $X\ge X_0$, and \eqref{diff} proves the claimed ratios.
\end{proof}

\subsection{The two extremes for a large coordinate}
\begin{lemma}\label{ends}
Suppose that the active masses of a solution in $\mathcal S_n^0$ take at most two values and $a>A_0$. With the least active mass scaled to $1$, both $1$ and $R$ occur among the active labels, $R>1.5$, and the active labels of mass $1$ have precisely the two coordinates $a$ and $-b$. The value $a$ occurs at a single label.
\end{lemma}
\begin{proof}
Since $a^2>A_0^2=0.9801>\chi_0$, \eqref{pair} makes $a$ unique. There is a second positive label. Let $t$ be the second largest positive entry, so $0<t<0.648/a<h_0$. As $a^2>0.98$, Lemma~\ref{side} gives $m_t/m_a>1.5$. With at most two active mass values, this forces $m_a=1$ and $m_t=R>1.5$.

\smallskip\noindent\emph{The negative extreme.}
The mass at $-b$ is either $1$ or $R$. If it were $R$, this extreme would have to be repeated by Lemma~\ref{side}, since no active mass exceeds $R$. Hence $b^2<\chi_0$ and $b<d_0$. For $-b\le s\le t$ write
\[
 K_y(s)=(1-s^2)^kq(sy),\qquad
 F(s)=\sum_\ell w_\ell K_{\delta_\ell}(s).
\]
Adding back the self term to \eqref{E} gives $F(\delta_\ell)=m_\ell$ whenever the coordinate is in this interval, since $1+\delta_\ell^2 q(\delta_\ell^2)=g(\delta_\ell^2)$. In particular $F(t)=F(-b)=R$.

The difference $K_y(t)-K_y(-b)$ increases with $y$, since its derivative is the sum of positive multiples of $q'(ty)$ and $q'(-by)$. For $y=t$ it is nonnegative since $K_t(t)=(1-(1-t^2)^k)/t^2\ge k\ge K_t(-b)$. For $y=-b$ it is nonpositive by the same argument. Keep the term at $a$, discard the chosen term at $t$, and bound the other differences from below by the difference at $-b$. The sum of their weights is at most $(1-Rt^2q(at))/q(-ab)$ by the $a$ row. Thus
\begin{equation}\label{cross}
 \frac{F(t)-F(-b)}{a^2}\ge
 K_a(t)-K_a(-b)-
 \frac{1-Rt^2q(at)}{a^2q(-ab)}\big(K_{-b}(-b)-K_{-b}(t)\big).
\end{equation}
The fraction is nonnegative and decreases with $a$ and $R$, since $a^2q(-ab)$ increases with $a$ by \eqref{logq} and $q(at)$ increases. Also $K_a(t)-K_a(-b)$ increases with $a$. Thus replacing $a,R$ by $A_0,1.5$ gives a lower bound on the right.

To make the sign explicit, use $(1-s)^k\le1-ks-s^2/9$ for $0\le s<1$ and the two lower bounds
\[
 (1-s)^k\ge1-3s/4\quad(0\le s\le0.45),\qquad
 (1-s)^k\ge1-ks-s^2/6\quad(0\le s\le0.648).
\]
For the upper bound the third derivative is negative. For the lower bounds the quotients $(1-(1-s)^k)/s$ and $(1-ks-(1-s)^k)/s^2$ increase, by integrating the increasing first and second derivatives of $1-(1-s)^k$ along $[0,s]$ with the respective weights $1$ and $1-v$ after scaling to $[0,1]$. Cubing at the right endpoints gives the stated constants.

Put $r_0=1-5A_0t/6$. Multiplying the right side of \eqref{cross} after replacement by $A_0^2$ and using \eqref{boundsq} gives the following lower bound.
\begin{align*}
 P(t,b)={}& A_0^2\big[(1-3t^2/4)q_-(A_0t)
             -(1-kb^2-b^4/9)q_+(-A_0b)\big]\\
 &-\frac{(1-t^2/r_0)(1+5A_0b/6)}{k}
       \big[k+b^2/6-(1-3t^2/4)q_-(-bt)\big].
\end{align*}
Here $r_0-t^2>0$ for $t\le h_0$. The bound $k+b^2/6$ comes from $K_{-b}(-b)=(1-(1-b^2)^k)/b^2$ on the actual domain $b^2<\chi_0<0.648$. Only the resulting polynomial inequality is checked on the larger rectangle below. The polynomial
\[
 P_0(t,b)=r_0(1+A_0b)(1+5bt/6)P(t,b)
\]
has degrees at most $(4,6)$. For completeness, if $P_0(h_0x,d_0y)=\sum c_{ij}x^iy^j$, formula \eqref{bern} gives
\[
 B_{uv}=\sum_{i=0}^{\min(u,4)}\sum_{j=0}^v
 c_{ij}\frac{\binom ui\binom vj}{\binom{16}i\binom6j},
 \qquad 0\le u\le16,\quad 0\le v\le6 .
\]
Expanding the displayed polynomial gives $B_{00}=0$ and
\[
 \min_{(u,v)\ne(0,0)}B_{uv}=B_{8,6}
 =\frac{54522650538512160962913}{5200000000000000000000000}>0.01 .
\]
Thus $P_0>0$ for positive $t,b$ throughout the rectangle. All clearing factors are positive, contradicting $F(t)=F(-b)$.

\smallskip\noindent\emph{Excluding further light values.}
Take two light coordinates on the same side, reversing signs to write them as $p>u>0$. Suppose all remaining positive coordinates are at most $L_0$ and $uL_0<1$. Let $E$ be any chosen part of the negative labels' contribution to the $p$ row of \eqref{E}. Subtracting the two rows and dividing by $p-u$ gives a sum of weighted differences $[q(py)-q(uy)]/(p-u)$ equal to $(p+u)q(pu)$. The negative labels contribute strictly negative differences. For positive labels the bound used in Lemma~\ref{side} is now $L_0q(py)/(1-uL_0)$. Applying the $p$ row to their sum gives
\begin{equation}\label{lightdiff}
 (p+u)q(pu)<\frac{L_0}{1-uL_0}\big(1-u^2q(pu)-E\big).
\end{equation}
If $p=a$, use $L_0=\chi_0/a$ and $E=0$. Rearrangement requires $L_0>(a+u)q(au)/g(au)\ge k(a+u)$, since $1-(1-z)^k\ge kz$ for $z\ge0$. This contradicts $0.648/A_0<kA_0$.

On reversing the signs for the negative side, take $p=b$, $L_0=b$ and $E=a^2q(-ab)$. With $z=bu$ we obtain
\[
 (1+u/b-z)q(z)<1-a^2 q(-ab)\le g(-a^2).
\]
If $b^2\le6$, the left side is at least $(1-5z/6)q(z)\ge k$, while $g(-A_0^2)<k$. If $b^2>6$, the left side exceeds $(1-z)q(z)>(1-\chi_0)/\chi_0>1/2$, while $g(-6)<1/2$. This proves the lemma.
\end{proof}

\subsection{A common function for the zero counts}
For every active mass $\rho$, define
\begin{equation}\label{rootfun}
 E_\rho(t)=\sum_\ell m_\ell\delta_\ell g(t\delta_\ell)-\rho t g(t^2),
 \qquad |t|<1,\quad t\delta_\ell<1\quad\text{for every }\ell .
\end{equation}
Balance makes $0$ a zero. Each coordinate of mass $\rho$ in the domain is another zero, because the subtracted term removes precisely one self term from the sum. Distinct zeros of any differentiable function force a zero of its derivative between consecutive zeros. Indeed the function either vanishes on the interval between them or attains a nonzero extremum in its interior. For an analytic function a zero of order $m$ also contributes a zero of order $m-1$ after differentiation, by its local series. Consequently multiplying by positive analytic factors and differentiating once can decrease the number of zeros by at most one. We shall apply this observation on closed intervals contained in the domain, where all the functions extend to a neighborhood.

For use in two of the estimates, introduce
\begin{equation}\label{op}
 \LL_{\nu,C} f=(1-Ct^2)f''-2(\nu+1)Ct f'-\nu(\nu+1)Cf .
\end{equation}
Even when $C$ varies with $t$, it enters only as a coefficient. Differentiating twice and collecting powers of $x$ gives
\begin{equation}\label{opkernel}
 \LL_{\nu,C}(1-tx)^{-\nu}
  =\nu(\nu+1)(x^2-C)(1-tx)^{-\nu-2}.
\end{equation}

\section{At most two values per mass for small coordinates}\label{app:small}

\begin{proposition}\label{small}
If the active masses take at most two values and $a\le A_0$, each active mass has at most two distinct nonzero Gale coordinate values.
\end{proposition}
\begin{proof}
The domain of \eqref{rootfun} is now $(-1,1)$. With $\nu=k+1=5/3$ put
\[
 B(t)=\sum_\ell\frac{w_\ell}{(1-t\delta_\ell)^\nu},\qquad
 T(t)=(tg(t^2))'=\frac{1+t^2/3}{(1-t^2)^\nu}.
\]
Then $E_\rho'=kB-\rho T$. The ratio $B/T$ is positive and tends to zero at both ends. We will show that its second derivative is negative at every stationary point. After extension by zero to the endpoints, the ratio attains its positive maximum in the interior. Two strict maxima would force an intervening minimum. Thus there is exactly one stationary point. On either side the ratio is strictly monotone. Consequently $E_\rho'$ has at most two distinct zeros and $E_\rho$ at most three. One is zero itself.

\smallskip\noindent\emph{A differential inequality.}
Choose $C$ in \eqref{op} to make $\LL_{\nu,C}T=0$. Solving for $C$ and substituting $T$ gives
\[
 C=\frac{T''}{t^2T''+2(\nu+1)tT'+\nu(\nu+1)T}
   =\frac{7t^4+126t^2+27}{N_C},\qquad
 N_C=t^6+8t^4+121t^2+30 .
\]
Differentiation gives $N_C^2 C'=2t(1-t^2)(7t^6+259t^4+501t^2+513)$. Hence $0.9=C(0)\le C(t)<C(1)=1$. At a stationary point of $B/T$ the product rule gives $\LL_{\nu,C}B=(1-Ct^2)T(B/T)''$. By \eqref{opkernel} it therefore suffices to prove
\begin{equation}\label{sumneg}
 \sum_\ell w_\ell\frac{\delta_\ell^2-C}{(1-t\delta_\ell)^{p_0}}<0,
 \qquad p_0=\nu+2=11/3 .
\end{equation}
We may take $t\ge0$ by reversing the signs of $t$ and all coordinates together, since $C$ is even. This may interchange the two extremes. For this comparison we drop the convention $a\ge b$ and use only $\max_\ell|\delta_\ell|\le A_0$ and estimates on each side separately. If all squares are at most $C$, at least one is strictly smaller by \eqref{pair}. Since $C(0.60)>A_0^2$, we may now assume $0\le t\le0.60$ and $\max_\ell\delta_\ell^2>C$.

Call an entry exceptional if its modulus exceeds $d_0$. There is at most one on each side by \eqref{pair}. Each is the unique maximum in modulus on its side. Lemma~\ref{side} makes its mass strictly smaller than that at the second largest modulus on the same side. Since there are at most two active mass values, both occur and these two masses are $1$ and $R$, respectively. Some exceptional entry has square greater than $C\ge0.9$, so the quantitative part of Lemma~\ref{side} gives $R>1.3$. Set
\[
 P=A_0^2(A_0^2-C),\qquad
 U=\frac{P}{(1-A_0t)^{p_0}},\qquad V=\frac{P}{(1+A_0t)^{p_0}},
 \qquad D(y)=\frac{C-y^2}{(1-ty)^{p_0}}.
\]
Here $P>0$. With $[u]_+=\max(u,0)$, the positive contributions per unit mass of exceptional entries $r,-s$ are bounded by
\begin{equation}\label{UV}
 U_r=\frac{r^2[r^2-C]_+}{(1-rt)^{p_0}}\le U<0.16,\qquad
 V_s=\frac{s^2[s^2-C]_+}{(1+st)^{p_0}}\le V<0.08 .
\end{equation}
For the second comparison, when $s^2>C$ the logarithmic derivative of $V_s$ multiplied by $s$ exceeds $4-p_0>0$. The first comparison is immediate from monotonicity of each positive factor. Also $P\le A_0^2(A_0^2-0.9)<0.08$. We verify $U<0.16$ at the end of the proof along with two further inequalities in $t$.

\smallskip\noindent\emph{One exceptional entry.}
If the only exceptional coordinate is $e$, then $|e|>\sqrt{0.9}>0.94$. Its mass equals $\sum_{y\ne e}w_y q(ey)$ by \eqref{E}, where $w_y$ is the weight of the label at $y$. To absorb its positive contribution in \eqref{sumneg}, it suffices to show $D(y)>Uq(ey)$ for $e>0$, or $D(y)>Vq(ey)$ for $e<0$, at every remaining label. We always have $q(ey)<q(\chi_0)=1/\chi_0<1.55$ by \eqref{pair}.

If $e<0$, use $D(y)\ge(0.9-d_0^2)/(1+A_0t)^{p_0}$ and $0.9-d_0^2>0.08\cdot1.55$. If $e>0$ and $y>0$, then $y<0.65/0.94<0.70$ and $D(y)\ge0.9-0.70^2>0.16\cdot1.55$. For $e>0$ and $y=-v<0$, set $W(v)=q_+(-0.94v)\ge q(-ev)$. The logarithm of $W(v)=k(1+0.94v/6)/(1+0.94v)$ has positive second derivative, while
\[
 \frac{\dd^2}{\dd v^2}\log D(-v)
 \le -2/C+p_0(0.60)^2<0 .
\]
Thus $\log(D(-v)/W(v))$ is concave, so its minimum on $[0,d_0]$ occurs at an endpoint. At zero use $D(0)=C\ge0.9$ and $W(0)=k$. At $d_0$ we have $W(d_0)<0.43$ and will verify $D(-d_0)>0.16\cdot0.43$ below.

\smallskip\noindent\emph{Two exceptional entries.}
Write them as $r,-s$. All other entries have modulus less than $h_0$. Indeed, if the second largest modulus on either side were at least $h_0$, its mass would be $R>1.3$ by the preceding comparison on that side. Keep this term and the opposite extreme in the row of the exceptional entry on that side. Depending on whether the largest modulus is opposite or on the same side, the resulting lower bounds for that row are, respectively,
\[
 0.9q_-(-A_0^2)+1.3h_0^2q_2(d_0h_0)>1,\qquad
 d_0^2q_-(-A_0^2)+1.3h_0^2q_2(0.94h_0)>1.
\]
Both contradict its unit mass. These comparisons use \eqref{boundsq}--\eqref{rational} and $\max(r,s)>0.94$.

To allocate the two positive contributions together, put $\alpha'=r^2q(-rs)$, $\beta'=s^2q(-rs)$. By \eqref{logq}, $\alpha',\beta'\le A_0^2q(-d_0 A_0)<0.4$, while $\alpha'\beta'=(1-g(-rs))^2<q(-1)^2<0.14$. Writing the two rows as
\[
 m_r=\sum_y w_yq(ry)+\beta'm_{-s},\qquad
 m_{-s}=\sum_y w_yq(-sy)+\alpha'm_r
\]
with both exceptional labels omitted, we solve for their masses. In $m_rU_r+m_{-s}V_s$ the coefficient of $w_y$ becomes
\begin{equation}\label{twoalloc}
 \frac{U_r\big(q(ry)+\beta'q(-sy)\big)
       +V_s\big(q(-sy)+\alpha'q(ry)\big)}{1-\alpha'\beta'} .
\end{equation}

For $y<0$ and $U_r>0$ we have $r>0.94$. Put $u=s|y|\le\chi_0$. Since $s<1$, the first bracket is at most $q(-0.94u)+0.4q(u)$. This is convex in $u$, so it is bounded by the larger endpoint value. As $\chi_0>0.64$ and $q(-0.94\cdot0.64)<0.45$, the bound is $\max(1.4k,0.45+0.4\cdot1.55)=1.07$. The second bracket is less than $1.55+0.4k<1.82$. A bracket with zero multiplier may be discarded. For $y>0$ the two bounds are interchanged by exchanging $r$ and $s$ and reversing signs.

For $y>0$, \eqref{twoalloc} is less than $(0.16\cdot1.82+0.08\cdot1.07)/0.86<0.9-h_0^2\le D(y)$. For $y<0$, use $D(y)\ge(C-h_0^2)/(1+h_0t)^{p_0}$. It suffices to prove
\begin{equation}\label{doublebound}
 0.86(C-h_0^2)>P\left[
 1.07\left(\frac{1+h_0t}{1-A_0t}\right)^{p_0}+
 1.82\left(\frac{1+h_0t}{1+A_0t}\right)^{p_0}\right].
\end{equation}
There is at least one remaining label on each side, so these strict bounds imply \eqref{sumneg}.

\smallskip\noindent\emph{Verification of the three interval estimates.}
For $m>0$ and positive $a_1=1+Yt$, $b_1=1+zt$, define
\[
 J(z,Y,m)=\frac{a_1^3(2ma_1+b_1/m^2)}{3b_1^4}.
\]
Then $(a_1/b_1)^{11/3}\le J(z,Y,m)$, by expanding $(x-m)^2(x+2m)\ge0$ at $x=(b_1/a_1)^{1/3}$. To prove the upper bound on $U$ in \eqref{UV} and \eqref{doublebound}, respectively, it now suffices to show positivity of
\begin{align*}
 F_1&=N_C(1-A_0t)^4\big[0.16-PJ(-A_0,0,0.86)\big],\\
 F_2&=N_C(1-A_0^2t^2)^4
 \big[0.86(C-h_0^2)-P\big(1.07J(-A_0,h_0,0.77)+1.82J(A_0,h_0,1.04)\big)\big].
\end{align*}
To bound $D(-d_0)$ from below, it suffices to show that it decreases with $t$. Differentiation reduces this to positivity of $F_3=N_C^2[p_0d_0(C-d_0^2)-(1+d_0t)C']$. For $i=1,2$ set $m_i^*=F_i'(e_i)^2/(4F_i(e_i))$. The following are rational lower bounds from \eqref{bern} on $[0,0.60]$.
\[
\begin{array}{lccccc}
 \text{Polynomial}&e_i& F_i(e_i)>&N&\text{minimizing index}&\min B_j>\\ \hline
 \mathcal R(F_1,e_1,m_1^*)&0.36&0.023&8&8&6\\
 \mathcal R(F_2,e_2,m_2^*)&0.428&0.466&12&0&26\\
 F_3&\text{--}&\text{--}&12&2&581
\end{array}
\]
Formula \eqref{residual} proves the first two inequalities. For the third, at $t=0.60$ direct cubing gives $(C-d_0^2)^3>(0.43\cdot0.16)^3(1+d_0t)^{11}$. This finishes the verification and proves \eqref{sumneg}.
\end{proof}

\section{The interior values when one extreme has modulus at most one}\label{app:short}

Return to the convention $a\ge b$ and assume $a>A_0$. By Lemma~\ref{ends}, among the active labels those with coordinates strictly between $-b$ and $a$ are precisely the heavy ones. Call their coordinates the \emph{interior values}, and let $I_R$ be the smallest closed interval containing them and zero. There is a positive interior value since $a$ occurs only once. At either endpoint of $I_R$, every factor $1-t\delta_\ell$ is positive by \eqref{pair} for distinct labels. For the self term, the modulus of an interior value is strictly smaller than that of the extreme on the same side, so its square is also less than $\chi_0$. Linearity in $t$ now gives $I_R$ inside the domain of $E_R$.

\begin{proposition}\label{short}
Under the hypotheses of Lemma~\ref{ends}, if $b\le1$, there are at most three interior values.
\end{proposition}

We apply four successive differentiations, with positive factors between them, to $E_R$. Only coordinates below $-c_0$ can give negative summands. We bound them by the same affine function of $a$ that bounds the positive part from below.

\subsection{The interval and the differential operators}
The $-b$ row gives $a^2q(-ab)<1$. If $a\ge2$, this contradicts $a^2q(-ab)\ge4q(-2)>1$ by \eqref{logq} and $b\le1$. Every positive interior value is below $0.65/A_0<h_0$. For any negative one, say $-v$, the same row gives
\begin{equation}\label{resmass}
 Rv^2q(v^2)\le Rv^2q(bv)<1-a^2q(-ab)\le g(-a^2)<0.64.
\end{equation}
Since $g(h_0^2)-1>0.64/1.5$ and $R>1.5$, we have $v<h_0$. Consequently $A_0<a<2$ and $I_R\subset(-h_0,h_0)$.

Define
\[
 \mathcal A_{r,\nu} f=\frac{1-rt}{\nu}f'-rf
   =\frac{(1-rt)^{1-\nu}}{\nu}\big((1-rt)^\nu f\big)' .
\]
For $\nu>0$ and $1-rt>0$ this loses at most one zero by the argument after \eqref{rootfun}. Its action on a summand is particularly simple,
\[
 \mathcal A_{r,\nu}(1-tx)^{-\nu}=(x-r)(1-tx)^{-\nu-1}.
\]
Starting with $E_R'$, apply the three operators with $r=a,1,-c_0$ and corresponding exponents $k+1,k+2,k+3$. The factors $1-rt$ are positive on $I_R$. Put
\[
 p_1=k+4=14/3,\quad V_a(x)=x^2(a-x)(1-x)(x+c_0),\quad B_a=0.38a+0.60.
\]
The transformed expression is
\begin{align}
 \mathcal Y(t)
 &=\frac{(1+t)^{p_1}}{kR}\,
 \mathcal A_{-c_0,k+3}\mathcal A_{1,k+2}\mathcal A_{a,k+1}E_R'(t)
 \notag\\
 &=\frac{P_a(t)}{(1-t)^{8/3}}
  +\sum_\ell \frac{m_\ell}{R}V_a(\delta_\ell)
       \left(\frac{1+t}{1-t\delta_\ell}\right)^{p_1} .\label{transformed}
\end{align}
For the self term, start with $P=1+t^2/3$, the numerator of $T=(tg(t^2))'$ from Appendix~\ref{app:small}. For each $(r,\nu)$ above the numerator of $P/(1-t^2)^\nu$ changes by
\[
 P\longmapsto(1-rt)\big((1-t^2)P'/\nu+2tP\big)-r(1-t^2)P.
\]
After the three operations $P_a=-P/(k(1-t)^2)$. Explicitly,
\begin{align*}
 22000P_a(t)={}&a(413t^6+662t^5-1028t^4-6736t^3
                  +20105t^2-36366t+10230)\\
 &+236t^5+185t^4-1084t^3+30078t^2-28872t+12177 .
\end{align*}
The summand at $a$ has vanished. Since $b\le1$, the only negative summands of the sum in \eqref{transformed} have $\delta_\ell<-c_0$. Let $N(t)$ be the sum of their absolute values. We will prove $\mathcal Y(t)+N(t)>B_a$ and $N(t)<B_a$.

\subsection{A lower bound after deleting the negative summands}
For $-h_0\le t\le0$, the estimate we need is
\begin{equation}\label{Pneg}
 P_a(t)>B_a(1-t)^{8/3}.
\end{equation}
For positive $t\in I_R$, let $y$ be the largest positive interior value. We retain its summand, of mass $R$. We claim that
\begin{equation}\label{retain}
 \frac{V_a(y)}{(1-ty)^{p_1}}\ge
 \frac{V_a(t)}{(1-t^2)^{p_1}}.
\end{equation}
Since $t\le y<h_0$, consider the left side as a function of $x$ in $[t,h_0]$. The increasing substitution $v=x/(1-tx)$ rewrites it as
\[
 v^2\big(a-(1-at)v\big)\big(1-(1-t)v\big)
     \big(c_0+(1+c_0t)v\big)(1+tv)^{-1/3}.
\]
All three linear factors are positive and have concave logarithms. The other two factors together contribute $-2/v^2+t^2/(3(1+tv)^2)<0$ to the second logarithmic derivative. Thus the minimum occurs at an endpoint. To compare the endpoints it suffices, since $1-t^2\ge1-h_0t$ and $p_1>4$, to show
\begin{equation}\label{Vbound}
 V_a(h_0)(1-t^2)^4\ge V_a(t)(1-h_0t)^4\qquad(0\le t\le h_0).
\end{equation}
Once \eqref{retain} is known, multiplying the retained part of \eqref{transformed} by $(1-t)^{p_1}$ reduces the desired estimate to
\begin{equation}\label{Ppos}
 (1-t)^2P_a(t)+V_a(t)>B_a(1-t)^{p_1}
                  \qquad(0\le t\le h_0).
\end{equation}

Here are the coefficient checks for \eqref{Pneg}, \eqref{Vbound} and \eqref{Ppos}. Write $T_{\nu,d}=\sum_{j=0}^d\binom\nu j(-t)^j$. On the negative interval $(1-t)^{8/3}\le T_{8/3,3}$, and on the positive interval $(1-t)^{p_1}\le T_{p_1,5}$. In the first case the fourth derivative is negative, in the second the sixth derivative is negative. Integrating the respective derivative from zero successively an even number of times gives the asserted upper bounds. Define
\[
 \begin{gathered}
 F_a=P_a-B_aT_{8/3,3},\qquad
 G_a=(1-t)^2P_a+V_a(t)-B_aT_{p_1,5},\\
 L_a=\frac{V_a(h_0)(1-t^2)^4-V_a(t)(1-h_0t)^4}{h_0-t}.
 \end{gathered}
\]
All three are polynomials affine in $a$. For $a=A_0,2$ use respectively $e=0.18,0.21$ in the residual of $G_a$. At these two choices $G_a(e)>0.0017$ and $4\cdot0.09G_a(e)-G_a'(e)^2>0.0006$. Using \eqref{bern} after exact division gives the following strict lower bounds for the least coefficient.
\[
\begin{array}{lcccc}
 \text{Polynomial}&\text{Interval}&N&a=A_0&a=2\\ \hline
 F_a&[-h_0,0]&6&0.037&0.123\\
 L_a&[0,h_0]&8&0.015&0.121\\
 \mathcal R(G_a,e,0.09)&[0,h_0]&6&0.104&0.868
\end{array}
\]
Formula \eqref{residual} gives positivity of $G_a$ at both choices of $a$. Interpolation in $a$ now applies to $F_a,L_a,G_a$ themselves. This proves \eqref{Pneg}--\eqref{Ppos}, allowing equality in \eqref{Vbound} at $t=h_0$, and gives $\mathcal Y+N>B_a$ on $I_R$.

\subsection{An upper bound for the negative summands}
If $b\le c_0$ then $N=0$. Otherwise, for $c_0<v\le b$ put
\[
 A(v,t)=v^2(1+v)(v-c_0)\left(\frac{1+t}{1+vt}\right)^{p_1}.
\]
The absolute contribution of a label at $-v$, divided by $a+1$, is at most $(m_\ell/R)A(v,t)$ because $a+v\le a+1$. We have
\begin{equation}\label{Avt}
 A(v,t)\le A(v,h_0)\le0.82v^3 .
\end{equation}
The first inequality follows from monotonicity in $t$. For the second,
\[
 v\partial_v\log A(v,h_0)=2+\frac{v}{1+v}+\frac v{v-c_0}
             -\frac{p_1h_0v}{1+h_0v}
 \ge2+\tfrac12+\frac1{1-c_0}-\frac{p_1h_0}{1+h_0}>3.
\]
Indeed the sum of the middle fractions decreases since $1/(1+v)^2<c_0/(v-c_0)^2$. Hence $A(v,h_0)/v^3$ increases to $A(1,h_0)=0.82$.

Keep one label at $-b$ as the target of \eqref{E}. After removing the contribution of $a$, the remaining sum in that equation is $1-a^2q(-ab)\le 1-a^2q(-a^2)=g(-a^2)<0.64$, since $b\le a$ and $a>A_0$. Each further negative summand of \eqref{transformed} would require at least $c_0^2 q(c_0^2)$ in this row. Since $2c_0^2q_2(c_0^2)>0.64$, there can be at most one such additional summand. We compare their combined size to $B_a/(a+1)\ge1.36/3$, since this ratio decreases for $a\le2$.

If the additional label is light, it repeats $-b$. Then $b^2q(b^2)<0.64$ gives $b<0.73$, using $0.73^2q_2(0.73^2)>0.64$. Thus \eqref{Avt} gives $N/(a+1)\le2\cdot0.82\cdot0.73^3/1.5<1.36/3$.

If the additional label is heavy, say at $-v$, we claim $b<0.86$. Otherwise the $-b$ row would imply
\[
 1>A_0^2 q(-A_0 b)+1.5c_0^2q(bc_0)>1.
\]
The first inequality uses $v>c_0$ and \eqref{logq}. For the second, at $b=0.86$ the lower bound \eqref{rational} already exceeds one. The absolute derivative of the decreasing term is at most $A_0^3 k/(1+0.86A_0)$ by $(1-z)q'(z)<q(z)$. The derivative of the increasing term is at least
\[
 1.5c_0^3\left(\frac59+\frac{80}{81}(0.86c_0)
           +\frac{110}{81}(0.86c_0)^2\right)
 >\frac{A_0^3 k}{1+0.86A_0}.
\]
The quadratic lower bound for $q'$ follows by differentiating $q(z)=\int_0^1 g'(vz)\,\dd v$ at zero and using positivity of $q^{(4)}$ for $0\le z<1$. This proves the claim. Since $v<h_0$, monotonicity of $A(v,h_0)$ yields
\[
 N/(a+1)\le0.82\cdot0.86^3/1.5+A(h_0,h_0)<1.36/3 .
\]
For the last comparison one can subtract the first term on the right from $1.36/3$ and cube both positive sides, using $3p_1=14$.

If only the target label contributes, \eqref{Avt} gives $N/(a+1)\le0.82 b^3/R$. For $b\le b_0=0.935$, this is at most $0.82b_0^3/1.5<1.36/3$. Only the range $b_0<b\le1$ remains.

\subsection{The ratio forced by a large negative extreme}
\begin{lemma}\label{ratio}
Under the hypotheses of Lemma~\ref{ends}, if $b_0<b\le1$, then
\[
 \frac{R}{b^2}>1.673+0.8(a-A_0).
\]
\end{lemma}
\begin{proof}
Let $y$ again be the largest positive interior value. The rows at $a,y$ respectively imply
\[
 1\ge b^2q(-ab)+Ry^2q(ay),\qquad
 R\ge a^2q(ay)+b^2q(-by).
\]
First $y<y_1=0.57$. Indeed if $y\ge y_1$, substitute the second inequality into the first and set $v_1=q_2(A_0y_1)$. Using monotonicity of $q$ and of $x^2q(-dx)$ for $d>0$ gives
\[
 1\ge b_0^2q_-(-ab_0)
     +y_1^2v_1\big(a^2v_1+b_0^2q_-(-y_1)\big)>1.
\]
In the mixed term first decrease $y$ in $y^2q(-by)$ to $y_1$, then use $b\le1$ in $q(-by_1)$. The last strict inequality holds at $a=A_0$ by substitution, and the derivative of the lower bound is at least $2A_0y_1^2v_1^2-(5/6)k b_0^3>0$.

We now use the terms discarded above. For every remaining label $z$ after removing $a,y,-b$ one has
\[
 q(yz)\ge \frac{q(y^2)}{q(ay)}q(az).
\]
For $z<0$ this follows from monotonicity of $q$. For $0<z\le y$, the logarithmic derivative of $q(yz)/q(az)$ multiplied by $z$ is $\eta(yz)-\eta(az)\le0$ by \eqref{logq}. The remaining sum in the $a$ row is $1-b^2q(-ab)-Ry^2q(ay)$. Use the comparison for each term in the $y$ row and move the term $-Ry^2q(y^2)$ to the left to obtain
\[
 Rg(y^2)\ge a^2q(ay)+b^2q(-by)
       +(1-b^2q(-ab))q(y^2)/q(ay).
\]
Since $b^2q(-ab)\le q(-A_0)<0.373$ and $b\le1$, division gives
\begin{equation}\label{Rlower}
 \frac{R}{b^2}\ge
 \frac{a^2q(ay)+q(-y)+0.627\,q(y^2)/q(ay)}{g(y^2)} .
\end{equation}
The derivative of the right side in $a$ exceeds $0.8$. Indeed the coefficient of $\partial_a q(ay)$ in the numerator is at least $A_0^2-0.627/k>0$ since $q(y^2)\le q(ay)$. The remaining contribution is at least $2A_0 k/g(y_1^2)>0.8$.

At $a=A_0$ the numerator is bounded below by
\[
 Y(y)=A_0^2q_2(A_0y)+q_2(-y)+0.627\,q_2(y^2)/q_2(A_0y).
\]
First decrease $q(y^2)$ to $q_2(y^2)$. Then decrease $q(A_0y)$ in both places at once, using the same positive derivative bound. Indeed $q_2(y^2)\le q_2(A_0y)$ and $q_2(A_0y)\ge k$, because the derivative of $q_2$ has positive numerator $45(2z^2-8z+9)$.

Write $Y=N_Y/D_Y$ in lowest terms with integer coefficients, no common integer factor and $D_Y(0)>0$. On $[0,y_1]$ formula \eqref{bern} gives
\[
\begin{array}{lccc}
 \text{Polynomial}& N&\text{minimizing index}&\min B_j>\\ \hline
 D_Y &9&9&10^{11}\\
 N_Y^3(1-y^2)^2-1.673^3D_Y^3&28&28&10^{33}
\end{array}
\]
Thus $Y/g(y^2)>1.673$, by comparing cubes. Combining this with the derivative estimate in \eqref{Rlower} proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{short}]
In the remaining case $b>b_0$ with only one negative summand, Lemma~\ref{ratio} implies
\[
 N\le\frac{0.82(a+1)b^3}{R}
 <\frac{0.82(a+1)}{1.673+0.8(a-A_0)}<B_a .
\]
The last inequality follows by expanding the quadratic $B_a(1.673+0.8(a-A_0))-0.82(a+1)$ in powers of $a-A_0$. Its constant term is $0.0013826$ and both higher coefficients are positive. Together with the preceding estimates this gives $N<B_a$ throughout $I_R$. We proved $\mathcal Y+N>B_a$, so $\mathcal Y>0$. The four differentiations in \eqref{transformed} then allow at most four zeros of $E_R$ on $I_R$, including zero. At most three distinct interior values remain.
\end{proof}

\section{The interior values when both extremes exceed one in modulus}\label{app:long}

It remains to treat $a\ge b>1$. Both extremes are now singletons by \eqref{pair} and have mass one by Lemma~\ref{ends}. The interval $I_R$ and the function $E_R$ are as in Appendix~\ref{app:short}. Our purpose is to obtain a gap between the interior moduli and those of the two extremes. This gap will make the factors in \eqref{opkernel} have a common sign after two applications of the operator.

\begin{lemma}\label{gap}
Under the hypotheses of Lemma~\ref{ends}, if $a\ge b>1$, every interior value has modulus less than $y_0=0.483$.
\end{lemma}
\begin{proof}
Take an interior label of greatest modulus and reverse all signs, if necessary, so that its coordinate is $y>0$. Denote the extreme on its side by $P$ and the other by $-Q$. We have $P,Q\ge1$. Suppose $y\ge y_0$. Then $Py<0.65$ by \eqref{pair}, so $P<1.35$ and $y<0.65$. Put
\[
 U=q(Py),\quad V=q(-Qy),\quad D=P^2U+Q^2V,\qquad
 A=1-Q^2q(-PQ),\quad B=1-P^2q(-PQ).
\]
Sum over the remaining interior labels, writing $z$ for their coordinates and $w_z=Rz^2$. The three rows of \eqref{E} at $P,-Q,y$ are
\begin{align*}
 A&=R y^2 U+\sum_z w_zq(Pz),\\
 B&=R y^2 V+\sum_z w_zq(-Qz),\\
 R&=D+\sum_z w_zq(yz).
\end{align*}
To eliminate the terms containing the chosen label $y$, set
\[
 \lambda_*=0.45 P^{-1/2}Q^{-3/2}(y_0/y)^2,\qquad
 H=y^2(U-\lambda_*V).
\]
Subtract $\lambda_*$ times the second row from the first, and substitute the third for $R$ in the term $RH$. This yields
\begin{equation}\label{gapG}
 G(P,Q,y):=HD-A+\lambda_*B
 =-\sum_z w_z\big[q(Pz)-\lambda_*q(-Qz)+Hq(yz)\big].
\end{equation}
We show that the right side is nonpositive while the left side is strictly positive. The powers of $P,Q,y$ in $\lambda_*$ are chosen to compensate for the possible growth of $q(-Qz)$ when $z<0$.

\smallskip\noindent\emph{The contribution of every remaining label.}
By \eqref{logq} and \eqref{boundsq} we have
\begin{gather}
 -\tfrac12<\eta(u)<\tfrac32\quad(-0.65\le u\le0.65),
 \qquad \eta(y_0)>0.6,\qquad q(-0.65)>0.43,\notag\\
 1.143<q(y_0)<1.144,\qquad 0.478<q(-y_0)<0.479,\notag\\
 q(-y_0^2)>0.55,\qquad 0.37<q(-1)<0.371 .\label{numeric}
\end{gather}
For the bounds on $\eta$ use its monotonicity and evaluate $1+\eta(u)=ku/((1-u)(1-(1-u)^k))$ at $-0.65,0.65,y_0$ by cubing. For the other bounds use the comparison after \eqref{rational}. In particular $H\ge y^2(q(y_0)-0.45q(-y_0))>0.216$.

For $z\ge0$ the bracket in \eqref{gapG} is positive by monotonicity and $\lambda_*<1$. For $z=-v<0$ we have $v\le y$, $Pv<0.65$ and $Qv<0.65$, the last bound by \eqref{pair} on the negative side. Integrating $\dd\log q(\pm x)/\dd\log x=\eta(\pm x)$ gives
\begin{align*}
 q(-Pv)&\ge q(-y_0)P^{-1/2}(y_0/y)^{1/2},\\
 q(Qv)&\le q(y_0)Q^{3/2}(y/y_0)^{3/2},\\
 q(-yv)&\ge q(-y_0^2)(y_0/y).
\end{align*}
For instance, if $Pv\ge y_0$, integrate the lower bound $-1/2$ from $y_0$ to $Pv$ and use $v\le y$. If $Pv<y_0$ use monotonicity directly. The other two inequalities follow by integrating the upper bound $3/2$ from $y_0$ to $Qv$ and the lower bound $-1/2$ from $y_0^2$ to $yv$, again using monotonicity below the starting point. On dividing the bracket by $P^{-1/2}(y_0/y)^{1/2}$ the negative term is bounded below by $-0.45q(y_0)$. For the last term use $y\ge y_0$ and $P\ge1$. The resulting lower bound for the bracket after division is
\[
 q(-y_0)-0.45q(y_0)
   +y_0^2\big(q(y_0)-0.45q(-y_0)\big)q(-y_0^2)>0
\]
by \eqref{numeric}. Therefore $G(P,Q,y)\le0$.

\smallskip\noindent\emph{Monotonicity in the opposite extreme.}
Fix $P,y$ and vary $Q$ from $1$ to its given value. Write $\gamma=-\eta(-PQ)$. We use $0<\gamma<1$, valid on the entire negative half-line by \eqref{logq}. Thus no upper bound on $PQ$ is needed. Both $H$ and $Q^2V$ increase with $Q$, and $Q\partial_QD=(2+\eta(-Qy))Q^2V\ge Q^2V$. The derivative of $-A+\lambda_*B$ multiplied by $Q$ is
\[
 -\tfrac32\lambda_*+
 \big((2-\gamma)Q^2+(3/2+\gamma)\lambda_*P^2\big)q(-PQ).
\]
Since $Q^2V\ge q(-y)>0.43$, it follows that
\[
 \frac{Q\partial_QG}{\lambda_*}>
 \frac{0.216\cdot0.43}{0.45}-1.5+
 (Q^2/\lambda_*+1.5P^2)q(-PQ).
\]
The last term is bounded below by
\[
 \frac{Q^{5/2}\sqrt P/0.45+1.5P^2/Q}{1.5+1.25P}
 \ge \frac{1/0.45+1.5}{2.75}.
\]
For the first bound use \eqref{boundsq} and $1.5+1.25PQ\le Q(1.5+1.25P)$. For the second, the numerator increases with $Q$ because $2.5/0.45>1.5(1.35)^2$. Set $Q=1$ and replace $\sqrt P$ by one. The remaining quotient increases for $P\ge1$, since its derivative has numerator $4.5P+1.875P^2-1.25/0.45>0$. The resulting lower bound for $Q\partial_QG/\lambda_*$ is $7417/123750>0$.

\smallskip\noindent\emph{Monotonicity on the same side.}
Set $Q=1$ and vary $P$ from $1$ to its given value. Now $\eta(Py)>0.6$, so $P\partial_P H\ge0.6y^2 U$ and $P\partial_P D\ge2.6P^2U$. With $\gamma=-\eta(-P)$ we obtain
\[
 P\partial_P(-A+\lambda_*B)=
   -\gamma q(-P)-\lambda_*/2-(1.5-\gamma)\lambda_*P^2q(-P).
\]
Use $D>1.14+0.43$, $y^2>0.233$ and $q(-P)\le q(-1)<0.371$. Then
\begin{align*}
 P\partial_PG(P,1,y)
 &>P^2(0.216\cdot2.6\cdot1.14-1.5\cdot0.45\cdot0.371)\\
 &\quad+0.6\cdot0.233\cdot1.14\cdot1.57-0.371-0.225
 \ \ge\ \frac{550163}{12500000}>0 .
\end{align*}

It remains to evaluate $G(1,1,y)$. Here $D=q(y)+q(-y)$ increases with $y>0$ because $q'$ increases. Put $v=(y/y_0)^2\ge1$. Then $D>1.621$, $H>0.216v$ and $A=B=1-q(-1)<0.63$, so
\[
 G(1,1,y)>0.216\cdot1.621v-0.63(1-0.45/v)
          \ge\frac{909}{250000}>0 .
\]
The middle expression increases for $v\ge1$, as seen by differentiation. We have proved $G(P,Q,y)>0$, contradicting \eqref{gapG}.
\end{proof}

\begin{proposition}\label{long}
Under the hypotheses of Lemma~\ref{ends}, if $a\ge b>1$, there are at most four distinct interior values.
\end{proposition}
\begin{proof}
For $0<C\le1$ constant, $Z(t)=(1-\sqrt C\,t)^{-\nu}$ is positive on $I_R$ and satisfies $\LL_{\nu,C}Z=0$ by \eqref{opkernel}. Expansion of the right side gives the factorization
\[
 \LL_{\nu,C} f=\frac{(1-Ct^2)^{-\nu}}{Z}
     \left((1-Ct^2)^{\nu+1}Z^2(f/Z)'\right)' .
\]
Thus this operator loses at most two zeros on $I_R$. Apply $\LL_{k,1}$ to $E_R$ and differentiate once. The self term satisfies $\LL_{k,1}(tg(t^2))=-4tg(t^2)/9$, by \eqref{op}. Using \eqref{opkernel} with $p_0=k+3=11/3$ and $T=(tg(t^2))'$, we get
\[
 \mathcal K(t):=\frac{(\LL_{k,1}E_R)'}{k(k+1)(k+2)}
    =\sum_\ell\frac{w_\ell(\delta_\ell^2-1)}{(1-t\delta_\ell)^{p_0}}
      +\frac{3R}{20}T(t).
\]
Apply \eqref{opkernel} again with $C=18/77$. This gives
\[
 \frac{\LL_{p_0,C}\mathcal K}{p_0(p_0+1)}
 =\sum_\ell
 \frac{w_\ell(\delta_\ell^2-1)(\delta_\ell^2-C)}
      {(1-t\delta_\ell)^{17/3}}
 +\frac{3R}{20p_0(p_0+1)}\LL_{p_0,C}T .
\]
For the last term use $T'/T=2t/(3+t^2)+2(k+1)t/(1-t^2)$ and $T''/T=(T'/T)'+(T'/T)^2$ in \eqref{op}. It follows that
\[
 \frac{\LL_{p_0,C}T}{T}=
 \frac{20t^2(1629+322t^2-63t^4)}
 {693(1-t^2)^2(t^2+3)}\ge0 .
\]
By Lemma~\ref{gap}, the square of each interior value is less than $0.483^2<18/77$, whereas both extreme values have square greater than one. Thus every summand indexed by a label is positive. The remaining term is nonnegative and vanishes at $t=0$. The transformed function is therefore strictly positive throughout. The two second-order operators and the single derivative lose at most five zeros altogether. Since zero is already a root of $E_R$, there can be at most four distinct interior values.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{realbound}]
If $a\le A_0$, Proposition~\ref{small} gives at most two values per mass. With one active mass there are exactly two since both signs occur. If $a>A_0$, Lemma~\ref{ends} requires two masses and confines the light coordinates to the two extremes. Proposition~\ref{short} bounds the total by five when $b\le1$, and Proposition~\ref{long} bounds it by six when $b>1$. Equality at six requires $a\ge b>1$. Both extremes are then singletons by \eqref{pair}, and the four remaining values belong to the heavy mass.
\end{proof}

\section{Finite-point kernel estimates}\label{app:kernel}

We prove the estimates from Section~\ref{nc:kernel-package} and the pole exclusion used in Corollary~\ref{nc:ordered-finite}. Except where explicitly stated, the masses may be arbitrary positive numbers. We keep the normalization of the masses fixed in each argument.

\subsection{Quadratic estimates for the kernels}

For $a>0$ write $B_a(x)=e^{-a|x|}$. We use the bilinear form $\EE_H(\nu,\eta)$ of Section~\ref{nc:kernel-package}. In this subsection $\nu,\eta$ are real signed measures of finite support. Recall
\[
 d=\frac23,\qquad \xi=\sqrt d,\qquad
 L=\frac{13}{12}B_1-\frac34B_d,
 \qquad
 F_\nu(x)=\int\frac{B_{\xi}(x-y)}{2\xi}\,\dd\nu(y).
\]

\begin{lemma}\label{app:kernel-quadratic}
For every such $\nu$,
\[
 \EE_G(\nu)\ge0,\qquad K(x)\ge L(x)\ge-\frac9{169},
\]
and
\begin{equation}\label{app:kernel-sobolev}
 \EE_K(\nu)\ge\frac{24}{25}\int_{\R}(F_\nu')^2\,\dd x,
 \qquad
 \EE_L(\nu)\ge\frac{28}{25}\int_{\R}
       \left((F_\nu')^2-\frac{F_\nu^2}{30}\right)\,\dd x.
\end{equation}
\end{lemma}

\begin{proof}
We give the integral identities used in the comparison. For an integrable function $h$ put $\widehat h(t)=\int_{\R} e^{itx}h(x)\,\dd x$. Integration on the two half-lines gives $\widehat B_a(t)=2a/(a^2+t^2)$. In particular
\[
 B_a(x)=\frac1{2\pi}\int_{\R}
              \frac{2a}{a^2+t^2}e^{-itx}\,\dd t.
\]
Here Fourier inversion applies since $B_a$ and its transform are integrable and $B_a$ is continuous.

For $\widehat\nu(t)=\int e^{itx}\,\dd\nu(x)$ we claim
\begin{equation}\label{app:kernel-transform}
\begin{aligned}
 \EE_{B_a}(\nu)&=\frac1{2\pi}\int_{\R}
       \frac{2a}{a^2+t^2}|\widehat\nu(t)|^2\,\dd t,\\
 \int_{\R}(F_\nu^{(j)})^2\,\dd x
 &=\frac1{2\pi}\int_{\R}
       \frac{t^{2j}|\widehat\nu(t)|^2}{(d+t^2)^2}\,\dd t
 \qquad(j=0,1).
\end{aligned}
\end{equation}
The first identity follows by summing the inversion formula over pairs of atoms. For the second, let $P=B_{\xi}/(2\xi)$ with $\xi=\sqrt d$. For $x\ge0$, integrating over the three intervals separated by $-x$ and $0$ gives
\[
 C(x)=\int_{\R}P(y)P(y+x)\,\dd y
 =\frac{(1+\xi|x|)e^{-\xi|x|}}{4\xi^3}
 =-\frac{\partial P(x)}{\partial d}.
\]
Evenness extends this identity to all $x$. Since $P''=dP$ away from zero and $P'$ has jump $-1$ there, integration by parts gives $\int_{\R}P'(y)P'(y+x)\,\dd y=P(x)-dC(x)$. In the inverse integral for $P$ the density is $(d+t^2)^{-1}$. Differentiation in $d$ is justified by the integrable bound $(d/2+t^2)^{-2}$ in a neighborhood of $d$. The densities for $C$ and $P-dC$ are therefore $(d+t^2)^{-2}$ and $t^2(d+t^2)^{-2}$. Expanding the squares of the finite sums of translates yields the claimed formulas. Derivatives at the atoms do not affect any of the integrals.

\smallskip\noindent\textit{The opposite-sign kernel.}
Let $\beta=1/3$ and choose $c>0$ by $c^{-1}=\int_0^\infty v^{\beta-1}(1+v)^{-1}\,\dd v$. A change of variable gives
\[
 s^\beta=c\int_0^\infty v^{\beta-1}\frac{s}{v+s}\,\dd v
 \qquad(s>0).
\]
Apply this identity to $s=1+e^x$ and $s=1$, subtract, divide by $e^x$, and set $v=e^a-1$. With
\[
 h(a)=e^{-da}(1-e^{-a})^\beta,\qquad
 l(x)=(1+e^x)^{-1},
\]
we obtain
\[
 F_-(e^x)=c\int_0^\infty h(a)l(x-a)\,\dd a.
\]
The identity
\[
 l(x-a)+l(-x-a)=1+\int_{-a}^a(-l')(x-v)\,\dd v
\]
shows that $G$ is a positive constant plus $c(-l')*H/2$, where $H(v)=\int_{|v|}^\infty h(a)\,\dd a$. Here $(f*h)(x)=\int_{\R}f(x-v)h(v)\,\dd v$. The binomial expansion
\[
 (1-z)^\beta=1-\sum_{j\ge1}c_jz^j,
 \quad c_1=\frac13,\quad
 c_{j+1}=c_j\frac{j-1/3}{j+1}>0
\]
is obtained by solving $(1-z)y'=-\beta y$ with $y(0)=1$. Each finite partial sum of $\sum c_j$ is at most one by taking $z\uparrow1$ in the corresponding inequality. The full sum is at least $1-(1-z)^\beta$ for every $0<z<1$, so $\sum_jc_j=1$. Direct integration now yields
\[
 H=\sum_{j\ge1}c_j
       \left(\frac{B_d}{d}-\frac{B_{d+j}}{d+j}\right).
\]
Each difference has a nonnegative Fourier density by \eqref{app:kernel-transform}. Also
\[
 -l'(x)=\int_{\R}\varphi(v)\varphi(v+x)\,\dd v,
 \qquad \varphi(v)=e^v e^{-e^v},
\]
as follows by setting $u=e^v$. Its Fourier transform therefore multiplies the nonnegative density by $|\widehat\varphi(t)|^2$. Indeed, inserting the inverse integral for each difference in the convolution gives the factor $\int\!\int e^{itx}\varphi(v)\varphi(v+x)\,\dd v\,\dd x =|\widehat\varphi(t)|^2$. These integrals converge absolutely since $\int\varphi=1$ and the densities of the differences are bounded by $2/(d^2+t^2)$. The same bound and $\sum_jc_j=1$ justify summation inside the integral. The constant part of $G$ contributes a positive constant times $\nu(\R)^2$, the atom at zero frequency. Thus $\EE_G(\nu)\ge0$. For $\nu_+-\nu_-$ this constant contribution vanishes by balance.

\smallskip\noindent\textit{The pointwise comparison.}
For $z=e^{-|x|}$ the real cube roots in the definitions give
\[
 K(x)=\frac{2-(1-z)^{1/3}-(1+z)^{1/3}}{2z}+z
 -\frac{z^{2/3}}2\left(\frac{(1-z)^{1/3}}2+(1+z)^{1/3}\right).
\]
The expansion in the coefficients $c_j$ yields
\begin{equation}\label{app:K-series}
 K=B_1-\frac34B_d-\frac1{12}B_{1+d}
 +\sum_{j\ge1}\left(c_{2j}B_{2j-1}
 +\frac34c_{2j}B_{2j+d}-\frac14c_{2j+1}B_{2j+1+d}\right).
\end{equation}
First use $c_4B_3\ge c_3B_{3+d}/4$, since $c_4=10/243$ and $c_3=5/81$. This leaves both $c_2B_1$ and $3c_2B_{2+d}/4$ with $c_2=1/9$. For each $j\ge2$ pair the last two terms in the parenthesis, whose sum is nonnegative. Dropping the unused positive terms and putting $y=z^{1/3}$ gives
\[
 K-L\ge\frac z{36}(1-3y^2+3y^5)\ge0.
\]
The last factor has its only interior minimum at $y^3=2/5$, where it equals $1-(9/5)(2/5)^{2/3}>0$. Moreover, $L(x)=13y^3/12-3y^2/4$. Its minimum on $[0,1]$ occurs at $y=6/13$ and is $-9/169$.

\smallskip\noindent\textit{The quadratic comparisons.}
The substitution $s=e^x$ gives
\[
 -\int_{\R}K(x)\,\dd x
 =\int_0^\infty\frac{(1+s)^{1/3}+b(s)-2}{s^2}\,\dd s,
 \quad
 b(s)=\begin{cases}(1-s)^{1/3},&s\le1,\\
 (s-1)^{1/3}/2,&s>1.
 \end{cases}
\]
Integrating by parts on $(0,1)$ and $(1,\infty)$, the boundary terms at $1$ cancel. The remaining three derivative integrals, after the substitutions $v=(1+s)^{1/3}$, $(1-s)^{1/3}$, and $(s-1)^{1/3}$, respectively, sum to
\[
 \operatorname{pv}\int_0^\infty\frac{\dd v}{v^3-1}
 +\frac12\int_0^\infty\frac{\dd v}{v^3+1}
 =-\int_0^1\frac{\dd v}{1+v+v^2}
 +\frac12\int_0^1\frac{\dd v}{1-v+v^2}=0.
\]
For the first equality, invert $v$ above one. For the last, reflect the second integral about $1/2$ and set $u=v/(1-v)$ on the lower half. The principal value omits equal intervals on either side of $v=1$. Cutting off the original $s$-integral at $s=\epsilon$ gives the same limit, since the omitted lengths are $\epsilon/3+O(\epsilon^2)$ on both sides and their ratio tends to one. The original numerator is $O(s^2)$ at zero. The principal value arises only after separation of the derivative terms. Thus $\int_{\R}K=0$.

For $a\ge d$, the Fourier density of $Q_a=B_a-(d/a)B_d$ is
\[
 2\frac{a^2-d^2}{a}
       \frac{t^2}{(a^2+t^2)(d^2+t^2)},
\]
which is nonnegative. In \eqref{app:K-series} we may replace each $B_a$ by $Q_a$, since $\int K=0$. The replacements are legitimate term by term, since the coefficients are absolutely summable and $\int B_a=2/a\le2/d$ for $a\ge d$. We now pair terms by their Fourier densities independently of the pointwise comparison. For $a\ge2+d$, the ratio of the factors $(a^2-d^2)/a$ at $a+1$ and $a$ is less than two. This makes the last two terms in each parenthesis of \eqref{app:K-series} have nonnegative combined density. The ratio from $a=1$ to $a=1+d$ is $63/25$. Consequently
\[
 \EE_K(\nu)\ge\left(\frac{10}{9}-\frac{63}{300}\right)
       \EE_{Q_1}(\nu)\ge\frac9{10}\EE_{Q_1}(\nu).
\]
For $v=t^2\ge0$,
\[
 \frac{24}{25}\le
 \frac{(v+d)^2}{(v+1)(v+d^2)}\le1,
\]
since $25(v+d)^2-24(v+1)(v+d^2)=(v-d)^2$ and $(v+1)(v+d^2)-(v+d)^2=v(1-d)^2$. The Fourier densities of $9Q_1/10$ and $L$ have common denominator $(v+1)(v+d^2)$ and numerators $v$ and $7v/6-1/27$, respectively. Applying the lower ratio to the positive term and the upper ratio to the negative term proves \eqref{app:kernel-sobolev}. The constant comparison is $1/27<28/(25\cdot30)$.
\end{proof}

\subsection{The effect of distant support points}\label{app:support}

\begin{lemma}\label{app:kernel-tail}
Let $\nu$ be a nonnegative even measure of finite support and let $H>0$. If there are at most $j$ support points in $(H,\infty)$, then, for $j=0,1,3$,
\begin{equation}\label{app:tail-energy}
 \int_H^\infty\left((F_\nu')^2-\frac{F_\nu^2}{30}\right)\dd x
 \ge p_j \xi F_\nu(H)^2,\qquad
 (p_0,p_1,p_3)=\left(\frac{19}{40},\frac{67}{200},\frac{21}{100}\right).
\end{equation}
In particular,
\begin{equation}\label{app:kernel-tail-coercivity}
 \int_H^\infty (F_\nu')^2\,\dd x\ge\eta \xi F_\nu(H)^2,\qquad
 \eta=\begin{cases}1/2& (j=0),\\1/3&(j=1),\\21/100&(j=3).\end{cases}
\end{equation}
\end{lemma}
\begin{proof}
Write $H_0=H$ and set $w(s)=F_\nu(H_0+s/\xi)$. The integral in \eqref{app:tail-energy} is $\xi \int_0^\infty((w')^2-w^2/20)\,ds$. On an interval without support points, $w''=w$, and after the last support point $w$ decays exponentially. A tail with initial value $u$ and no further support points contributes exactly $19u^2/40$ to the integral divided by $\xi$.

For a gap of length $s>0$ whose endpoint values are $u,v$, the solution is
\[
 w(\zeta)=\frac{u\sinh(s-\zeta)+v\sinh\zeta}{\sinh s},
 \qquad 0\le\zeta\le s.
\]
Direct integration gives the contribution $A(u^2+v^2)-2Cuv$, where
\[
 a_0=\frac{19}{20},\quad b_0=\frac{21}{20},\qquad
 A=\frac{a_0\sinh s\cosh s+b_0s}{2\sinh^2s},\qquad
 C=\frac{a_0\sinh s+b_0s\cosh s}{2\sinh^2s}.
\]
If the integral to the right has lower bound $pv^2$, completing the square propagates the bound to $qu^2$ provided $(A-q)(A+p)-C^2\ge0$. After multiplication by $4\sinh^2s$, this is equivalent to
\begin{equation}\label{nc:25}
 (a_0^2-4pq)\sinh^2s+
 2(p-q)(a_0\sinh s\cosh s+b_0s)-b_0^2s^2\ge0.
\end{equation}
The following three rational choices verify the required transfers. The final column gives a lower bound for the left side of \eqref{nc:25}, divided by $s$.
\[
\begin{array}{c|c|c|c}
p&q&s_0&\text{lower bound}\\ \hline
19/40&67/200&1&
0.177s^2-0.370s+0.228\\
67/200&13/50&4/5&
0.095s^2-0.105s+0.055\\
13/50&21/100&2/3&
0.063s^2-0.070s+0.041
\end{array}
\]
For these rows, $a_0^2-4pq>0$ and $p>q$. Use $\sinh^2s\ge s^2+s^4/3+2s^6/45$ and $\sinh s\cosh s\ge s+2s^3/3+2s^5/15$, which follow by grouping positive terms in their power series. After division by $s$, keep the terms of degree at most two and bound each positive term of degree three through five below by its tangent at $s_0$. The three resulting quadratics have positive leading coefficients and negative discriminants. Propagating the last tail bound left across at most three gaps proves \eqref{app:tail-energy}. One gap gives the coefficient $67/200$ and no gap gives $19/40$. At an endpoint carrying an atom we use the values of the continuous function $w$ on the two adjacent intervals. Its derivative need not agree on those intervals. An atom at $H$ adds no gap. For two gaps the bound $13/50$ also implies the weaker three-gap bound $21/100$.

Dropping the negative term gives \eqref{app:kernel-tail-coercivity} for $j=1,3$. For $j=0$, integrate the square of the derivative of $F_\nu(H)e^{-\xi (x-H)}$ directly.
\end{proof}

\begin{lemma}\label{app:kernel-window}
Under the hypotheses of Lemma~\ref{app:kernel-tail}, suppose that $(H,j)$ is one of $(5,0),(4,1),(3,3)$. Then
\begin{equation}\label{app:kernel-tail-bound}
 \EE_L(\nu)\ge\frac18
       \left(\int_{\R}e^{-7|x|/3}\,\dd\nu(x)\right)^2.
\end{equation}
\end{lemma}

\begin{proof}
Set $\theta=1/\sqrt{30}$, $a=1/28$, $\lambda=7/3$ and put
\[
 Y(x)=\cos(\theta x)-\frac a\theta\sin(\theta x)
 \qquad (0\le x\le H).
\]
On this interval $Y'<0$. For $z=H^2/30<1$, the alternating series for $\sin(\sqrt z)/\sqrt z$ and $\cos(\sqrt z)$ give the upper bounds $1-z/6+z^2/120$ and $1-z/2+z^2/24$. Subtracting $z^3/720$ from the latter gives a lower bound for the cosine. Substitution yields
\[
\begin{array}{cccc}
 (H,j)&Y(H)&-Y'(H)&p_j\\ \hline
 (5,0)&>0.45&<0.17&19/40\\
 (4,1)&>0.614&<0.149&67/200\\
 (3,3)&>0.75&<0.126&21/100
\end{array}
\]
Thus $Y$ is positive and $-Y'(H)/Y(H)<p_j\xi$ in each case, since $\xi>0.816$. Define $v=F_\nu'-(Y'/Y)F_\nu$. Since $Y''=-\theta^2Y$, expanding and integrating the mixed term gives
\[
 \int_0^H\big((F_\nu')^2-\theta^2F_\nu^2\big)\,\dd x
 =aF_\nu(0)^2+\int_0^Hv^2\,\dd x
       +\frac{Y'(H)}{Y(H)}F_\nu(H)^2.
\]
By \eqref{app:tail-energy}, the integral over $[H,\infty)$ offsets the last term. Thus evenness and \eqref{app:kernel-sobolev} give
\[
 \EE_L(\nu)\ge\frac{56}{25}
   \left(aF_\nu(0)^2+\int_0^H v^2\,\dd x\right).
\]

Let $M_\nu=\int e^{-\lambda|x|}\,\dd\nu(x)$. Integration by parts gives the following identity. Between atoms $F_\nu''=dF_\nu$, and the right derivative minus the left derivative at an atom equals the negative of its mass. Multiplication by $e^{-\lambda|x|}$ and two integrations by parts on the complementary intervals therefore give
\[
 M_\nu=2\lambda F_\nu(0)
       -2(\lambda^2-d)\int_0^\infty e^{-\lambda x}F_\nu(x)\,\dd x.
\]
Since $F_\nu\ge0$, retaining the integral only up to $H$ gives an upper bound. On $[0,H]$,
\[
 F_\nu(x)=Y(x)F_\nu(0)
       +\int_0^x\frac{Y(x)}{Y(t)}v(t)\,\dd t,
 \qquad 0\le x\le H.
\]
Here $Y(x)/Y(t)\le1$ for $0\le t\le x\le H$ and $Y(x)\ge1-ax-\theta^2x^2/2$ on $[0,H]$. The coefficient of $F_\nu(0)$ in the resulting upper bound for $M_\nu$ is at most
\[
 \frac{2d}{\lambda}+2(\lambda^2-d)
       \left(\frac a{\lambda^2}+\frac{\theta^2}{\lambda^3}
                   +\frac{e^{-H\lambda}}{\lambda}\right)<\frac23.
\]
Indeed, extend the integrals of $xe^{-\lambda x}$ and $x^2e^{-\lambda x}$ to infinity, and use $e^{H\lambda}\ge e^7>1000$. The last bound follows by retaining terms through degree $15$ in the exponential series. Interchanging the two elementary integrations on $0\le t\le x\le H$ now gives
\[
 0\le M_\nu\le\frac23F_\nu(0)
       +\frac{2(\lambda^2-d)}{\lambda}
          \int_0^He^{-\lambda t}|v(t)|\,\dd t.
\]
Cauchy's inequality yields
\[
 M_\nu^2\le
 \left(\frac4{9a}+\frac{2(\lambda^2-d)^2}{\lambda^3}\right)
       \left(aF_\nu(0)^2+\int_0^Hv^2\,\dd t\right),
\]
where we used $\int_0^H e^{-2\lambda t}\,\dd t<1/(2\lambda)$. The first factor is less than $16\cdot28/25$. The lower bound for $\EE_L$ above now proves \eqref{app:kernel-tail-bound}.
\end{proof}

\subsection{Limiting groups and the potential excess}

We prove the finite-point estimates in \eqref{nc:19}--\eqref{nc:21} and the diagonal bound \eqref{nc:26}. At a pole of $\mu$ with finite Gale limits, use the groups and weights of Section~\ref{sec:reciprocal-limits}, with $t_i=|a_i|$ and $\sigma_i=\operatorname{sgn}(a_i)$. In particular the two sign totals are equal, and \eqref{nc:18} gives for every nonunit group $C$
\begin{equation}\label{app:reciprocal-group}
 N_C=t_C^2M_C,\qquad b_C=2t_CM_C=2\sqrt{M_CN_C}.
\end{equation}
Write $E_C=\sum_{i<j,\ i,j\in C}m_im_j(\operatorname{Re}u_{ij}^0-1)$, so that $p_C=-E_C/b_C^2$.

For distinct labels, the cube-root bound of Section~\ref{nc:kernel-package} gives, with $z=t_it_j$,
\[
 m_im_j(\operatorname{Re}u_{ij}^0-1)
 \le w_iw_j\begin{cases}F_+(z)&(\sigma_i=\sigma_j),\\
                         F_-(z)&(\sigma_i\ne\sigma_j).\end{cases}
\]
By \eqref{app:reciprocal-group} the two atoms of each nonunit group have equal weight. Apply the reflections of Section~\ref{nc:kernel-package} to the even measures $\nu_\sigma$. To account for individual diagonals, put
\[
 D_0(t)=\max\{0,-F_+(t^2)\}.
\]
Adding the diagonal terms and then removing them gives
\begin{equation}\label{app:diagonal-potential}
 0<2(U_0-W)\le
 -\EE_K(\nu_+)-\EE_K(\nu_-)
 -\EE_G(\nu_+-\nu_-)+\sum_iw_i^2D_0(t_i).
\end{equation}
Indeed, the diagonal term for label $i$ is $w_i^2F_+(t_i^2)$. Removing it increases the upper bound by at most $w_i^2D_0(t_i)$. Keeping $2E_C$ exact instead, as derived in Section~\ref{nc:kernel-package}, gives the group estimate
\begin{equation}\label{app:group-potential}
 0<2(U_0-W)\le-\EE_G(\nu_+-\nu_-)
                         -\mathcal P_+-\mathcal P_-,
\end{equation}
which proves \eqref{nc:19} since $\EE_G(\nu_+-\nu_-)\ge0$ by Lemma~\ref{app:kernel-quadratic}.

For a nonunit group, the pairs between its reciprocal magnitude parts have product one and contribute $-M_CN_C=-b_C^2/4$ to $E_C$. Within the larger magnitude part, $F_+(z)\le1/54$ for $z>1$. To see this, put $y=(z-1)^{1/3}$. The inequality is equivalent to $y^3-27y+55\ge0$, and $y^3-27y+55=(y-3)^2(y+6)+1>0$. The total weight of distinct pairs in that part is at most $b_C^2/8$. The smaller magnitude part has nonpositive contribution. Hence
\[
 p_C\ge\frac14-\frac1{8\cdot54}=\frac{107}{432}.
\]
Write $W_C=\sum_{i<j,\ i,j\in C}m_im_j$. For a unit group, every internal product is one and $u_{ij}^0=0$, so $p_C=W_C/b_C^2$.

Positivity of $\EE_G$ applied to $\mathbf d_0-\mathbf d_x$ gives $G(x)\le G(0)=\rho$. Therefore $G_{x_Cx_C}\le\rho$, and for every nonunit group
\[
 d_C=2p_C-G_{x_Cx_C}
 \ge\frac{107}{216}-\rho>0.235.
\]

For a unit group define the bound
\begin{equation}\label{app:unit-condition}
 \frac{W_C}{b_C^2}\ge\frac{15}{64}.
\end{equation}
If the unit group satisfies \eqref{app:unit-condition}, then $d_C\ge15/32-\rho>5/24$.

The pointwise comparison in Lemma~\ref{app:kernel-quadratic} and the definition of $B$ give $B(x,y)\le K_{xy}$. Also
\[
 B(x,x)=\frac{L(0)+L(2x)}2-\frac18e^{-14x/3}\le\frac5{24}.
\]
For completeness, the derivative of $B(x,x)$ multiplied by $e^{2x}$ is $-13/12+e^{2x/3}/2+(7/12)e^{-8x/3}$. This function is strictly convex, vanishes at zero with negative derivative there, and tends to infinity. Thus $B(x,x)$ decreases and then increases, and its maximum is the larger of its endpoint values $5/24$ and $1/6$. It follows that a nonunit group has $d_C-B(x_C,x_C)>0.027$, while a unit group satisfying \eqref{app:unit-condition} has $d_C-B(0,0)>0$.

Here are two consequences needed for the group comparisons. Writing $t=e^x$, we have
\begin{equation}\label{app:B-special}
 \begin{aligned}
 1\le t\le2&\ \Longrightarrow\ L(x)>0.06,\\
 t\ge\sqrt2&\ \Longrightarrow\ B(x,x)<0.18,\qquad
 t\ge2\ \Longrightarrow\ B(x,x)<1/6.
 \end{aligned}
\end{equation}
Indeed $L$ decreases up to $\log 2$. For $y=2^{-1/3}$ we have $0.793<y<0.794$ and $L(\log 2)=13/24-3y^2/4$. The bound at $\log\sqrt2$ follows by evaluating $1/6+L(\log 2)/2-y/32$, and $L(\log4)<0$ gives the bound at $\log2$ for $B$. The description of the derivative above extends both bounds to the respective half-lines.

When $K(x)<0$, we have $L(x)<0$ and $t>(13/9)^3>3$. Hence $F_+(t^2)\ge0$ and $F_+(t^{-2})\ge F_+(1/9)>-7/20$ by concavity of the cube root. Thus $J(2x)\ge-7/40$. For $x=x_C$, using $G(2x)+L(2x)\le-J(2x)$ gives
\begin{equation}\label{app:negative-K}
 K(x_C)<0\quad\Longrightarrow\quad
 d_C-B(x_C,x_C)\ge \frac{107}{216}-\frac{\rho}{2}
                 -\frac16+\frac{J(2x_C)}2>\frac{11}{100}.
\end{equation}

For the sharper estimate \eqref{nc:21}, let $m_C'$ be the largest individual mass in the smaller magnitude part. The weights of its labels in $\nu_\sigma$ sum to $b_C/2$, and each is at most $m_C'/t_C$. Since $F_+(z)\le-1/3$ for $0<z<1$, the contribution of distinct pairs in this part improves the lower bound for $p_C$ by at least
\[
 \frac1{3b_C^2}
 \left(\frac{b_C^2}{8}
       -\frac{m_C'b_C}{4t_C}\right)
 =\frac1{24}\left(1-\frac{m_C'}{N_C}\right).
\]
Here we used $b_C=2t_CM_C$ and $b_C^2=4M_CN_C$. Doubling this improvement proves \eqref{nc:21}.

We also need the one-sign diagonal estimate. For $t\le1$, $D_0(t)\le1$ follows from $(1-t^2)^{1/3}\ge1-t^2$. For $t\ge1$, $D_0(t)\le t^{-2}$, and $D_0(t)=0$ for $t\ge3$. Consequently, for $x\ge0$,
\[
 \frac12\big(e^xD_0(e^x)+e^{-x}D_0(e^{-x})\big)\le e^{-x}.
\]
For a sign $\sigma$, set $\nu=\sum_{\sigma_C=\sigma}b_C\rho_{x_C}$ and $Z_x=2\xi F_\nu(x)$. The internal estimate
\[
 2E_C\le b_C^2J_{x_Cx_C}+\sum_{i\in C}w_i^2D_0(t_i)
\]
follows by restoring the missing diagonal in the pairwise bound. Since $K=-J-G$, summing it over the groups and using $\sum_{\sigma_i=\sigma}w_i^2D_0(t_i)\le m_{(n)}\int e^{-|x|}\,\dd\nu(x) \le m_{(n)}Z_0$ gives
\begin{equation}\label{app:one-sign-diagonal}
 \mathcal P_\sigma\ge\EE_K(\nu)-m_{(n)}Z_0.
\end{equation}
Finally, put $\EE_B(\nu)=\sum_{C,D} b_C b_D B(x_C,x_D)$, summing over groups of the chosen sign. Replacing only the off-diagonal entries $K_{x_Cx_D}$ by their lower bounds $B(x_C,x_D)$ gives
\begin{equation}\label{app:one-sign-B}
 \mathcal P_\sigma\ge\EE_B(\nu)
       +\sum_{\sigma_C=\sigma}
             (d_C-B(x_C,x_C))b_C^2.
\end{equation}
If every unit group on this sign satisfies \eqref{app:unit-condition}, or there is no unit group, then the diagonal terms on the right are nonnegative. By Lemma~\ref{app:kernel-window},
\[
 \EE_B(\nu)=\EE_L(\nu)
       -\frac18\left(\int e^{-7|x|/3}\,\dd\nu(x)\right)^2\ge0
\]
whenever the support satisfies one of the restrictions $(H,j)=(5,0),(4,1),(3,3)$. Under any of these restrictions and the preceding unit-group hypothesis, $\mathcal P_\sigma\ge0$.

\subsection{Mass condition and exclusion of a pole at finite Gale coordinates}

\begin{lemma}\label{app:mass-condition-pole}
Suppose the fixed positive masses satisfy the mass condition \eqref{ordered}. There is no pole of $\mu$ at a finite Gale point with $U_0>W$ and the reciprocal relations of Section~\ref{sec:reciprocal-limits}.
\end{lemma}

\begin{proof}
Rescale all masses so that the positive and negative sign weights each sum to one. These weights are $w_i=m_it_i$, so this common rescaling does not change the mass ratios or \eqref{ordered}. If $\mu$ had a pole, \eqref{app:group-potential} would imply $\mathcal P_\sigma<0$ for one sign. Write
\[
 F(A,q)=\frac{2(A(1+q)+q)}{(A+1+q)^2},\qquad
 p_0=\frac{\ell}{s},\qquad R_0=\frac{M}{s}.
\]
Condition \eqref{ordered} says $F(R_0,p_0)\ge\rho$. On $A\ge1$ and $0<q\le1$, $F$ is nonincreasing in $A$ and nondecreasing in $q$. Indeed the numerators of its two partial derivatives, after removal of the positive factor $2/(A+1+q)^3$, are respectively $1+q^2-A(1+q)\le0$ and $A^2+1-q(A+1)\ge0$. Since $F(47/4,1)=784/3025<0.2599<\rho$, we have $R_0<47/4<12$. Moreover, $R_0\le31p_0$ or $R_0\le8$. Otherwise
\[
 F(R_0,p_0)=1-\frac{R_0^2+1+p_0^2}{(R_0+1+p_0)^2}
 <1-\left(1+\frac18+\frac1{31}\right)^{-2}<\rho,
\]
contrary to \eqref{ordered}.

We first restrict the support of $\nu=\nu_\sigma$ without imposing any condition on its unit group. Suppose that the largest support point $H_1$ exceeds $5$ and the second largest $H_2$ exceeds $4$. For $H=H_1$ or $H_2$, let $M_H$ be the mass at magnitude $e^H$ on this sign. By \eqref{app:reciprocal-group} the atom at $H$ has weight $e^HM_H$. Thus $Z_H\ge e^HM_H$.

The tail estimate \eqref{app:kernel-tail-coercivity} and \eqref{app:kernel-sobolev}, together with Cauchy's inequality on $[0,H]$, imply
\begin{equation}\label{app:tail-price}
 \mathcal P_\sigma<0\quad\Longrightarrow\quad
 m_{(n)}>M_H\frac{24\eta e^H}
       {25\xi (1+\sqrt{1+\eta \xi H})},
\end{equation}
where $\eta=1/2$ if there is no support point to the right of $H$, and $\eta=1/3$ if there is exactly one. Indeed,
\[
 \EE_K(\nu)\ge\frac{24}{25}
 \left(\frac{(Z_0-Z_H)^2}{2\xi^2H}
                    +\frac{\eta Z_H^2}{2\xi}\right)
 \ge\frac{24}{25}
       \frac{\eta Z_0Z_H}{\xi (1+\sqrt{1+\eta \xi H})},
\]
where the second bound follows by applying $y+(1+\eta \xi H)/y\ge2\sqrt{1+\eta \xi H}$ to $y=Z_0/Z_H>0$. But \eqref{app:one-sign-diagonal} gives $\EE_K(\nu)<MZ_0$, proving \eqref{app:tail-price}. The logarithmic derivative of the denominator on the right of \eqref{app:tail-price} is at most $\eta \xi/4<1$. Consequently the factor multiplying $M_H$ increases with $H$. It exceeds $31$ at $(H,\eta)=(5,1/2)$ and $8$ at $(4,1/3)$. For these comparisons it suffices to use $\xi<0.817$, $e^5>148$ and $e^4>54$, the latter two by the exponential series through degree $15$.

Applying \eqref{app:tail-price} at $H_1$ gives $M/s>31(\ell/s)=31p_0$, since $M_{H_1}\ge\ell$. Applying it at $H_2$ gives $M/s>8$ if $M_{H_2}\ge s$. If $M_{H_2}<s$, the two larger magnitude parts at $H_1,H_2$ are disjoint, and at most one label has mass below $s$. Hence $M_{H_1}\ge s$, and the estimate at $H_1$ gives $M/s>31>8$. We have obtained both $R_0>31p_0$ and $R_0>8$, contradicting the disjunction proved from \eqref{ordered}.

Thus all $x_C\le5$ or at most one $x_C>4$ on this sign. Lemma~\ref{app:kernel-window} now applies to \emph{any} nonnegative weights on these same points. In particular \eqref{app:one-sign-B} would contradict $\mathcal P_\sigma<0$ if there were no unit group or if it satisfied \eqref{app:unit-condition}. The only possibility left is a unit group $C_0$ violating that inequality. Write $b$ for its mass, $W_0$ for its internal pair sum, and $As$ for its largest individual mass. Put
\[
 d_0=\frac{2W_0}{b^2}-\rho,\qquad
 q=\min\left\{1,\frac{\min_{i\in C_0}m_i}{s}\right\},\qquad
 \gamma=q-p_0,\qquad z=(A+1+q)s.
\]
The failed unit condition says $2W_0/b^2<15/32$. Since $1-As/b\le2W_0/b^2$, it follows that $As>b/2$. A unit group with only two labels has equal masses, so this group has at least three labels. Among the other labels we can choose two of masses at least $qs$ and $s$, respectively. Hence $z\le b$, and $As>b-As\ge(1+q)s$ gives $1<A\le R_0$. Every label outside the group has mass at least $(1-\gamma)s$. Indeed, if a mass below $s$ occurs outside, it is the only such mass and $q=1$, so $(1-\gamma)s=\ell$. Otherwise all outside masses are at least $s$.

We claim that
\begin{equation}\label{app:reserve}
 d_0b^2\ge\frac5{12}b(b-z)+\frac{\gamma}{12}z^2.
\end{equation}
Indeed, $W_0\ge As(b-As)+qs^2$ gives
\[
 d_0b^2\ge(2As-\rho(b+z))(b-z)
 +s^2\{2(A(1+q)+q)-\rho(A+1+q)^2\}.
\]
The first coefficient exceeds $(1-2\rho)b>5b/12$. At $q=p_0$ the expression in braces is nonnegative, because $A\le R_0$ and $F(R_0,p_0)\ge\rho$, while $F$ decreases in its first argument. Its derivative with respect to $q$ satisfies
\[
 2(A+1)-2\rho(A+1+q)
 \ge2(A+1)-0.52(A+2)\ge\frac{(A+2)^2}{12}.
\]
The last inequality holds for $1\le A\le12$ because the difference is concave and positive at both endpoints. Integrating from $p_0$ to $q$ proves \eqref{app:reserve}.

The common rescaling at the start of the proof fixed the actual masses. In what follows these masses, both sign totals and $\mathcal P_\sigma$ stay fixed. Only an auxiliary measure on the chosen side is reweighted. Its total need not agree with the other side, since Lemma~\ref{app:kernel-window} concerns a single even measure.

On this sign, reduce the weight of the unit group in the nonnegative quadratic form $\EE_B$ from $b$ to $b-u$, with $0\le u\le z$. The interaction of $C_0$ with $C$ splits as $2(b-u)b_CK(x_C)+2u b_CK(x_C)$. Use $K(x_C)\ge B(0,x_C)$ on the first term and $K_{xy}\ge B(x,y)$ on the other off-diagonal terms. After subtracting the new diagonal $5(b-u)^2/24$ we obtain
\[
 \mathcal P_\sigma\ge d_0b^2-\frac5{24}(b-u)^2
 +\sum_{C\ne C_0}
   \left((d_C-B(x_C,x_C))b_C^2+2u b_CK(x_C)\right),
\]
where $C_0$ is the unit group violating \eqref{app:unit-condition} and the sum is over the other groups on this sign. Terms with $K(x_C)\ge0$ are nonnegative. If $K(x_C)<0$, then $L(x_C)<0$ and $t=e^{x_C}>(13/9)^3>3$. By the sharper bound \eqref{app:negative-K}, we have
\[
 d_C-B(x_C,x_C)
 \ge\frac{107}{216}-\frac\rho2-\frac16+\frac{J(2x_C)}2
 >\frac{11}{100}.
\]
Let $M_x=b_C/(2e^{x_C})$ be the mass in the larger magnitude part. If $u\le(55/4)M_x$, then
\[
 \frac{2u|K(x_C)|}{b_C}
 \le\frac{55}{4}\frac{-L(x_C)}{e^{x_C}}
 \le\frac{55}{32}\left(\frac{15}{26}\right)^5
 <\frac{11}{100},
\]
where the second inequality follows by maximizing $3y^5/4-13y^6/12$ at $y=15/26$ for $y=t^{-1/3}$. This group's diagonal term therefore offsets its negative interaction. Since $A\le R_0<47/4$, we have $z\le(55/4)s$. Choosing $u=(1-\gamma)z$ handles every group with $M_x\ge(1-\gamma)s$. Choosing $u=z$ leaves at most one group with $M_x<s$, because only one label can have mass below $s$. If this exception has $K(x_C)<0$, use $|K(x_C)|\le9/169$ and $(100/11)(9/169)^2<1/32$ to complete the square, obtaining
\[
 2zb_C|K(x_C)|\le\frac{11}{100}b_C^2+\frac{z^2}{32}.
\]
Since $(b-u)^2\le2b(b-z)+(z-u)^2$, taking the better of the two choices for $u$ shows that the additional amount needed beyond $5b(b-z)/12$ is at most
\[
 z^2\min\left\{\frac5{24}\gamma^2,\frac1{32}\right\}
 \le\gamma z^2\sqrt{\frac5{24\cdot32}}\le\frac{\gamma}{12}z^2.
\]
By \eqref{app:reserve} this gives $\mathcal P_\sigma\ge0$ even for the concentrated unit group. This contradicts the strict negativity used to select the side. The argument includes $\gamma=0$, $b=z$ and equality in \eqref{ordered}.
\end{proof}

\section*{Acknowledgements}
\begin{sloppypar}
The first named author is partially supported by the National Key Research and Development Program of China (NKPs) [Grant Number 2024YFA1013201], the Natural Science Foundation of Chongqing (NSFCQ) [Grant Number \mbox{CSTB2024NSCQ-LZX0040}], and the Special Project of Chongqing Municipal Science and Technology Bureau [Grant Number 2025CCZ015].

\par\bigskip
\noindent\textbf{Declaration of AI use}\par\nobreak\smallskip

This manuscript was prepared and revised with the assistance of OpenAI's Codex, including help with proof analysis, mathematical exposition, notation, reference checking, and typesetting. The authors take full responsibility for the content.
\end{sloppypar}

\Needspace{37\baselineskip}
\urlstyle{same}

\end{document}